\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{graphicx,array,bm}
\usepackage[section]{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={Beyond Einstein's (1906) Formula: Force Chains and Inertia Bound the Viscosity of 3D Suspensions from Below},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\parthead}[1]{\textup{\textbf{#1}}}
\theoremstyle{definition}
\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\bu}{\mathbf{u}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bw}{\mathbf{w}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\br}{\mathbf{r}}
\newcommand{\bn}{\mathbf{n}}
\newcommand{\bt}{\mathbf{t}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bL}{\mathbf{L}}
\newcommand{\bF}{\mathbf{F}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\bC}{\mathbf{C}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bI}{\mathbf{I}}
\newcommand{\bJ}{\mathbf{J}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bQ}{\mathbf{Q}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bT}{\mathbf{T}}

\newcommand{\bV}{\mathbf{V}}
\newcommand{\bW}{\mathbf{W}}
\newcommand{\bX}{\mathbf{X}}
\newcommand{\bfvec}{\mathbf{f}}
\newcommand{\bq}{\mathbf{q}}
\newcommand{\bd}{\mathbf{d}}
\newcommand{\bg}{\mathbf{g}}
\newcommand{\bl}{\boldsymbol{\ell}}
\newcommand{\bsigma}{\boldsymbol{\sigma}}
\newcommand{\btau}{\boldsymbol{\tau}}
\newcommand{\bSigma}{\boldsymbol{\Sigma}}
\newcommand{\bomega}{\boldsymbol{\omega}}
\newcommand{\bOmega}{\boldsymbol{\Omega}}
\newcommand{\Pe}{\mathrm{Pe}}
\newcommand{\Ca}{\mathrm{Ca}}
\newcommand{\Rep}{\mathrm{Re}_p}
\newcommand{\St}{\mathrm{St}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\asym}{\mathrm{asym}}
\newcommand{\dev}{\mathrm{dev}}
\newcommand{\tanpart}{\mathrm{tan}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\jump}[1]{[\![ #1 ]\!]}

\title[Lower bounds for the viscosity of 3D suspensions]{Beyond Einstein's (1906) Formula: Force Chains and Inertia Bound the Viscosity of 3D Suspensions from Below}
\author{Dave Goel}
\subjclass[2020]{Primary 76T20; Secondary 76M30, 76D08, 74Q20}
\keywords{suspension rheology, effective viscosity, variational bounds, lubrication, Navier slip, force chains, fluid inertia, emulsions, Brownian suspensions, Coulomb friction}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25773980}{December 30, 2026, 02:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PBDNZ.KJWPJ}{mathpreprints.org/PBDNZ.KJWPJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Paint, fresh concrete, magma and emulsions are fluids that carry particles, drops or bubbles. Beyond very dilute and slow flows, their viscosity is mostly predicted by asymptotic formulas, simulations and empirical fits. We prove bounds and exact splittings for it in three dimensions, under explicitly stated hypotheses. The main results rest on new explicit constructions. First, for rigid spheres of arbitrary sizes, with or without Navier slip at their surfaces, we construct a stress field in exact equilibrium inside the narrow gaps between neighboring spheres. If the gap regions are disjoint, it gives a lower bound for the effective viscosity at every finite gap width. The bound is positive exactly when some set of balanced forces along the lines of centers does nonzero work on the imposed strain. For small gaps it recovers Reynolds' lubrication law without slip and, when the slip length scales with the gap, Hocking's law. Second, at every particle Reynolds number $\mathrm{Re}_p$, the viscosity of a sheared suspension is the mean Stokes viscosity of its changing arrangements plus two nonnegative terms, one from inertia and one from collisions, which we assume to create no energy. For small $\mathrm{Re}_p$ and an isolated sphere we compute in closed form the best lower bound for the inertial term that test flows in a concentric shell can give. It grows linearly with the radius of the shell. Hence, for one neutrally buoyant sphere in the middle of a shear cell, the inertial viscosity divided by $\phi\,\mathrm{Re}_p^2$, where $\phi$ is the volume fraction, tends to infinity when first $\mathrm{Re}_p\to0$ and then the cell grows in all directions. Further results treat Brownian particles with smooth soft interactions, whose thermal viscosity falls at least like the inverse square of the shear rate if the interactions and the mobility stay fixed and the drift is free of divergence; emulsions, where the effect of surface tension has an explicit upper bound in terms of the area of the surfaces at every viscosity ratio, bubbles included; and rough particles in contact, where sharp bounds on the contact stresses give lower bounds for the friction coefficient. The proofs rest on energy balances, on orthogonal splittings of the dissipation and on explicit test fields. Numerical solutions illustrate the bounds. Published data serve as context; they do not test the new bounds.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/PBDNZ.KJWPJ}{mathpreprints.org/PBDNZ.KJWPJ} and \href{https://github.com/david44hello/paper_suspension_viscosity_bounds/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 02:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25773980}{doi:10.5281/zenodo.25773980} (latest \href{https://doi.org/10.5281/zenodo.25773979}{25773979}) \textperiodcentered{} \href{https://github.com/david44hello/paper_suspension_viscosity_bounds/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_suspension_viscosity_bounds/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Paint, fresh concrete, magma and mayonnaise are fluids that carry solid particles, bubbles or drops. \emph{How viscous is such a mixture?} For a few rigid spheres in slow flow, Einstein~\cite{Einstein1906,Einstein1911} gave the answer: the effective viscosity is $\mu_{\mathrm{eff}}=\mu_0(1+\frac{5}{2}\phi)$, where $\mu_0$ is the viscosity of the fluid and $\phi$ the share of the volume that the spheres fill. Taylor~\cite{Taylor1932} found the corresponding formula for a few spherical drops. Most real suspensions are far from this case. Small particles move by Brownian motion. In dense suspensions, forces run through chains of narrow gaps, and the fluid may slip at the surfaces. Drops deform. Rough particles touch and rub. In fast flows, the inertia of the fluid and of the particles counts. For these regimes there are many asymptotic formulas, simulations and empirical fits, but few proven bounds with explicit constants in three dimensions.

This paper proves a law for each of these regimes. The laws rest on energy balances and on explicit test fields that bound the terms of these balances. Two of the test fields are new, and they carry the main results:
\begin{itemize}[leftmargin=1.6em]
  \item \textbf{Force chains (Theorem~\ref{thm:2}).} We construct an explicit stress field in the gap between two spheres of any sizes and any finite slip lengths. It is in exact equilibrium, not only to leading order. If the gap regions are disjoint, such fields bound the viscosity of a whole network of spheres from below at every finite gap width, and not only in the limit of touching spheres.
  \item \textbf{Inertia (Theorem~\ref{thm:5}(iii)).} We solve a Stokes problem in a spherical shell exactly. The solution gives the best lower bound for the effect of inertia around an isolated sphere that test flows in this shell can give.
\end{itemize}

\begin{table}[!t]
\centering
\caption{What was known, and what this paper proves. The hypotheses of each law stand in Section~\ref{sec:laws}.}
\label{tab:known}
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{6.0cm}>{\raggedright\arraybackslash}p{7.3cm}@{}}
\toprule
 & \textbf{Known before} & \textbf{Proved here} \\
\midrule
\textbf{Law 1:} Brownian particles & Coefficients for pairs of spheres at small $\phi$~\cite{Batchelor1977,CichockiFelderhof1988LongTime,CichockiFelderhof1991}; formal boundary layers at strong shear~\cite{BradyMorris1997,BergenholtzBradyVicic2002}; variational bounds for diffusion~\cite{Fixman1983}; splitting of the entropy production~\cite{SpeckMehlSeifert2008} & For $N$ particles with a fixed smooth interaction, a fixed mobility and divergence-free drift, the thermal viscosity is at most a constant times $\Pe^{-2}$, with an exact formula for $C^2$ potentials; minimum and maximum principles for the limit of weak shear in a periodic shear cell \\
\textbf{Law 2:} narrow gaps and slip & Network approximations, with matching asymptotic bounds in two dimensions~\cite{BerlyandBorceaPanchenko2005,BerlyandGorbNovikov2009}; asymptotics for nearly touching spheres~\cite{FrankelAcrivos1967,NunanKeller1984,HillairetKelai2015}; thin-film formulas with slip~\cite{Hocking1973,Vinogradova1995}; lower bounds for the drag on one sphere near a wall, also with slip~\cite{GerardVaretHillairet2012} & An explicit stress field in exact equilibrium that gives a lower bound for whole periodic networks in three dimensions at every finite gap width, for spheres of any sizes and slip lengths whose gap regions are disjoint; an example in which slip breaks the classical bound $\mu_{\mathrm{eff}}\ge\mu_0/(1-\phi)$; an upper bound for separated clusters that depends only on the ratio of their diameter to their distance \\
\textbf{Law 3:} emulsions & Dilute drops~\cite{Taylor1932}; effective-medium formula~\cite{Oldroyd1953}; extremum principles with surface tension~\cite{Skalak1970}; homogenization and the lower bound of Reuss~\cite{LiptonVernescu1994} & An explicit upper bound for the effect of surface tension, in terms of the area of the surfaces, at every viscosity ratio, bubbles included; an elliptic region for the capillary shear and normal stresses; a short proof of the constant $\frac{25}{6}$ for the flow inside a sphere \\
\textbf{Law 4:} contacts with friction & Stress and fabric of granular materials~\cite{RothenburgBathurst1989,EllenbroekSnoeijer2007}; eigenvalues for a single contact & A bound for the shear stress of a contact network in terms of its normal forces and the friction coefficient; an upper bound for the torques of the contacts in terms of the dissipation, with an explicit factor \\
\textbf{Law 5:} inertia & Correction of order $\phi\Rep^{3/2}$ in an unbounded fluid~\cite{LinPeerySchowalter1970,RajaSubramanianKoch2010,SubramanianKoch2011}; reciprocal theorems~\cite{HoLeal1974,LovalentiBrady1993} & The exact optimum over all test flows in a spherical shell; for one sphere in the middle of a cell, no finite coefficient of $\phi\Rep^2$ if $\Rep\to0$ is taken before the dilute limit; an exact splitting of the viscosity in periodic shear cells without body force, for every density of the particles \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The laws in plain words}\label{sec:plain}
Throughout, $\bE$ is the imposed strain rate, $V$ the volume of the cell, and $\langle\cdot\rangle$ a long-time average. The effective viscosity $\mu_{\mathrm{eff}}$ is defined by the stress power: the mean power per volume is $2\mu_{\mathrm{eff}}|\bE|^2$. In Laws~2 and~4 it belongs to one fixed arrangement of the particles, without an average over time.
\begin{enumerate}[label=\textbf{(\arabic*)},leftmargin=2.2em]
  \item \textbf{Brownian particles (Theorem~\ref{thm:1}).} We consider $N$ Brownian particles in a periodic shear cell. The P\'eclet number $\Pe$ compares the shear with the thermal motion. We assume the standard expression~\eqref{eq:pf1_bb} for the thermal stress. For periodic and for stationary states, the viscosity is then the mean high-frequency viscosity plus a thermal part $\Delta\mu_{\mathrm{therm}}\ge0$, which is the entropy production up to a factor. Let the particles be soft, so that they can overlap, let their interaction potential $U$ and their mobility $\bM$ stay fixed when the shear rate changes, and let the drift that the shear causes be free of divergence, for example because hydrodynamic interactions are neglected. Then
  \[
    0\;\le\;\Delta\mu_{\mathrm{therm}}\;\le\;\frac{\langle\nabla U^{\top}\bM\nabla U\rangle_\Psi}{2V|\bE|^2}\;=\;O(\Pe^{-2}).
  \]
  For general drift we prove a bound of order $\Pe^{-1}$. For hard particles, a layer at contact adds a term, which we express by the probability density at contact. If this density grows fast enough with $\Pe$, the bounds can fail. For $\Pe\to0$ we prove a maximum and a minimum principle in the periodic cell. Their hypotheses hold for smooth soft particles whose mobility is bounded from below.

  \item \textbf{Narrow gaps and slip (Theorem~\ref{thm:2}).} Rigid spheres of radii $a_i$ and slip lengths $b_i\ge0$ lie in a periodic cell; $b_i=0$ means no slip. We choose a set of gaps $e$ of widths $h_e>0$ such that the lens-shaped regions of fluid in these gaps are disjoint. In every lens, the explicit stress field~\eqref{eq:thm2_tensor} pushes the two spheres along their line of centers and gives a number $R_{\mathrm{lb},e}>0$, which bounds the resistance of the gap from below. For the whole network we obtain
  \[
    2V\mu_{\mathrm{eff}}|\bE|^2\;\ge\;\max_{\bfvec}\Bigl(2\,\bfvec\cdot\bd(\bE)-\sum_e\frac{f_e^2}{R_{\mathrm{lb},e}}\Bigr).
  \]
  Here $\bfvec=(f_e)$ runs over all sets of forces along the lines of centers that balance on every sphere, and $d_e(\bE)$ is the rate at which the imposed flow stretches the line of centers of the gap $e$. The right side is a finite problem of linear algebra. It is positive exactly when some balanced set of forces has $\bfvec\cdot\bd(\bE)\neq0$. A network without such forces gives zero, even if it percolates. For a suitable choice of the field, without slip and for $h_e\to0$, $R_{\mathrm{lb},e}$ agrees to leading order with Reynolds' value $3\pi\mu_0a_{\mathrm{hm}}^2/(2h_e)$, where $a_{\mathrm{hm}}$ is the harmonic mean of the two radii. If both spheres have the same slip length and it shrinks in proportion to the gap, it agrees with Hocking's formula. If the slip length $b$ is equal on both spheres and stays fixed, our family of stress fields gives at most the fraction $(1+\frac{3b}{2a_{\mathrm{hm}}})^{-1}<1$ of the true resistance in the limit $h_e\to0$.

  \item \textbf{Emulsions (Theorem~\ref{thm:3}).} Drops of viscosity $\lambda\mu_0$ and surface tension $\gamma$ fill the fraction $\phi$ of the volume; $\lambda=0$ describes bubbles. The flow is the sum of the flow without surface tension and of a relaxation flow that the curvature of the surfaces drives. The two are orthogonal in the dissipation. If the total area of the surfaces does not change on average, then
  \[
    \mu_{\mathrm{eff}}=\langle\mu_{\mathrm{visc}}\rangle+\Delta\mu_\gamma\;\ge\;\mu_{\mathrm{Reuss}}:=\frac{\mu_0}{1-\phi+\phi/\lambda}\quad(:=0\text{ for }\lambda=0),\qquad \Delta\mu_\gamma\ge0 .
  \]
  The part $\Delta\mu_\gamma$ that comes from surface tension also has an upper bound for every $\lambda\ge0$, in terms of the mean area of the surfaces per volume. It contains the explicit constant $\beta_{\lambda,\phi}=\sqrt{2(\mu_{\mathrm{Voigt}}-\mu_{\mathrm{Reuss}})}$, where $\mu_{\mathrm{Voigt}}$ is the arithmetic mean of the two viscosities, weighted with the volume fractions. Flat layers parallel to the shear attain $\mu_{\mathrm{Reuss}}$. Their viscosity is lower than Oldroyd's formula for spherical drops at every $\lambda>0$.

  \item \textbf{Contacts with friction (Theorem~\ref{thm:4}).} Rough spheres touch, with friction coefficient $\mu_p$. Let $\Pi^c$ be the pressure, $\Sigma_{xy}^{c,\sym}$ the symmetric shear stress and $N_1^c$ the first normal stress difference that the contacts carry. Then
  \[
    \sqrt{\bigl(\Sigma_{xy}^{c,\sym}\bigr)^2+\tfrac14\bigl(N_1^c\bigr)^2}\;\le\;\tfrac32\sqrt{1+\mu_p^2}\;\Pi^c .
  \]
  This bound is sharp among all sets of contact forces that obey Coulomb's law; we do not claim that the extremal forces keep a real packing in equilibrium. If the part of the stress that comes from the normal forces is known, the bound becomes finer. For isotropic normal forces it is $|\Sigma_{xy}^{c,\sym}|\le\sqrt{3/2}\,\mu_p\Pi^c$. Read backwards, these inequalities turn stresses into lower bounds for the friction coefficient. Without friction, contacts never lower the viscosity of a given arrangement.

  \item \textbf{Inertia (Theorem~\ref{thm:5}, Lemma~\ref{lem:thm5_midplane}, Corollary~\ref{cor:thm5_le}).} Particles of any shape and density move in a sheared fluid. The particle Reynolds number is $\Rep=\rho_f\dot\gamma a^2/\mu_0$, with the density $\rho_f$ of the fluid, the shear rate $\dot\gamma$ and the radius $a$ of the particles. We assume that the coupled Navier--Stokes and rigid-body equations have a solution with an energy balance and long-time averages, and that the collisions create no energy on average. Then, for every $\Rep\ge0$,
  \[
    \mu_{\mathrm{eff}}(\Rep)=\langle\mu_{\mathrm{St}}\rangle+\Delta\mu_{\mathrm{in}}+\Delta\mu_{\mathrm{coll}},\qquad \Delta\mu_{\mathrm{in}},\,\Delta\mu_{\mathrm{coll}}\ge0,
  \]
  where $\langle\mu_{\mathrm{St}}\rangle$ is the mean of the viscosities that the same arrangements of particles would have in slow flow. So inertia can lower the viscosity only by rearranging the particles. How large is $\Delta\mu_{\mathrm{in}}$ for well separated, neutrally buoyant spheres of radius $a$ and small $\Rep$? For test flows in the shell between the radii $a$ and $La$ around each sphere, we find the best lower bound exactly, under the convergence hypotheses of Theorem~\ref{thm:5}(iii):
  \[
    \liminf\frac{\Delta\mu_{\mathrm{in}}}{\mu_0\,\phi\,\Rep^2}\;\ge\;c_{\mathrm{in}}^{\mathrm{full}}(L)=\frac{785}{9408}\,L-\frac{275453}{564480}+\frac{185}{168\,L}+O(L^{-2}),
  \]
  with $\Rep\to0$ first and the distances to walls and to other spheres to infinity afterwards. The right side has no upper limit as $L$ grows. So, whenever the hypotheses hold for every $L$, no finite coefficient of $\phi\Rep^2$ exists in this order of the limits. Lemma~\ref{lem:thm5_midplane} proves the hypotheses for one neutrally buoyant sphere in the middle of a cell.
\end{enumerate}

\emph{Limits.} Three points deserve emphasis. (a)~For smooth hard spheres with full hydrodynamic interactions, Theorem~\ref{thm:1} assumes that the probability density is regular up to contact and that the drift through the contact surface vanishes; we do not prove this. (b)~The lower bound of Theorem~\ref{thm:2} uses only forces along the lines of centers in the gaps. It can be strong only for narrow gaps, and it is zero if no balanced forces do work on the imposed flow. In our numerical example, a periodic $[110]$ array of equal spheres without slip, it gives $40.5\%$ to $47.3\%$ of the extrapolated viscosity at $h/a=0.06$ ($32.5\%$ to $47.3\%$ if the coarsest grid is included), and it lies below the elementary bound $\mu_0/(1-\phi)$ for $h/a\ge0.15$. (c)~Theorem~\ref{thm:5}(iii) concerns a fixed cell in which $\Rep\to0$ first. In an unbounded fluid at a small fixed $\Rep$, the known contribution $0.600\,\phi\,\Rep^{3/2}$ of the distant wake~\cite{SubramanianKoch2011} dominates, and our theorem does not describe it.

\subsection{Idea of the proofs}\label{sec:idea}
The dissipation is a quadratic form, a sum of squares, and most of the proofs use this in the same way. For Laws~3 and~5, and for contacts without friction, we compare the true flow with a reference flow that is stationary for this form. The difference is orthogonal to the reference flow, so the dissipation splits into nonnegative parts. Each part has a dual description: it is the largest value of (work on a test field)$^2$ divided by the dissipation of the test field. Hence every explicit test field gives a lower bound, and the Cauchy--Schwarz inequality gives upper bounds. Law~1 uses the balance of the free energy, and Law~2 the complementary energy principle, in which every balanced stress field gives a lower bound. The bounds for the contact stresses in Law~4 are inequalities for sums of $3\times3$ matrices.

\emph{Law~1.} We differentiate the free energy in time. The no-flux condition cancels the boundary terms that contain $\Phi=k_BT\ln\Psi+U$. On long-time average, what remains says that the thermal stress power equals the entropy production $\mathcal{D}$. If the drift is free of divergence, the balance of the mean potential energy gives a second formula, in which one factor $\nabla\Phi$ of the entropy production is replaced by $\nabla U$. The Cauchy--Schwarz inequality then gives $\mathcal{D}\le\langle\nabla U^\top\bM\nabla U\rangle_\Psi$. This number stays bounded when the shear rate grows, while $\Delta\mu_{\mathrm{therm}}=\mathcal{D}/(2V|\bE|^2)$ contains the square of the shear rate in the denominator.

\emph{Law~2.} Lubrication theory suggests a pressure $P(r)$ that depends only on the distance $r$ from the line of centers, and a shear stress that is linear across the gap. We add the one normal stress that makes the divergence vanish exactly. The field is isotropic on a curved surface inside the gap, exerts no traction on the rim of the lens and is symmetric about the axis. So it pushes the two spheres apart with opposite forces and exerts no torque. Sums of such fields with balanced forces are admissible in the complementary energy principle, and the best sum is found by linear algebra. At a fixed slip length the bound cannot be sharp, for a simple reason: fluid that leaves the gap must stretch around the axis, whatever the slip. This adds at least $\frac{3\pi}{4}\mu_0a_{\mathrm{hm}}\ln(a_{\mathrm{hm}}/h)$ to the resistance, to leading order, and our fields do not see it.

\emph{Law~3.} The flow without surface tension has no jump of the traction across the surfaces, or only a constant pressure in each bubble. Therefore it is orthogonal in the dissipation to the periodic relaxation flow. Surface tension does work only by changing the area of the surfaces. In the relaxation flow, the integrals of the strain over the drops and over the matrix are opposite. The Cauchy--Schwarz inequality in both phases gives the constant $\beta_{\lambda,\phi}$, and for bubbles the matrix alone suffices. The constant $\frac{25}{6}$ follows because Taylor's flow inside a spherical drop is orthogonal to the difference between it and any competitor.

\emph{Law~4.} Every contact contributes a positive multiple of an explicit $3\times3$ matrix with at most two nonzero eigenvalues. The extreme eigenvalues and the norms are convex or concave, so a bound for one contact carries over to the sum. The bound with the normal forces uses the Cauchy--Schwarz inequality over the contacts, and the bound for the torques uses a test flow that rotates in a shell around every sphere.

\emph{Law~5.} We subtract from the true flow the Stokes flow of the same arrangement. The Stokes flow exerts no force and no torque on the particles, so the difference is orthogonal to it. The dissipation of the difference is the squared dual norm of the inertial forces. Test flows inside a shell do not feel the accelerations of the particles, gravity or collisions. Around a sphere in shear flow, the convective force has only four spherical-harmonic components, up to a gradient. For each of them the Stokes problem in the shell is an ordinary differential equation with an explicit rational solution, and the four energies add up to $c_{\mathrm{in}}^{\mathrm{full}}(L)$. For one sphere in the middle of a cell, the implicit function theorem gives the flow for small $\Rep$, and a cut-off argument with an odd symmetry compares it with the flow around an isolated sphere. The closed form of $c_{\mathrm{in}}^{\mathrm{full}}(L)$ was computed with computer algebra in exact rational arithmetic; the four differential equations and their particular solutions stand in Section~\ref{sec:proof5}, so that a reader can repeat the computation.

\subsection{Relation to earlier work, and scope}\label{sec:relation}
The effective rheology of fluid--particle and fluid--fluid dispersions is a foundational problem in continuum mechanics, soft condensed matter, geophysics, and chemical engineering. Landmark static and dilute results anchor the field: the Helmholtz--Korteweg minimum-dissipation theorem~\cite{Helmholtz1868,Korteweg1883}, Einstein's~\cite{Einstein1906,Einstein1911} dilute rigid-sphere viscosity $\mu_{\mathrm{eff}}=\mu_0(1+\frac{5}{2}\phi)$, Taylor's~\cite{Taylor1932} dilute spherical-drop emulsion formula $\mu_{\mathrm{eff}}=\mu_0(1+\frac{5\lambda+2}{2(\lambda+1)}\phi)$ and Oldroyd's~\cite{Oldroyd1953,Pal2016} effective-medium extension, Hashin--Shtrikman~\cite{HashinShtrikman1963} and Keller--Rubenfeld--Molyneux~\cite{KellerRubenfeldMolyneux1967} static two-phase and statistically isotropic bounds ($\mu_{\mathrm{HS}}(\phi)=\mu_0(1+\frac{5\phi}{2(1-\phi)})$ and $\mu_{\mathrm{HS}}^-(\phi,\lambda)$), Skalak's~\cite{Skalak1970} extension of slow-viscous extremum principles to deformable drops with surface tension and periodic flows, Milton--Kohn's~\cite{MiltonKohn1988} anisotropic trace-type variational bounds (underpinning orientation-averaged periodic-cell Hashin--Shtrikman floors via the AM--HM inequality), and Kohn--Lipton's~\cite{KohnLipton1986,KohnLipton1988} fixed-loading optimal effective-energy bounds for mixtures of isotropic incompressible constituents (attained by anisotropic laminates).

In Brownian and pair hydrodynamics, classical benchmarks include Batchelor--Green's~\cite{Batchelor1970,BatchelorGreen1972Pair,BatchelorGreen1972} pair-interaction, stress-formula, and straining-flow $O(\phi^2)$ analyses, Batchelor's~\cite{Batchelor1977} Brownian $O(\phi^2)$ calculation ($\approx 5.2$ hydrodynamic, $\approx 0.97$ Brownian, and $\approx 6.2\,\mu_0\phi^2$ total), Cichocki--Felderhof's short-time high-frequency hydrodynamic pair viscosity~\cite{CichockiFelderhof1988}, their long-time zero-frequency hydrodynamic refinement ($\approx 0.91\text{--}0.92\,\mu_0\phi^2$ Brownian and $\approx 5.91\text{--}5.92\,\mu_0\phi^2$ total~\cite{CichockiFelderhof1988LongTime,BergenholtzBradyVicic2002}), and the free-draining zero-frequency hard-sphere pair coefficient $\frac{12}{5}\mu_0\phi^2$~\cite{RusselSavilleSchowalter1989,CichockiFelderhof1991,BergenholtzBradyVicic2002}, together with Fixman's~\cite{Fixman1983} diffusive variational bounds, Felderhof's~\cite{Felderhof1976} linear hydrodynamic force-density formalism, and periodic suspension mobility and sedimentation formulations~\cite{Hasimoto1959,BradyPhillipsLesterBossis1988,DuerinckxGloria2022Sed}.

Near-contact lubrication, capillary emulsions, and homogenization rest on two-sphere resistance theory~\cite{Brenner1961,Maude1961,CooleyONeill1969,JeffreyOnishi1984}, emulsion homogenization and domain-stress analyses~\cite{MilohBenveniste1989,LiptonVernescu1994,Onuki1997,BonnetierManceauTriki2012,NikaVernescu2015} (distinct from Darcy flow past stationary bubbles~\cite{LiptonAvellaneda1990}), thin-film and slip lubrication~\cite{FrankelAcrivos1967,Hocking1973,Vinogradova1995,Pierson2024,AsmolovVinogradova2014,FangMi2014Retraction,Fang2014}, periodic-lattice and 2D/3D discrete suspension network approximations~\cite{ZuzovskyAdlerBrenner1983,NunanKeller1984,BerlyandPanchenko2004,BerlyandBorceaPanchenko2005,BerlyandPanchenko2007,BerlyandGorbNovikov2005,BerlyandGorbNovikov2009,GerardVaretHillairet2012,HillairetKelai2015,GerardVaretGirodrouxLavigne2022}, inertial reciprocal-theorem formulations~\cite{HoLeal1974,LovalentiBrady1993}, and modern stochastic homogenization of Stokes suspensions~\cite{HainesMazzucato2012,GerardVaretHillairet2020,HillairetWu2020,DuerinckxGloria2021,Duerinckx2022,GerardVaretMecherbet2022,DuerinckxGloria2023}.

Yet real passive suspensions routinely operate outside the dilute, static, no-slip, frictionless, creeping-flow corner: Brownian colloids shear-thin across decades of P\'eclet number $\Pe$~\cite{Fixman1983,Brady1993,BradyMorris1997,FossBrady2000,BergenholtzBradyVicic2002,SpeckMehlSeifert2008,KolezakisAimeEdera2025}; dense slurries develop self-stressed lubrication force chains softened by nanoscale Navier slip~\cite{Hocking1973,Vinogradova1995,LuoPozrikidis2007,LuoPozrikidis2008,GerardVaretHillairetWang2015} (cf.\ elastic imperfect-interface composites~\cite{LiptonVernescu1995}); droplets and bubbles deform at finite capillary number $\Ca$~\cite{DoiOhta1991,Onuki1997,TrubyMuellerLlewellinMader2015}; frictional contacts and fabric anisotropy drive discontinuous shear thickening (DST) and normal-stress anomalies~\cite{RothenburgBathurst1989,EllenbroekSnoeijer2007,BoyerGuazzelliPouliquen2011,WyartCates2014,MariSetoMorrisDenn2014,RoyerBlairHudson2016,ClavaudBerutMetzgerForterre2017,SetoGiusteri2018,BougouinMetzgerForterre2024}; and finite particle inertia ($\Rep>0$) excites convective wakes, inertial thickening, and turbulent drag~\cite{LinPeerySchowalter1970,HoLeal1974,LovalentiBrady1993,KulkarniMorris2008,RajaSubramanianKoch2010,SubramanianKoch2011,HaddadiMorris2014,PicanoBreugemMitraBrandt2013,PicanoBreugemBrandt2015,KonidenaTapiaGuazzelli2026}.

This paper builds on these works. The following parts of our theorems are classical or follow known lines: the splittings by minimum dissipation in Theorems~\ref{thm:3}(i),~\ref{thm:4}(i) and~\ref{thm:5}(i)~\cite{Helmholtz1868,Korteweg1883,KellerRubenfeldMolyneux1967,Skalak1970,DuvautLions1976}, the thermodynamic splitting in Theorem~\ref{thm:1}(i)~\cite{Fixman1983,SpeckMehlSeifert2008}, the bound of Reuss for layered materials~\cite{LiptonVernescu1994}, and the eigenvalues for a single contact~\cite{RothenburgBathurst1989,EllenbroekSnoeijer2007}. For concentrated suspensions, Berlyand, Borcea and Panchenko~\cite{BerlyandBorceaPanchenko2005} developed network approximations and proved matching asymptotic upper and lower bounds in two dimensions; see also~\cite{BerlyandGorbNovikov2005,BerlyandPanchenko2007,BerlyandGorbNovikov2009}. In a two-dimensional model, Berlyand and Panchenko~\cite{BerlyandPanchenko2004} showed that the geometry of the array decides whether the leading term vanishes; the condition $\bd(\bE)\notin\mathrm{range}(\bB^\top)$ of Theorem~\ref{thm:2} plays a similar role here. For one sphere above a plane wall in three dimensions, G\'erard-Varet and Hillairet~\cite{GerardVaretHillairet2012} proved lower bounds for the drag, also with slip on both surfaces, by relaxing the minimum problem for the velocity in the gap; see also~\cite{HillairetKelai2015}. Theorem~\ref{thm:2} works on the dual side. It contributes an explicit stress field in exact equilibrium between spheres of different sizes and with any finite slip lengths, and these fields combine to a lower bound for a whole periodic network at every finite gap width. The remarks after each theorem compare the results in detail.

Section~\ref{sec:laws} states the hypotheses and the theorems. Sections~\ref{sec:proof1} to~\ref{sec:proof5} prove them, one in each section. Section~\ref{sec:numerics} contains numerical tests and a comparison with five published data sets. None of these data sets measures the quantities that the new bounds contain, so they do not test Theorems~\ref{thm:2},~\ref{thm:4} or~\ref{thm:5}(iii). Six samples with rigid particles and $51$ simulated states of rigid spheres allow a comparison with the classical bound of Hashin and Shtrikman, if one assumes that they are isotropic; the other data give context. Section~\ref{sec:discussion} summarizes the limits and states four open questions. Table~\ref{tab:symbols} lists the main symbols in words.

\begin{table}[!ht]
\centering
\caption{The main symbols in words. The exact definitions stand in Section~\ref{sec:laws}.}
\label{tab:symbols}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{11.6cm}@{}}
\toprule
$\mu_0$, $\mu_{\mathrm{eff}}$, $\phi$, $V$ & viscosity of the fluid; effective viscosity; volume fraction of particles or drops; volume of the cell \\
$\bL$, $\bE$, $\dot\gamma$ & imposed velocity gradient; its symmetric part, the strain rate; shear rate \\
$\mu_{\mathrm{HS}}$, $\mu_{\mathrm{HS}}^-$, $\mu_{\mathrm{sph}}^{\mathrm{HS}}$ & isotropic Hashin--Shtrikman lower bound for rigid spheres; the same for two fluids; Oldroyd's formula for spherical drops \\
$\langle\cdot\rangle$, $\langle\cdot\rangle_\Psi$ & long-time average; average with the probability density $\Psi$ as well \\
\midrule
$\Psi$, $U$, $\bM$, $\bC$ & Law 1: probability density of the particle positions $\bX$; interaction potential; mobility matrix; tensor of the drift $\bC:\bE$ that the shear causes \\
$\Phi$, $\Delta\mu_{\mathrm{therm}}$, $\Pe$ & $k_BT\ln\Psi+U$; thermal part of the viscosity; P\'eclet number \\
\midrule
$a_i$, $b_i$; $h_e$, $a_{\mathrm{hm},e}$ & Law 2: radii and slip lengths of the spheres; width of the gap $e$ and harmonic mean of its two radii \\
$G_e(R_e)$, $\bsigma^{(e)}$, $R_{\mathrm{lb},e}$ & lens-shaped region of radius $R_e$ in the gap; our stress field in it; the resulting lower bound for the resistance of the gap \\
$\bd(\bE)$, $\bB$, $\ker(\bB)$ & rates at which the imposed flow stretches the lines of centers; matrix that adds the forces on every sphere; sets of forces that balance on every sphere \\
\midrule
$\lambda$, $\gamma$, $Q$, $\Ca$ & Law 3: viscosity ratio (drops to matrix); surface tension; area of the surfaces per volume; capillary number \\
$\bu_E$, $\bu_\gamma$, $\Delta\mu_\gamma$ & flow without surface tension; relaxation flow; its contribution to the viscosity \\
\midrule
$\mu_p$, $\bA$, $\bA^n$, $\Pi^c$ & Law 4: friction coefficient; symmetric contact stress (compression positive); its part from normal forces; contact pressure $\frac13\tr\bA$ \\
$\Sigma_{xy}^{c,\sym}$, $N_1^c$ & symmetric shear stress and first normal stress difference of the contacts \\
\midrule
$\Rep$, $\bu_{\mathrm{St}}$, $\bu_{\mathrm{in}}$ & Law 5: particle Reynolds number; Stokes flow of the same arrangement; difference between the true flow and $\bu_{\mathrm{St}}$ \\
$\Delta\mu_{\mathrm{in}}$, $\Delta\mu_{\mathrm{coll}}$ & contributions of inertia and of collisions to the viscosity \\
$A_i$, $L$, $c_{\mathrm{in}}^{\mathrm{full}}(L)$ & shell between the radii $a$ and $La$ around sphere $i$; ratio of these radii; the exact optimum for test flows in the shell \\
\bottomrule
\end{tabular}
\end{table}

\section{The Laws: Hypotheses and Statements}\label{sec:laws}
The hypotheses of each law stand directly before its theorem; only the standard law for the thermal stress, which Theorem~\ref{thm:1} assumes, is displayed later, as~\eqref{eq:pf1_bb}. Comparisons with the literature and limits of validity follow directly after it.

\subsection{Conventions and notation}\label{sec:conventions}
Throughout this paper, $\mathbf{e}(\bu):=\frac{1}{2}(\nabla\bu+\nabla\bu^\top)$ denotes the symmetric rate-of-strain tensor, $\bA:\bB:=\tr(\bA^\top\bB)$ the Frobenius inner product, $|\bA|:=(\bA:\bA)^{1/2}=\|\bA\|_F$ the Frobenius norm, $\|\bE\|_{\mathrm{op}}:=\max_k|\lambda_k(\bE)|$ the spectral operator norm, $\sym(\bA):=\frac{1}{2}(\bA+\bA^\top)$, $\asym(\bA):=\frac{1}{2}(\bA-\bA^\top)$, and $\bA^{\dev}:=\bA-\frac{1}{3}(\tr\,\bA)\bI$. An imposed macroscopic traceless symmetric strain-rate tensor $\bE\in\mathbb{R}^{3\times 3}_{\sym,0}$ ($|\bE|>0$) corresponds in simple shear $\bu_\infty(\bx)=\bL\bx$ with $\bL=\dot{\gamma}\,\hat{\be}_x\otimes\hat{\be}_y$ ($\dot{\gamma}>0$) to $E_{xy}=E_{yx}=\dot{\gamma}/2$, $\|\bE\|_{\mathrm{op}}=\dot{\gamma}/2$, and $2|\bE|^2=\dot{\gamma}^2$, and in uniaxial extension $\bE=\mathrm{diag}(-\dot{\epsilon}/2,-\dot{\epsilon}/2,\dot{\epsilon})$ ($\dot{\epsilon}>0$) to $\|\bE\|_{\mathrm{op}}=\dot{\epsilon}$ and $2|\bE|^2=3\dot{\epsilon}^2$. For a Newtonian solvent of dynamic viscosity $\mu_0>0$ and solid volume fraction $\phi\in(0,1)$, we use two classical lower bounds for rigid particles without slip. The first is the harmonic bound $\mu_0(1-\phi)^{-1}$ (Keller--Rubenfeld--Molyneux, by Jensen's inequality). It holds because without slip the fluid velocity extends continuously into the solids with zero strain there; with Navier slip, $b_i>0$, the ratio $\mu_{\mathrm{eff}}/\mu_0$ can fall below $(1-\phi)^{-1}$. The second is the Hashin--Shtrikman bound for statistically isotropic suspensions of rigid spheres~\cite{HashinShtrikman1963,KellerRubenfeldMolyneux1967}, $\mu_{\mathrm{HS}}(\phi):=\mu_0\bigl(1+\frac{5\phi}{2(1-\phi)}\bigr)$.

\subsection{Law 1: Brownian particles}\label{sec:law1}
Let $Y(t)=\bF(t)\mathbb{T}^3$ be a 3D Lees--Edwards periodic shear cell of fixed volume $V=L_x L_y L_z>0$ with torus $\mathbb{T}^3=(\mathbb{R}/L_x\mathbb{Z})\times(\mathbb{R}/L_y\mathbb{Z})\times(\mathbb{R}/L_z\mathbb{Z})$, lattice shifts $\mathbf{m}\in L_x\mathbb{Z}\times L_y\mathbb{Z}\times L_z\mathbb{Z}$ (Euclidean minimum-image convention), and cell phase $s=(\dot{\gamma}t L_y/L_x)\bmod 1\in[0,1)$ (remapping period $T_{\mathrm{LE}}=L_x/(\dot{\gamma}L_y)$), undergoing homogeneous linear simple shear $\bu_\infty(\bx)=\bL\bx$ with $\bL=\dot{\gamma}\,\hat{\be}_x\otimes\hat{\be}_y$ ($\dot{\gamma}>0$), $\bE=\sym(\bL)$, and $\bF(t)=\bI+\dot{\gamma}t\,\hat{\be}_x\otimes\hat{\be}_y$ ($\det\bF=1$, $\dd\bQ=\dd\bX$), containing $N\ge 2$ spherical colloids of radii $a_1,\dots,a_N>0$ ($\bar{a}:=(\frac{1}{N}\sum_{i=1}^N a_i^3)^{1/3}$, $\phi=\frac{1}{V}\sum_{i=1}^N \frac{4}{3}\pi a_i^3\in(0,1)$) in a solvent of viscosity $\mu_0>0$ at temperature $T>0$. 
In comoving coordinates $\bQ=(\bq_1,\dots,\bq_N)\in\mathbb{T}^{3N}$ with $\bx_i=\bF(t)\bq_i$ and image separations $\br_{ij,\mathbf{m}}(\bQ,t)=\bF(t)(\bq_j-\bq_i+\mathbf{m})$ (writing $\br_{ij}$ for the minimum-image separation), on each smooth contact face $|\br_{ij,\mathbf{m}}|=b_{\mathrm{hc},i}+b_{\mathrm{hc},j}$ (outward physical normal $\hat{\bn}_{\mathrm{out}}$ on $\partial\mathcal{C}_N(t)$), define the globally single-valued normal boundary speeds
\[
v_{\mathrm{aff},\partial}:=(\bL\br_{ij,\mathbf{m}})\cdot(-\hat{\br}_{ij,\mathbf{m}})/\sqrt{2}, \qquad
u_{\mathrm{sh},\partial}:=v_{\mathrm{aff},\partial}+(\bC(\bX):\bE)\cdot\hat{\bn}_{\mathrm{out}}.
\]
We write $\mathcal{C}_N^{\bQ}(t)$ for the set of admissible configurations in comoving coordinates, defined below for each model, and $\mathcal{C}_N(t)$ for its image under $\bF(t)$ in physical coordinates. We consider three models:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Model~\textup{(a)} (smooth no-slip hydrodynamic hard spheres, $b_{\mathrm{hc},i}=a_i$):} Assume $2\max_i a_i<\min(L_x,L_y,L_z)$ (preventing self-image contacts at all phases $s\in[0,1)$) and $\inf_{s\in[0,1)}|\mathcal{C}_N^{\bQ}(s)|>0$ with piecewise-$C^1$ Lipschitz boundary on
\[
\mathcal{C}_N^{\bQ}(t):=\bigl\{\bQ\in\mathbb{T}^{3N}:|\br_{ij,\mathbf{m}}(\bQ,t)|>a_i+a_j\ \forall\,(i,j,\mathbf{m})\neq(i,i,\mathbf{0})\bigr\}.
\]
Here $\widetilde{\bR}_{FU}(\bX)=\widetilde{\bR}_{FU}(\bX)^\top\succ\mathbf{0}$ and $\bM(\bX):=\widetilde{\bR}_{FU}(\bX)^{-1}\succ\mathbf{0}$ on all of $\mathbb{R}^{3N}$ arise from the constrained full-cell zero-mean-flux Stokes minimization over $\mathcal{W}_{\mathrm{per}}(\bW):=\{\bw\in H^1_{\mathrm{per}}(Y;\mathbb{R}^3):\allowbreak\nabla\cdot\bw=0,\,\allowbreak\bw|_{B_i}=\bW_i+\bOmega_i\times\br_i,\,\allowbreak\int_Y\bw\dd x=\mathbf{0}\}$~\cite{Hasimoto1959,BradyPhillipsLesterBossis1988,DuerinckxGloria2022Sed,Felderhof1976,KimKarrila1991}, whose Euler--Lagrange equation $-\nabla\cdot\bsigma_{\mathrm{per}}+\boldsymbol{\lambda}=\mathbf{0}$ ($\boldsymbol{\lambda}=\frac{1}{|\Omega_f|}\sum_{j=1}^N\bF_j^{\mathrm{per}}$, where $\bF_i^{\mathrm{per}}:=-\int_{\partial B_i}\bsigma_{\mathrm{per}}\bn_i\dd S$ denotes the external force that balances the periodic fluid traction) defines the exact conjugate forces $\widetilde{\bF}_i:=\bF_i^{\mathrm{per}}+\frac{|B_i|}{|\Omega_f|}\sum_{j=1}^N\bF_j^{\mathrm{per}}$ (symmetric on $\mathbb{R}^{3N}$, reducing to $\bF_i^{\mathrm{per}}$ on $\sum_j\bF_j^{\mathrm{per}}=\mathbf{0}$), conjugate shear drift $\bC(\bX):=\bM(\bX)\widetilde{\bR}_{FE}(\bX)$ (where $\widetilde{\bR}_{FE}(\bX):\bE$ are the conjugate forces that the imposed strain exerts on particles that do not move relative to the affine flow), and high-frequency viscosity $\mu_\infty(\bX)$, that is, the effective viscosity in Stokes flow of the frozen arrangement $\bX$ with force- and torque-free particles; its hydrodynamic stress $\bar{\bSigma}_\infty$ satisfies $\bar{\bSigma}_\infty:\bE=2\mu_\infty|\bE|^2$. Because global $C^1(\overline{\mathcal{C}_N(t)})$ regularity under lubrication degeneracy remains open (and may fail physically at high $\Pe$ or multi-body corners; Remark~\ref{rem:thm1}(iii)), model~\textup{(a)} is conditional on two separate standing postulates for all $N\ge 2$: global $C^1(\overline{\mathcal{C}_N(t)})$ boundary-trace regularity of $\Psi$ and vanishing normal contact drift $u_{\mathrm{sh},\partial}|_{\partial\mathcal{C}_N}\equiv 0$.
\item \emph{Model~\textup{(b)} (penetrable soft colloids, $\partial\mathcal{C}_N=\emptyset$):} $\mathcal{C}_N^{\bQ}(t)=\mathbb{T}^{3N}$ with smooth lattice-covariant $Y(t)^N$-periodic $\bM(\bX)\succ\mathbf{0}$ and $\bC\in C^1$ ($\mu_\infty=\mu_0$ when free-draining), equipped with the conjugate stress law~\eqref{eq:pf1_bb}.
\item \emph{Model~\textup{(c)} (excluded-annulus $b_{\mathrm{hc},i}>a_i$ or free-draining hard-core colloids):} Assume $2\max_i b_{\mathrm{hc},i}\allowbreak<\min(L_x,L_y,L_z)$ and $\inf_{s\in[0,1)}|\mathcal{C}_N^{\bQ}(s)|>0$ with piecewise-$C^1$ Lipschitz boundary across $s\in[0,1)$ on $\mathcal{C}_N^{\bQ}(t)=\{\bQ\in\mathbb{T}^{3N}:\allowbreak|\br_{ij,\mathbf{m}}(\bQ,t)|>b_{\mathrm{hc},i}+b_{\mathrm{hc},j}\ \allowbreak\forall\,(i,j,\mathbf{m})\neq(i,i,\mathbf{0})\}$, where either a steric annulus separates contact from the hydrodynamic surface or hydrodynamic interactions are omitted ($\bC\equiv\mathbf{0}$, $\bM=\mathrm{diag}(M_{0,i}\bI)$, $\mu_\infty=\mu_0$), so $u_{\mathrm{sh},\partial}\not\equiv 0$ on $\partial\mathcal{C}_N$.
\end{itemize}
Let $U(\bX;Y(t))$ be any $C^1$ conservative potential on $Y(t)^N$ that is translation-invariant and \emph{jointly rotation-invariant} under simultaneous rigid rotation of particle positions and the periodic lattice, $(\bX,Y(t))\mapsto(\bR\bX,\bR Y(t))$ (in particular, a general many-body periodic potential or a pair lattice sum $U(\bX;Y(t))=\frac{1}{2}\sum'_{i,j,\mathbf{m}}u(|\br_{ij,\mathbf{m}}|)$, where the prime omits the terms $(i,i,\mathbf{0})$), such that its comoving material derivative $\partial_t\tilde{U}(\bQ,t):=\partial_t[U(\bF(t)\bQ;Y(t))]|_{\bQ}$ is single-valued and continuous on $\mathbb{T}^{3N}$ ($C^1$ if $U\in C^2(Y(s)^N)$ uniformly in $s\in[0,1)$), reducing for pair potentials to $\partial_t\tilde{U}=\frac{1}{2}\sum'_{i,j,\mathbf{m}}\nabla_{\br}u(\br_{ij,\mathbf{m}})\cdot(\bL\br_{ij,\mathbf{m}})$.

Assume the $T_{\mathrm{LE}}$-periodic---modulo the well-defined Lees--Edwards torus automorphism $\mathcal{A}:(\bq_i^-)_x\mapsto(\bq_i^+)_x=(\bq_i^-)_x+(L_x/L_y)(\bq_i^-)_y\bmod L_x$ (inverse $\mathcal{A}^{-1}$ carrying $-(L_x/L_y)$), preserving $\bx_i\equiv\bF(T_{\mathrm{LE}})\bq_i^-\equiv\bq_i^+\pmod{L_x\mathbb{Z}\times L_y\mathbb{Z}\times L_z\mathbb{Z}}$ and obeying $\tilde{\Psi}(\bQ,t+T_{\mathrm{LE}})=\tilde{\Psi}(\mathcal{A}\bQ,t)$ for all $t$ under continuous unreset $\bF(t)$ (equivalently identifying $(\bQ,1)\sim(\mathcal{A}\bQ,0)$ on the quotient manifold $\mathcal{M}=(\mathbb{T}^{3N}\times[0,1])/\!\sim$)---or statistically stationary density $\tilde{\Psi}(\bQ,t)=\Psi(\bF(t)\bQ,t)>0$ ($\int_{\mathcal{C}_N^{\bQ}(t)}\tilde{\Psi}\dd\bQ=1$) is $C^1$ with valid boundary traces justifying integration by parts on $\partial\mathcal{C}_N(t)$ and obeys
\begin{equation}
\begin{gathered}
\partial_t\tilde{\Psi} + \nabla_{\bX}\cdot\bJ_{\mathrm{rel}} = 0 \quad\text{in }\mathcal{C}_N^{\bQ}(t), \qquad \bJ_{\mathrm{rel}}:=\Psi(\bC(\bX):\bE) - \Psi\bM(\bX)\nabla_{\bX}\Phi, \\
\bJ_{\mathrm{rel}}\cdot\hat{\bn}_{\mathrm{out}}+\Psi\,v_{\mathrm{aff},\partial}=0\quad\text{on }\partial\mathcal{C}_N(t),
\end{gathered}
\label{eq:thm1_smol}
\end{equation}
with $\Phi:=k_B T\ln\Psi+U$, finite free energy $\mathcal{F}[\Psi](t):=\int_{\mathcal{C}_N^{\bQ}(t)}\tilde{\Psi}\tilde{\Phi}\dd\bQ$, finite entropy production, and $L^1$-integrability of the separated bulk, configuration-divergence, and boundary-trace terms entering integration by parts ($\Psi\partial_t\tilde{U},\Psi(\bC:\bE)\cdot\nabla_{\bX}U,\Psi\nabla_{\bX}\cdot(\bC:\bE)\in L^1(\mathcal{C}_N(t))$ and $\Psi v_{\mathrm{aff},\partial},\Psi u_{\mathrm{sh},\partial}\in L^1(\partial\mathcal{C}_N(t))$).

Assume across all three models~\textup{(a)--(c)} that $\bar{\bSigma}=\langle\bar{\bSigma}_\infty\rangle_\Psi+\bar{\bSigma}^{\mathrm{th}}$ obeys the conjugate thermodynamic stress-power law~\eqref{eq:pf1_bb}~\cite{Batchelor1970,Batchelor1977,Brady1993} as a standing constitutive hypothesis (noting that in model~\textup{(a)}, Lorentz reciprocity~\cite{Felderhof1976,KimKarrila1991} establishes symmetry of the Stokes resistance blocks, while a full microscopic derivation of thermal stresslets and noise-induced drift additionally requires consistent stochastic conventions, and global $C^1(\overline{\mathcal{C}_N(t)})$ boundary-trace regularity and $u_{\mathrm{sh},\partial}|_{\partial\mathcal{C}_N}\equiv 0$ are explicit standing hypotheses for all $N\ge 2$), with $\mu_{\mathrm{eff}}(\Pe):=\langle\bar{\bSigma}:\bE\rangle/(2|\bE|^2)$, $\Pe:=6\pi\mu_0\bar{a}^3\dot{\gamma}/(k_B T)$, and assume long-time averages $\langle\cdot\rangle:=\lim_{\tau\to\infty}\tau^{-1}\int_0^\tau(\cdot)\dd t$ exist with $\lim_{\tau\to\infty}\tau^{-1}[\mathcal{F}[\Psi]]_0^\tau=0$.

The end of part~\textup{(ii)} of the theorem concerns a single pair of particles of radius $a$ in $\mathbb{R}^3$. There $\tilde{\br}:=\br/a$ is the scaled separation, and $g$ is the pair distribution function, that is, the pair density divided by its value at infinity. At the end of part~\textup{(iii)}, $\bM_{\mathrm{rel}}:=2M_0\bI$ with $M_0:=(6\pi\mu_0 a)^{-1}$ is the relative mobility of the pair, and $\varphi_1$ is the multiple of $\psi$ given in Section~\ref{sec:proof1}, Step~5a.

\begin{theorem}[3D Many-Body Brownian Colloidal Smoluchowski--Stokes Law]
\label{thm:1}
Under the setup above, for arbitrary $N\ge 2$, feasible $\phi\in(0,1)$, $\Pe\in(0,\infty)$, $U\in C^1$, and $\bM\succ\mathbf{0}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \parthead{(Viscosity--Entropy-Production Partition.)} At every instant $t$,
\begin{equation}
\frac{\mathrm{d}}{\mathrm{d}t}\mathcal{F}[\Psi](t) = V\,\bar{\bSigma}^{\mathrm{th}}(t):\bE - \int_{\mathcal{C}_N(t)}\Psi\,\nabla_{\bX}\Phi^\top\bM(\bX)\nabla_{\bX}\Phi\dd\bX.
\label{eq:thm1_free_energy}
\end{equation}
Whenever $\langle\mathrm{d}\mathcal{F}/\mathrm{d}t\rangle=0$,
\begin{equation}
\mu_{\mathrm{eff}}(\Pe) = \langle\mu_\infty(\bX)\rangle_\Psi + \underbrace{\frac{1}{2V|\bE|^2}\left\langle\int_{\mathcal{C}_N(t)}\Psi\,\nabla_{\bX}\Phi^\top\bM(\bX)\nabla_{\bX}\Phi\dd\bX\right\rangle}_{\Delta\mu_{\mathrm{therm}}(\Pe)\ge 0} \ge \langle\mu_\infty(\bX)\rangle_\Psi,
\label{eq:thm1_partition}
\end{equation}
where $\langle\mu_\infty(\bX)\rangle_\Psi:=\bigl\langle\int_{\mathcal{C}_N(t)}\Psi(\bX,t)\mu_\infty(\bX)\dd\bX\bigr\rangle$ explicitly incorporates both the instantaneous $\Psi(\cdot,t)$ expectation and the outer phase/time average $\langle\cdot\rangle$. In model~\textup{(a)}, $\mu_\infty(\bX)\ge\mu_0(1-\phi)^{-1}$ pointwise; since a general finite periodic configuration need not possess a macroscopically isotropic effective viscosity tensor, for any \emph{frozen} configuration or \emph{frozen} sampling distribution $\Psi$ (distinct from a loading-dependent nonequilibrium distribution $\Psi(\cdot;\bR\bE\bR^\top)$, which cannot be pulled through the rotational average), the $\mathrm{SO}(3)$-orientation average of $\langle\mu_\infty\rangle_\Psi$ over rotated strain-rate loadings obeys $\ge\mu_{\mathrm{HS}}(\phi)$ directly via Milton--Kohn's incompressible deviatoric trace bound~\cite{MiltonKohn1988} and the AM--HM inequality (reduced explicitly in Theorem~\ref{thm:3}(i)), while $\langle\mu_\infty\rangle_\Psi\ge\mu_{\mathrm{HS}}(\phi)$ holds directly whenever the effective Stokes tensor is macroscopically isotropic (e.g.\ for macro-homogeneous statistically isotropic ergodic ensembles in the bulk limit~\cite{HashinShtrikman1963,KellerRubenfeldMolyneux1967}). For a $T_{\mathrm{LE}}$-periodic solution (or for the \emph{invariant-law expectation} of a statistically stationary solution under an invariant probability law with integrable entropy production---explicitly distinct from a vanishing time average along one trajectory of a non-ergodic process, where only ergodicity identifies the trajectory average with the invariant-law expectation), $\Delta\mu_{\mathrm{therm}}(\Pe)=0$ iff $\nabla_{\bX}\Phi\equiv\mathbf{0}$ a.e.\ (and a.s.\ under the invariant law).

\item \parthead{(Soft-Potential $O(\Pe^{-1})$/$O(\Pe^{-2})$ Ceilings, Exact $C^2$ Identity, and Contact-Layer Escape.)}
Throughout part~\textup{(ii)}, fix the constitutive family $(U,\bM,\bC,T,\{a_i\},Y)$ (or impose uniform-in-$\dot{\gamma}$ bounds on $(U,\bM,\bC)$) as the imposed rate $\dot{\gamma}$ varies. In model~\textup{(b)} ($\partial\mathcal{C}_N=\emptyset$), if $C_U:=\sup_{\bQ,s}|\partial_t\tilde{U}+(\bC:\bE)\cdot\nabla_{\bX}U|/|\bE|<\infty$ and $C_H:=\sup_{\bQ,s}|\nabla_{\bX}\cdot\bC|_F<\infty$ uniformly at fixed $T>0$, then independently of $\Psi$ and $\Pe$,
\begin{equation}
0 \le \Delta\mu_{\mathrm{therm}}(\Pe) \le \frac{C_U + k_B T\,C_H}{2V|\bE|} = \frac{3\sqrt{2}\,\pi\mu_0\bar{a}^3(C_U+k_B T\,C_H)}{V\,k_B T}\cdot\frac{1}{\Pe}.
\label{eq:thm1_soft_general}
\end{equation}
For free-draining ($\bC\equiv\mathbf{0}$) pair potentials $U=\frac{1}{2}\sum'_{i,j,\mathbf{m}}u(|\br_{ij,\mathbf{m}}|)$ under any homogeneous traceless $\bL$ ($\bE=\sym(\bL)\neq\mathbf{0}$), $|V\,\bar{\bSigma}^{\mathrm{th}}(t):\bE|\le\|\bE\|_{\mathrm{op}}\langle\frac{1}{2}\sum'_{i,j,\mathbf{m}}|r_{ij,\mathbf{m}}u'(r_{ij,\mathbf{m}})|\rangle_{\Psi(t)}$ instantaneously, and whenever long-time averaging yields $\langle\mathrm{d}\mathcal{F}/\mathrm{d}t\rangle=0$,
\begin{equation}
0 \le \Delta\mu_{\mathrm{therm}}(\Pe) \le \frac{\|\bE\|_{\mathrm{op}}}{2V|\bE|^2}\left\langle\frac{1}{2}\sum'_{i,j,\mathbf{m}}|r_{ij,\mathbf{m}}u'(r_{ij,\mathbf{m}})|\right\rangle_\Psi.
\label{eq:thm1_soft_virial}
\end{equation}
If $\mathrm{supp}(u')\subseteq[0,r_c]$ ($r_c<\frac{1}{2}\min(L_x,L_y,L_z)$) with $W_{\max}:=\sup_{r>0}|ru'(r)|<\infty$ and mean coordination $\langle z_{\mathrm{int}}\rangle_\Psi:=\frac{2}{N}\langle\#\{i<j:|\br_{ij}|\le r_c\}\rangle_\Psi$ ($n=N/V$), simple shear gives
\begin{equation}
0 \le \Delta\mu_{\mathrm{therm}}(\Pe) \le \frac{n\,\langle z_{\mathrm{int}}\rangle_\Psi\,W_{\max}}{4\dot{\gamma}} = \frac{3\pi\mu_0 n\bar{a}^3\,\langle z_{\mathrm{int}}\rangle_\Psi\,(W_{\max}/k_B T)}{2\,\Pe}.
\label{eq:thm1_soft_pair}
\end{equation}
Whenever $\nabla_{\bX}\cdot\bC\equiv\mathbf{0}$ (e.g.\ free-draining $\bC\equiv\mathbf{0}$, or a nonzero solenoidal pair drift such as $\bC(\bX):\bE=(\bv(\br_{12}),-\bv(\br_{12}))$ for $N=2$ with $\bv(\br)=\dot{\gamma}\nabla_{\br}\times\boldsymbol{\psi}(\br)$ for any smooth periodic $\boldsymbol{\psi}$; note that full hydrodynamic interactions generally violate $\nabla_{\bX}\cdot\bC\equiv\mathbf{0}$, e.g.\ nonzero pair drift divergence $W(r)$) and $\langle\mathrm{d}\mathcal{U}/\mathrm{d}t\rangle=0$ ($\mathcal{U}[\Psi]:=\int_{\mathbb{T}^{3N}}\tilde{\Psi}\tilde{U}\dd\bQ$) in model~\textup{(b)}, $U\in C^1(Y(s)^N)$ uniformly in $s\in[0,1)$ already gives $\Delta\mu_{\mathrm{therm}}(\Pe)\le\langle\nabla_{\bX}U^\top\bM\nabla_{\bX}U\rangle_\Psi/(2V|\bE|^2)=O(\Pe^{-2})$. If additionally $U\in C^2(Y(s)^N)$ and $\bM\in C^1(Y(s)^N)$ uniformly in $s\in[0,1)$ in model~\textup{(b)} with $\langle\mathrm{d}\mathcal{U}/\mathrm{d}t\rangle=0$, then for arbitrary $\bC\in C^1(Y(s)^N)$,
\begin{equation}
\Delta\mu_{\mathrm{therm}}(\Pe) = \frac{1}{2V|\bE|^2}\left\langle\nabla_{\bX}U^\top\bM\nabla_{\bX}U - k_B T\,\nabla_{\bX}\cdot(\bM\nabla_{\bX}U)\right\rangle_\Psi - \frac{k_B T}{2V|\bE|^2}\left\langle\nabla_{\bX}\cdot(\bC:\bE)\right\rangle_\Psi,
\label{eq:thm1_pe2_exact}
\end{equation}
giving for $\nabla_{\bX}\cdot\bC\equiv\mathbf{0}$ the \emph{a priori}, $\Psi$-independent $N$-body ceiling
\[
0 \le \Delta\mu_{\mathrm{therm}}(\Pe) \le \frac{\sup_{s\in[0,1),\,\bX\in Y(s)^N}\!\bigl[\nabla_{\bX}U^\top\bM\nabla_{\bX}U - k_B T\,\nabla_{\bX}\cdot(\bM\nabla_{\bX}U)\bigr]}{2V|\bE|^2} = O(\Pe^{-2}).
\]
For the stationary whole-space ($\mathbb{R}^3$, model~\textup{(b)}) free-draining dilute pair PDE $\nabla_{\tilde{\br}}\cdot\bJ=0$ with $\bJ:=\Pe\,\hat{\bL}\tilde{\br}\,g-2(\nabla g+g\nabla\tilde{u})$ under any homogeneous traceless $\bL$ with \emph{nonzero symmetric strain rate} $|\bE|>0$ ($\dot{\gamma}_{\mathrm{char}}>0$, $\hat{\bL}:=\bL/\dot{\gamma}_{\mathrm{char}}$, $\hat{\bE}:=\sym(\hat{\bL})\neq\mathbf{0}$, $\Pe:=6\pi\mu_0 a^3\dot{\gamma}_{\mathrm{char}}/(k_B T)$), radial $\tilde{u}:=u/(k_B T)\in C^2(\mathbb{R}^3)$ obeying $\lim_{\tilde{r}\to\infty}\tilde{r}^2\tilde{u}'(\tilde{r})=0$ and $\tilde{r}^3\tilde{u}'(\tilde{r}),\tilde{r}^2(\tilde{u}')^2,\tilde{r}^2\Delta\tilde{u}\in L^1((0,\infty))$, spatial normalization $g(\tilde{\br})\to 1$, finite entropy production, and vanishing large-radius boundary integrals $\lim_{R\to\infty}\int_{\partial B_R}[(\ln g+\tilde{u})\bJ-g\,\Pe\,\hat{\bL}\tilde{\br}]\cdot\bn\dd S=0$ and $\lim_{R\to\infty}\int_{\partial B_R}\tilde{u}\,\bJ\cdot\bn\dd S=0$, a uniform bound $0\le g(\tilde{\br};\Pe)\le\bar{g}_{\max}<\infty$ yields
\begin{equation}
\begin{aligned}
0 \le \frac{\Delta\mu_{\mathrm{therm}}(\Pe)}{\mu_0\phi^2}
&\le \frac{27\,\bar{g}_{\max}}{4|\hat{\bE}|^2\,\Pe^2}\int_0^\infty\tilde{r}^2\bigl(\tilde{u}'(\tilde{r})\bigr)^2\dd\tilde{r} \\
&\le \frac{27\,\bar{g}_{\max}}{4|\hat{\bE}|^2\,\Pe^2}\int_0^\infty\tilde{r}^2\bigl((\tilde{u}'(\tilde{r}))^2-\Delta_{\tilde{\br}}\tilde{u}(\tilde{r})\bigr)_+\dd\tilde{r}, \\
\lim_{\Pe\to\infty}\Pe^2\,\frac{\Delta\mu_{\mathrm{therm}}(\Pe)}{\mu_0\phi^2}
&= \frac{27}{4|\hat{\bE}|^2}\int_0^\infty\tilde{r}^2\bigl(\tilde{u}'(\tilde{r})\bigr)^2\dd\tilde{r} \quad (\text{conditionally when }g(\tilde{\br};\Pe)\to 1\text{ a.e.}),
\end{aligned}
\label{eq:thm1_pe2_asymp}
\end{equation}
where the sharper first ceiling requires only $C^1$ regularity (no positive-part Laplacian term) and the limit holds conditionally under $g\to 1$ a.e.\ (which is not expected in general elliptic flows with closed streamlines).
When $\partial\mathcal{C}_N\neq\emptyset$, setting $\widehat{u}_{\mathrm{sh},\partial}:=u_{\mathrm{sh},\partial}/\dot{\gamma}$ isolates the contact-layer contribution
\begin{equation}
\Delta\mu_{\mathrm{therm}}^{\partial}(\Pe)
= \frac{k_B T}{V\dot{\gamma}}\,\widehat{I}(\Pe)
= \frac{6\pi\mu_0\bar{a}^3}{V\,\Pe}\,\widehat{I}(\Pe), \qquad
\widehat{I}(\Pe):=\left\langle\oint_{\partial\mathcal{C}_N}\Psi\,\widehat{u}_{\mathrm{sh},\partial}\dd S\right\rangle,
\label{eq:thm1_hard_escape}
\end{equation}
which vanishes identically under model~\textup{(a)}'s no-slip postulate, whereas in model~\textup{(c)} $\widehat{u}_{\mathrm{sh},\partial}\not\equiv 0$ permits $\Delta\mu_{\mathrm{therm}}^{\partial}$ to escape $O(\Pe^{-1})$ whenever $\widehat{I}(\Pe)=\omega(1)$ (requiring separate bulk control for total $\Delta\mu_{\mathrm{therm}}$, which holds automatically when $U\equiv 0,\bC\equiv\mathbf{0}$).

\item \parthead{(Periodic Weak-Form Zero-Shear $\Pe\to 0$ Variational Principle.)}
Assume $(\bM,\bC)$ depend solely on the instantaneous periodic geometry and that either $\mathcal{C}_N(s)$ is connected across $s\in[0,1)$ or it decomposes into \emph{persistent} disconnected components $\{\mathcal{C}_{N,\alpha}(s)\}$ that neither split nor merge across $s\in[0,1)$ and whose conserved mass assignment $m_\alpha=\int_{\mathcal{C}_{N,\alpha}(s)}\Psi\dd\bX>0$ is preserved across each cycle of the component permutation induced by $\mathcal{A}$ (arbitrary component splitting and merging in crowded packings is not covered). On connected $\mathcal{C}_N(s)$, set $Z(s):=\int_{\mathcal{C}_N^{\bQ}(s)}e^{-\tilde{U}/(k_B T)}\dd\bQ$, $\Psi_{\mathrm{eq}}(\bX,s):=Z(s)^{-1}e^{-U(\bX)/(k_B T)}\mathbf{1}_{\mathcal{C}_N(s)}$, and $\mathcal{F}_{\mathrm{eq}}(s):=-k_B T\ln Z(s)$ (on persistent disconnected components, set $\Psi_{\mathrm{eq}}|_{\mathcal{C}_{N,\alpha}}:=m_\alpha Z_\alpha(s)^{-1}e^{-U/(k_B T)}$ with $Z_\alpha(s):=\allowbreak\int_{\mathcal{C}_{N,\alpha}^{\bQ}(s)}e^{-\tilde{U}/(k_B T)}\dd\bQ$ and $\mathcal{F}_{\mathrm{eq}}(s):=k_B T\sum_\alpha m_\alpha\ln(m_\alpha/Z_\alpha(s))$, quotient out one constant per component, and replace $\bar{\psi}$ by componentwise centering $\bar{\psi}_\alpha:=m_\alpha^{-1}\int_{\mathcal{C}_{N,\alpha}(s)}\Psi_{\mathrm{eq}}\psi\dd\bX$ on each $\mathcal{C}_{N,\alpha}(s)$ in $L_{\mathrm{sh}}^{(s)}(\psi)$ below). Let $\mathcal{H}_{\bM}(s)$ be the abstract Hilbert completion of $C^\infty_{\mathrm{per}}(\overline{\mathcal{C}_N(s)})/\mathbb{R}$ under $\|\psi\|_{\bM}^2:=\frac{1}{V}\allowbreak\int_{\mathcal{C}_N(s)}\Psi_{\mathrm{eq}}\nabla\psi^\top\bM\nabla\psi\dd\bX$, and assume the constant-invariant weak shear functional ($\bar{\psi}:=\int_{\mathcal{C}_N(s)}\Psi_{\mathrm{eq}}\psi\dd\bX$)
\begin{align*}
L_{\mathrm{sh}}^{(s)}(\psi) &:= \frac{1}{V}\int_{\mathcal{C}_N(s)}\!\Psi_{\mathrm{eq}}(\bC:\bE)\cdot\nabla_{\bX}\psi\dd\bX \\
&\quad + \frac{1}{V k_B T}\int_{\mathcal{C}_N(s)}\!\Psi_{\mathrm{eq}}(\psi-\bar{\psi})\,\partial_t\tilde{U}\dd\bX + \frac{1}{V}\oint_{\partial\mathcal{C}_N(s)}\!\Psi_{\mathrm{eq}}(\psi-\bar{\psi})\,v_{\mathrm{aff},\partial}\dd S
\end{align*}
extends continuously to $\mathcal{H}_{\bM}(s)$. Writing $r_{\dot{\gamma}}:=\Psi/\Psi_{\mathrm{eq}}$, assume as $\dot{\gamma}\to 0$: (a)~$\|r_{\dot{\gamma}}-1\|_{L^\infty(\mathcal{C}_N(s))}\to 0$; (b)~$\dot{\gamma}^{-1}(r_{\dot{\gamma}}-1)\to\hat{\varphi}$ in $\mathcal{H}_{\bM}(s)$; (c)~$\dot{\gamma}^{-1}\int_{\mathcal{C}_N^{\bQ}(s)}\psi\,\partial_t(\tilde{\Psi}-\tilde{\Psi}_{\mathrm{eq}})|_{\bQ}\dd\bQ\to 0$ for every $\psi\in C^\infty_{\mathrm{per}}(\overline{\mathcal{C}_N(s)})$; and (d)~$\dot{\gamma}^{-2}\frac{\mathrm{d}}{\mathrm{d}t}(\mathcal{F}[\Psi](t)-\mathcal{F}_{\mathrm{eq}}(s))\to 0$. Then the instantaneous irreversible zero-shear excess $\Delta\mu_{\mathrm{therm}}^{(0)}(s):=\lim_{\dot{\gamma}\to 0}\frac{(\bar{\bSigma}^{\mathrm{th}}(s,\dot{\gamma})-\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s)):\bE}{2|\bE|^2}$ (subtracting the reversible equilibrium cell-skew stress $\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s):\bE=-\frac{k_B T L_y}{V L_x}\frac{Z'(s)}{Z(s)}\dot{\gamma}$ on connected $\mathcal{C}_N(s)$, or componentwise $\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s):\bE=-\frac{k_B T L_y}{V L_x}\dot{\gamma}\sum_\alpha m_\alpha\frac{Z_\alpha'(s)}{Z_\alpha(s)}$ on disconnected components, whose period integral over $s\in[0,1)$ vanishes identically when $m_\alpha$ is preserved across cycles of $\mathcal{A}$) obeys
\begin{align}
\Delta\mu_{\mathrm{therm}}^{(0)}(s)
&= \sup_{\psi\in \mathcal{H}_{\bM}(s)\setminus\{0\}} \frac{\bigl(L_{\mathrm{sh}}^{(s)}(\psi)\bigr)^2}{2|\bE|^2\cdot\frac{1}{V}\int_{\mathcal{C}_N(s)}\Psi_{\mathrm{eq}}\,\nabla\psi^\top\bM\nabla\psi\dd\bX} \notag\\
&= \inf_{\substack{\bq\in L^2_{\Psi_{\mathrm{eq}}\bM^{-1}}(\mathcal{C}_N(s)) \\ \frac{1}{V}\int\Psi_{\mathrm{eq}}\bq\cdot\nabla\psi\dd\bX=L_{\mathrm{sh}}^{(s)}(\psi)\ \forall\psi\in\mathcal{H}_{\bM}(s)}}
\frac{1}{2V|\bE|^2}\int_{\mathcal{C}_N(s)}\Psi_{\mathrm{eq}}\,\bq^\top\bM^{-1}\bq\dd\bX,
\label{eq:thm1_linear_var}
\end{align}
with period average $\Delta\mu_{\mathrm{therm}}(0)=\int_0^1\Delta\mu_{\mathrm{therm}}^{(0)}(s)\dd s$ under uniform integrability in $s\in[0,1)$. For smooth uniformly elliptic model~\textup{(b)} ($U,\bM,\bC\in C^\infty(\mathcal{M})$ on $\mathcal{M}=(\mathbb{T}^{3N}\times[0,1])/\!\sim$, $\bM\succeq m_0\bI$, $\partial\mathcal{C}_N=\emptyset$), hypotheses~\textup{(a)--(d)} and uniform integrability hold unconditionally (Section~\ref{sec:proof1}). In the dilute exterior free-draining hard-sphere pair model ($b_{\mathrm{hc}}=a$), the exterior scalar test potential $\psi(\br)\propto(\hat{\br}\cdot\bE\cdot\hat{\br})/r^3$ attains the primal supremum while its mobility-weighted gradient $\bq=k_B T\bM_{\mathrm{rel}}\nabla\varphi_1$ attains the dual infimum, recovering $\Delta\mu_{\mathrm{therm}}^{\mathrm{pair}}(0)=\frac{12}{5}\mu_0\phi^2$ ($\frac{12}{5}\mu_0\phi^2(b_{\mathrm{hc}}/a)^5$ for general $b_{\mathrm{hc}}>a$).
\end{enumerate}
\end{theorem}

\begin{remark}[Limits, counterexamples, and related work for Theorem~\ref{thm:1}]
\label{rem:thm1}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.0em,itemsep=2pt]
\item \emph{Fixed constitutive family, free-draining vs.\ general drift, and extensional remapping:} Freezing $(U,\bM,\bC,T,\{a_i\},Y)$ as $\dot{\gamma}$ varies in part~\textup{(ii)} is necessary (a rate-dependent mobility $\bM_{\dot{\gamma}}=(\dot{\gamma}/\dot{\gamma}_*)\bM_*$ at $\bC\equiv\mathbf{0}$ leaves the rescaled density rate-independent and yields $\Delta\mu_{\mathrm{therm}}\asymp\Pe^{-1}$). Only~\eqref{eq:thm1_soft_general} applies to arbitrary $\bC\in C^1$; the pair-virial ceilings~\eqref{eq:thm1_soft_virial}--\eqref{eq:thm1_soft_pair} require time-averaged free-draining ($\bC\equiv\mathbf{0}$) pair potentials (e.g.\ at $U\equiv 0$, a compressible drift $\bC:\bE=\dot{\gamma}c\sin(q(y_2-y_1))(-\hat{\be}_y,\hat{\be}_y)$ gives $\Delta\mu_{\mathrm{therm}}>0$ while their right-hand sides vanish). Axisymmetric 3D uniaxial extension admits no fixed-orientation $\mathrm{SL}(3,\mathbb{Z})$ periodic remapping as $\tau\to\infty$, though generalized periodic extensional schemes exist~\cite{Hunt2016,Dobson2014,DobsonGeraldo2023} (to which~\eqref{eq:thm1_soft_virial} extends when $(U,Y)$ is jointly rotation-invariant), whereas~\eqref{eq:thm1_pe2_asymp} is posed on $\mathbb{R}^3$. The \emph{a priori} $N$-body ceiling after~\eqref{eq:thm1_pe2_exact} bounds $\Delta\mu_{\mathrm{therm}}$ at fixed $N,T$ without giving a uniform-in-$N$ thermodynamic-limit estimate or bounding $\langle\mu_\infty\rangle_\Psi$.
\item \emph{Weighted space $\mathcal{H}_{\bM}$ and equilibrium cell-skew stress $\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s)$:} Under lubrication degeneracy $M_n\sim h$, $\mathcal{H}_{\bM}(s)$ strictly enlarges $H^1$ (e.g.\ $\psi(h)=h^{1/4}\in\mathcal{H}_{\bM}\setminus H^1$). The reversible term $\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s):\bE$ vanishes identically on $\partial\mathcal{C}_N=\emptyset$ when $U\equiv 0$ (or for $N=2$ with $r_c<\frac{1}{2}\min(L_x,L_y,L_z)$), and for $N=2$ hard spheres with $2(b_{\mathrm{hc},i}+b_{\mathrm{hc},j})<\min(L_x,L_y,L_z)$ and $U\equiv 0$, but can be nonzero when excluded periodic balls overlap at some phases (e.g.\ $b_{\mathrm{hc}}=0.4$ in a rectangular $1\times 1\times 2$ cell keeps the excluded-ball overlaps strictly transverse with a uniformly Lipschitz boundary across all $s\in[0,1)$ [minimum mid-plane lens half-height $\sqrt{0.8^2-0.5}=\sqrt{0.14}\approx 0.3742>0$; the balls around the images $(0,0,0)$ and $(1,1,0)$ touch at $s=\sqrt{1.56}-1\approx 0.2490$, but the point of contact lies strictly inside the excluded ball around $(1,0,0)$] and gives $Z(0)\approx 1.2669>Z(\frac{1}{2})\approx 1.2473$ even at $U\equiv 0$) or for smooth lattice sums at $s\notin\{0,\frac{1}{2}\}$.
\item \emph{Conditional status of model~\textup{(a)}:} Global $C^1(\overline{\mathcal{C}_N(t)})$ boundary-trace regularity and $u_{\mathrm{sh},\partial}|_{\partial\mathcal{C}_N}\equiv 0$ are explicit standing hypotheses across all $N\ge 2$ (unlike boundaryless model~\textup{(b)}, proved unconditionally in Section~\ref{sec:proof1}, Step~5b). Because near-contact lubrication degeneracy ($\bM\hat{\bn}_{\mathrm{out}}=O(h)$, $u_{\mathrm{sh},\partial}=O(h)$) permits zero normal flux even when $\hat{\bn}_{\mathrm{out}}\cdot\nabla_{\bX}\ln\Psi$ diverges at contact (e.g.\ $g(h)=1+h^\alpha$, $0<\alpha<1$, high-$\Pe$ boundary layers $g(2a)\sim\Pe^{0.78}$~\cite{BradyMorris1997}, or multi-body/multi-image corners such as two equal spheres of radius $a=0.26$ in a $1\times 2\times 2$ torus where $\ell_{\min}(s)=1<4a=1.04$ at all phases $s$), global $C^1(\overline{\mathcal{C}_N(t)})$ regularity may fail physically at large $\Pe$ or corners rather than merely remain unproved. In isolated whole-space pair asymptotics~\cite{BradyMorris1997,BergenholtzBradyVicic2002}, formal high-$\Pe$ boundary layers give $\Delta\mu_{\mathrm{therm}}=O(\Pe^{-1})$ while straining-flow $\sim\Pe^{-0.22}$ excess and simple-shear thickening enter through $\langle\mu_\infty\rangle_\Psi$.
\item \emph{Formal high-$\Pe$ plateaus and known zero-shear values:} Following Brady \& Morris~\cite{BradyMorris1997} (Section~3 there), the formal free-draining hard-sphere boundary layer yields $\Delta\mu_{\mathrm{therm}}(\infty)=\frac{8}{5\sqrt{3}}\mu_0\phi^2\approx 0.9238\,\mu_0\phi^2$ in uniaxial extension (where tangential advection on $\{|u|<1/\sqrt{3}\}$ has zero inflow), whereas in simple shear the analogous $\frac{6}{5}\mu_0\phi^2$ ansatz breaks down along the upstream singular line $y=0$~\cite{BradyMorris1997,BergenholtzBradyVicic2002}. At $\Pe\to 0$, $\frac{12}{5}\mu_0\phi^2$ is the exact free-draining zero-frequency coefficient~\cite{RusselSavilleSchowalter1989,CichockiFelderhof1991,BergenholtzBradyVicic2002}, distinct from Batchelor's~\cite{Batchelor1977} hydrodynamic Brownian value ($\approx 0.97\mu_0\phi^2$ / $\approx 6.2\mu_0\phi^2$ total), Cichocki--Felderhof's~\cite{CichockiFelderhof1988LongTime,BergenholtzBradyVicic2002} long-time hydrodynamic refinement ($\approx 0.91\text{--}0.92\mu_0\phi^2$ / $\approx 5.91\text{--}5.92\mu_0\phi^2$), and short-time hydrodynamic viscosity~\cite{BatchelorGreen1972,CichockiFelderhof1988}.
\end{enumerate}
\end{remark}

\subsection{Law 2: narrow gaps and Navier slip}\label{sec:law2}
Let $Y\subset\mathbb{R}^3$ be a periodic cell of volume $V=|Y|>0$ containing $N\ge 1$ closed rigid spheres $B_i=\overline{B(\bx_i,a_i)}$ of arbitrary polydisperse radii $a_i>0$ and Navier-slip lengths $b_i\ge 0$ that are pairwise disjoint across all periodic images, $|(\bx_j+\bL)-\bx_i|>a_i+a_j$ for all $(j,\bL)\neq(i,\mathbf{0})$ (including nonzero periodic self-images when $N=1$), in a connected fluid domain $\Omega_f=Y\setminus\bigcup_{i=1}^N B_i$ of viscosity $\mu_0>0$.

Under imposed $\bE\in\mathbb{R}^{3\times 3}_{\sym,0}$ ($|\bE|>0$), $\bu=\bE\bx+\tilde{\bu}$ ($\tilde{\bu}\in H^1_{\mathrm{per}}(\Omega_f;\mathbb{R}^3)$, $\nabla\cdot\tilde{\bu}=0$, $\int_{\Omega_f}\tilde{\bu}\dd x=\mathbf{0}$) solves $-\nabla\cdot(2\mu_0\be(\bu)-p\bI)=\mathbf{0}$ in $\Omega_f$ with $(\bu-\bV_i-\bomega_i\times\br_i)\cdot\bn_i=0$, $(\bu-\bV_i-\bomega_i\times\br_i)_{\tanpart}=\frac{b_i}{\mu_0}(\bsigma\bn_i)_{\tanpart}$ on $\partial B_i$ ($\br_i:=\bx-\bx_i$, $\bn_i$ outward from $B_i$, reducing to no-slip at $b_i=0$), zero net hydrodynamic force and torque on each $B_i$, and
\[
2\mu_{\mathrm{eff}}|\bE|^2 := \frac{1}{V}\int_{\Omega_f}2\mu_0|\be(\bu)|^2\dd x + \frac{1}{V}\sum_{i:\,b_i>0}\frac{\mu_0}{b_i}\int_{\partial B_i}|(\bu-\bV_i-\bomega_i\times\br_i)_{\tanpart}|^2\dd S.
\]

Let $\mathcal{G}=(\mathcal{V},\mathcal{E})$ be any periodic undirected multigraph on $\{1,\dots,N\}$ whose edges $e=(i,j,\bL_e)$ connect $\bx_i$ to a periodic image $\bx_j+\bL_e$ (permitting shifted self-edges $(j,\bL_e)\neq(i,\mathbf{0})$ as in primitive $N=1$ lattices, and parallel edges across distinct lattice vectors, while containing at most one undirected edge per unordered lifted sphere pair $\{B_i,B_j+\bL_e\}$ modulo $Y$-translations---so $(i,j,\bL_e)$ and $(j,i,-\bL_e)$, in particular $(i,i,+\bL_e)$ and $(i,i,-\bL_e)$, are not both listed). For each edge $e=(i,j,\bL_e)\in\mathcal{E}$, define $\bl_e:=(\bx_j+\bL_e)-\bx_i=\ell_e\hat{\be}_e$ ($\ell_e=a_i+a_j+h_e$, $h_e>0$), harmonic mean radius $a_{\mathrm{hm},e}:=\frac{2a_i a_j}{a_i+a_j}$, mean slip length $\bar{b}_e:=\frac{b_i+b_j}{2}$, and affine elongation $d_e(\bE):=\ell_e(\hat{\be}_e\cdot\bE\cdot\hat{\be}_e)$.

In local cylindrical coordinates $(r,\theta,z)$ centered at the minimum-gap midpoint along $\hat{\be}_e$, define the lifted axisymmetric gap lens $G_e(R_e):=\{(r,\theta,z): 0\le r<R_e,\ -z_i(r)<z<z_j(r)\}\subset\mathbb{R}^3$ of outer radius $R_e\in(0,\min(a_i,a_j))$, bounded below by $B_i$ and above by $B_j+\bL_e$, with $z_k(r):=\frac{h_e}{2}+a_k-\sqrt{a_k^2-r^2}$, $H_e(r):=z_i(r)+z_j(r)$, and mid-surface $z_{m,e}(r):=\frac{z_j(r)-z_i(r)}{2}$.

Assume \textup{\textbf{(H-disj)}}: each lifted open lens $G_e(R_e)$ embeds injectively into $\Omega_f$ modulo $Y$, the open lenses $\{G_e(R_e)\}_{e\in\mathcal{E}}$ are pairwise disjoint in $\Omega_f$ (modulo $Y$), and each $G_e(R_e)$ is disjoint from all periodic images of all spheres other than its two endpoints $B_i$ and $B_j+\bL_e$.

Below, $\mu_{\mathrm{lb}}$ denotes the lower bound for $\mu_{\mathrm{eff}}$ that~\eqref{eq:thm2_network} gives, $C_0$ a universal constant, and $R_{\mathrm{exact},e}$ the exact resistance of the two spheres of the gap $e$ against approach along their line of centers (force divided by speed). In this law, $\bL$ and $\bL_e$ are lattice vectors and not the velocity gradient.

\begin{theorem}[3D Non-Asymptotic Force-Chain Graph-Dual Lubrication \& Navier-Slip Floor]
\label{thm:2}
Under the setup above and \textup{\textbf{(H-disj)}}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \parthead{(Explicit Polydisperse Shifted-Surface Dual Stress Tensor.)} For any smooth shift surface $z_m\in C^1([0,R_e])$ strictly inside the gap ($-z_i(r)<z_m(r)<z_j(r)$, $z_m'(0)=0$; canonically $z_{m,e}=\frac{z_j-z_i}{2}$ for equal slip, or $z_{\mathrm{eff},e}:=z_{m,e}+\frac{H_e}{2}\frac{b_j-b_i}{H_e+b_i+b_j}$ for unequal slip $b_i\neq b_j$) and every $P\in C^2([0,R_e])$ obeying $P'(0)=0$, $P(R_e)=P'(R_e)=0$, and $F_e:=\int_0^{R_e}2\pi r P(r)\dd r>0$, the axisymmetric stress field on $G_e(R_e)$,
\begin{equation}
\begin{gathered}
\sigma_{rr}^{(e)}=\sigma_{\theta\theta}^{(e)}=-P(r), \qquad \sigma_{rz}^{(e)}=\zeta\,P'(r), \qquad \sigma_{r\theta}^{(e)}=\sigma_{\theta z}^{(e)}=0, \\
\sigma_{zz}^{(e)}=-P(r)-\frac{\zeta^2}{2}\Delta_r P(r)+\zeta\,z_m'(r)P'(r), \qquad \zeta:=z-z_m(r),\quad \Delta_r P:=r^{-1}(rP')',
\end{gathered}
\label{eq:thm2_tensor}
\end{equation}
belongs to $L^2(G_e(R_e))$ with finite compliance, satisfies $\nabla\cdot\bsigma^{(e)}\equiv\mathbf{0}$ in $G_e(R_e)$, zero lateral traction $\bsigma^{(e)}\hat{\be}_r\equiv\mathbf{0}$ on $r=R_e$, exact compressive axial forces $-F_e\hat{\be}_e$ on $\partial B_i\cap\partial G_e$ and $+F_e\hat{\be}_e$ on $\partial(B_j+\bL_e)\cap\partial G_e$, identically zero torque about both $\bx_i$ and $\bx_j+\bL_e$, and exact cancellation of $-P(r)$ from $t_{\tanpart}^{(e)}=(\bsigma^{(e)}\bn)\cdot\hat{\bt}$ on both curved caps.

\item \parthead{(Non-Asymptotic Force-Chain Network Lower Bound.)} For any admissible profile with $F_e>0$, define
\begin{equation}
\begin{aligned}
C_e[P] &:= \frac{1}{2\mu_0}\int_{G_e(R_e)}|\btau^{(e)}|^2\dd x + \frac{b_i}{\mu_0}\int_{\partial B_i\cap\partial G_e}|t_{\tanpart}^{(e)}|^2\dd S + \frac{b_j}{\mu_0}\int_{\partial(B_j+\bL_e)\cap\partial G_e}|t_{\tanpart}^{(e)}|^2\dd S > 0, \\
R_{\mathrm{lb},e} &:= \frac{F_e^2}{C_e[P]},
\end{aligned}
\label{eq:thm2_compliance}
\end{equation}
with $\btau^{(e)}=(\bsigma^{(e)})^{\dev}$. Let $\bB\in\mathbb{R}^{3N\times|\mathcal{E}|}$ be the signed equilibrium incidence matrix ($(\bB\bfvec)_i:=-\sum_{e=(i,\cdot,\cdot)}f_e\hat{\be}_e+\sum_{e=(\cdot,i,\cdot)}f_e\hat{\be}_e$), set $\bR_{\mathrm{lb}}:=\mathrm{diag}(R_{\mathrm{lb},e})$, and define the symmetric positive-semidefinite projected resistance operator $\bP_{\ker(\bB)}^{\bR_{\mathrm{lb}}}:=\bR_{\mathrm{lb}}-\bR_{\mathrm{lb}}\bB^\top\allowbreak(\bB\bR_{\mathrm{lb}}\bB^\top)^+\bB\bR_{\mathrm{lb}}$ (not generally idempotent in the Euclidean metric). Then for every finite $h_e>0$ and $b_i\ge 0$,
\begin{equation}
2V\mu_{\mathrm{eff}}|\bE|^2 \ge \max_{\bfvec\in\ker(\bB)}\bigl(2\bfvec^\top\bd(\bE) - \bfvec^\top\bR_{\mathrm{lb}}^{-1}\bfvec\bigr) = \bd(\bE)^\top\bP_{\ker(\bB)}^{\bR_{\mathrm{lb}}}\bd(\bE) \ge 0.
\label{eq:thm2_network}
\end{equation}
Because $\bsigma^{(e)}$ carries purely central axial forces along $\hat{\be}_e$ and $\bR_{\mathrm{lb}}\succ\mathbf{0}$,~\eqref{eq:thm2_network} is strictly positive \emph{if and only if} $\bd(\bE)\notin\mathrm{range}(\bB^\top)$ (equivalently, $\ker(\bB)\neq\{\mathbf{0}\}$ and $\bd(\bE)\not\perp\ker(\bB)$). On any non-empty vertex subset $S\subseteq\mathcal{V}$ with induced edges $\mathcal{E}(S)$, $|\mathcal{E}(S)|>3|S|-3$ (in particular global $|\mathcal{E}|>3N-3$ or a shifted self-edge on $|S|=1$) is sufficient for $\dim\ker(\bB)\ge|\mathcal{E}(S)|-(3|S|-3)\ge 1$ (no generic converse holds on periodic multigraphs; see Remark~\ref{rem:thm2}(i)). For no-slip rigid inclusions ($b_i=0$), this combines with the rigid-extension floor as $\mu_{\mathrm{eff}}\ge\max\{\mu_{\mathrm{lb}},\mu_0(1-\phi)^{-1}\}$; for positive finite slip $b_i>0$,~\eqref{eq:thm2_network} stands without $(1-\phi)^{-1}$ (which fails along a periodic dilute pair sequence with $b/a=(d/a)^5\to\infty$; Section~\ref{sec:proof2}, Step~3b).

\item \parthead{(Asymptotic Matching under Uniform Rim Margin: Reynolds, Fixed-$\xi$ Hocking, and Fixed-$b>0$ Ceiling.)} Fix a uniform outer rim margin $\varepsilon\in(0,1)$ and radius ratio $a_i/a_j$, choose $R_e\le(1-\varepsilon)\min(a_i,a_j)$ with $R_e/\sqrt{a_{\mathrm{hm},e}h_e}\to\infty$, and use $z_m=z_{m,e}$ for equal slip ($b_i=b_j$). At no-slip ($b_i=b_j=0$) the explicit $C^2$ profile $P_e(r)=(H_e(r)^{-1}-H_e(R_e)^{-1})^2$ obeys
\begin{equation}
\lim_{h_e/a_{\mathrm{hm},e}\to 0}\frac{h_e\,R_{\mathrm{lb},e}(h_e,0)}{\frac{3\pi}{2}\mu_0 a_{\mathrm{hm},e}^2} = 1.
\label{eq:thm2_reynolds}
\end{equation}
For equal slip $b_i=b_j=\bar{b}_e>0$, choosing a fixed smooth cutoff $\chi\in C^2([0,1])$ with $\chi(0)=1,\chi'(0)=0,\chi(1)=0$ ($|\chi'|,|\chi''|\le C$) and $P'_{e,b}(r)\propto -r\,\chi(r/R_e)/[H_e(r)^2(H_e(r)+6\bar{b}_e)]$ yields, in the joint fixed-$\xi_e:=6\bar{b}_e/h_e\in(0,\infty)$ limit, Hocking's~\cite{Hocking1973} thin-film asymptotic
\begin{equation}
R_{\mathrm{lb},e}(h_e,\bar{b}_e) \sim \frac{3\pi\mu_0 a_{\mathrm{hm},e}^2}{2h_e}\cdot\frac{2}{\xi_e}\!\left[\left(1+\frac{1}{\xi_e}\right)\ln(1+\xi_e)-1\right].
\label{eq:thm2_hocking}
\end{equation}
On a fixed regular lens $R_e\asymp a_{\mathrm{hm},e}$ at fixed finite $\bar{b}_e>0$, this trial family gives $R_{\mathrm{lb},e}(h_e,\bar{b}_e)=\frac{\pi\mu_0 a_{\mathrm{hm},e}^2}{2\bar{b}_e}[\ln(6\bar{b}_e/h_e)+O(1)]$, whereas combining~\eqref{eq:pf2_dual} with the impermeability hoop-strain floor (Section~\ref{sec:proof2}, Step~4c) proves for the exact continuum two-sphere normal-approach squeeze resistance $R_{\mathrm{exact},e}$ that
\begin{align*}
\liminf_{h_e\to 0}\frac{R_{\mathrm{exact},e}(h_e,\bar{b}_e)}{\ln(a_{\mathrm{hm},e}/h_e)} &\ge \frac{\pi\mu_0 a_{\mathrm{hm},e}^2}{2\bar{b}_e}+\frac{3\pi\mu_0 a_{\mathrm{hm},e}}{4}, \\
\limsup_{h_e\to 0}\frac{R_{\mathrm{lb},e}(h_e,\bar{b}_e)}{R_{\mathrm{exact},e}(h_e,\bar{b}_e)} &\le \left(1+\frac{3\bar{b}_e}{2a_{\mathrm{hm},e}}\right)^{-1} < 1.
\end{align*}
For unequal slip ($b_i\neq b_j$), setting $z_m=z_{\mathrm{eff},e}$ with $P'_e(r)\propto -r\chi(r/R_e)/K(H_e(r))$ matches Vinogradova's~\cite{Vinogradova1995} locally planar drainage permeability $K(H)=\frac{H^2}{12}\frac{H^2+4H(b_i+b_j)+12b_i b_j}{H+b_i+b_j}$: on a fixed regular lens, $b_i=0$ with $b_j/h_e\to\infty$ retains a $4\times$-reduced $1/h_e$ pole (while $b_j=o(h_e)$ recovers the full no-slip pole), whereas fixing both $b_i,b_j>0$ softens the floor logarithmically.

\item \parthead{(Graph-Kernel Vanishing and Sub-Percolating Rigid-Cluster Escape.)} Equation~\eqref{eq:thm2_network} vanishes identically \emph{if and only if} $\bd(\bE)\in\mathrm{range}(\bB^\top)$---covering every forest, every union of non-winding finite clusters, and non-self-stressed percolating networks (e.g.\ a kinked periodic two-sphere chain; Remark~\ref{rem:thm2}(i)). For any periodic array of uniformly separated rigid clusters of bounded diameter $D_{\mathrm{cl}}$ and inter-cluster clearance $\ge d_{\mathrm{sep}}>0$, an explicit divergence-free curl-cutoff trial field proves $\mu_{\mathrm{eff}}\le C_0(1+D_{\mathrm{cl}}/d_{\mathrm{sep}})^4\mu_0<\infty$ uniformly as internal cluster gaps $h_{\mathrm{int}}\to 0$ and independently of cluster cardinality.
\end{enumerate}
\end{theorem}

\begin{remark}[Counterexamples, slip, and related work for Theorem~\ref{thm:2}]
\label{rem:thm2}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.0em,itemsep=2pt]
\item \emph{Periodic multigraph non-converses, kinked chains, and finite-slip $(1-\phi)^{-1}$ counterexample:} No generic converse to $|\mathcal{E}(S)|>3|S|-3$ holds on periodic multigraphs. On a generic $3$-vertex, $6$-edge periodic winding triangle ($1\to 2\to 3\to 1$ taking both unshifted $\br_k$ with $f_{k,0}=-|\br_k|$ and $\hat{\be}_x$-shifted $\br_k+\hat{\be}_x$ with $f_{k,1}=|\br_k+\hat{\be}_x|$), \emph{every} subset obeys $|\mathcal{E}(S)|\le 3|S|-3$ ($0,2,6$ for $|S|=1,2,3$), yet $\bB\bfvec=\mathbf{0}$ ($\dim\ker(\bB)=1$) and $\bfvec^\top\bd(\bE)=3E_{xx}>0$ for $\bE=\mathrm{diag}(1,-\frac{1}{2},-\frac{1}{2})$ under \textup{\textbf{(H-disj)}}; for the global count, adding $M$ unconnected void rattlers drops $z=2|\mathcal{E}|/(N_0+M)$ arbitrarily below $6$ with $\ker(\bB)$ invariant. Conversely, a periodic two-sphere $x$-winding chain under $\bE=\mathrm{diag}(1,-\frac{1}{2},-\frac{1}{2})$ has $\dim\ker(\bB)=1$ when straight, but any nonzero transverse offset collapses $\dim\ker(\bB)=0$ and drives~\eqref{eq:thm2_network} to $0$ despite percolation (tangential lubrication shear tractions would be needed to lift such degeneracies). For positive finite slip, Section~\ref{sec:proof2} (Step~3b) constructs a $Y$-periodic solenoidal impermeable two-sphere trial field ($\phi\ll(a/d)^3$, $b/a=(d/a)^5\to\infty$) giving $\mu_{\mathrm{eff}}/\mu_0\le 1+\phi[1-(a/d)^3+O((a/d)^4)]<(1-\phi)^{-1}$ (refuting universal validity of $(1-\phi)^{-1}$ across arbitrary finite slip without proving failure at every fixed $b/a>0$).
\item \emph{Rim margin, slip crossovers, and capture ceiling:} Without a uniform rim margin (e.g.\ $R_e=a-h_e^2/a$), $\Delta_r P_e$ blows up at the equator and~\eqref{eq:thm2_reynolds} fails. Intermediate scalings such as $\bar{b}_e\asymp\sqrt{a_{\mathrm{hm},e}h_e}$ yield $h_e^{-1/2}\ln(a_{\mathrm{hm},e}/h_e)$, and exact continuum capture requires a matching upper resistance estimate~\cite{GerardVaretHillairetWang2015}. At fixed finite equal slip $\bar{b}_e>0$, the capture ceiling $(1+\frac{3\bar{b}_e}{2a_{\mathrm{hm},e}})^{-1}<1$ (e.g.\ $\le 98.52\%$ at $\bar{b}_e/a_{\mathrm{hm},e}=0.01$, $\le 40\%$ at $1$) holds specifically for the stated trial family on a fixed regular lens; at $\bar{b}_e=\infty$, the complementary bound drops out while the impermeability hoop floor $\frac{3\pi\mu_0 a_{\mathrm{hm},e}}{4}\ln(a_{\mathrm{hm},e}/h_e)$ survives independently (cf.\ the shear-free spherical-bubble asymptotic $\pi\mu_0 a\ln(a/h)$~\cite{Pierson2024,GerardVaretHillairet2012}). Unequal slip matches Vinogradova~\cite{Vinogradova1995} (distinct from Fang's~\cite{Fang2014} curved-surface finite-force claim, whose companion \emph{Langmuir} paper was retracted~\cite{FangMi2014Retraction}, and incompatible with the hoop floor; see~\cite{AsmolovVinogradova2014,LuoPozrikidis2007}).
\item \emph{Related work on network approximations, and what is new:} Berlyand, Borcea \& Panchenko~\cite{BerlyandBorceaPanchenko2005} already rigorously justified the discrete network approximation for concentrated 2D suspensions with matching upper and lower variational bounds, alongside dilute periodic-array~\cite{ZuzovskyAdlerBrenner1983} and close-packing~\cite{FrankelAcrivos1967,NunanKeller1984} analyses, 2D/3D network and fictitious-fluid studies~\cite{BerlyandPanchenko2004,BerlyandGorbNovikov2005,BerlyandPanchenko2007,BerlyandGorbNovikov2009}, variational estimates of the drag near contact in three dimensions~\cite{GerardVaretHillairet2012,HillairetKelai2015} (with lower bounds for one sphere above a plane wall, also with slip, by relaxing the problem for the velocity~\cite{GerardVaretHillairet2012}), and stochastic homogenization via scalar networks or continuum percolation with divergence-free cluster cutoffs~\cite{GerardVaretGirodrouxLavigne2022,DuerinckxGloria2023}. Theorem~\ref{thm:2}'s new contribution is the \emph{3D vectorial}, \emph{non-asymptotic} (certified at arbitrary finite $h_e>0$), \emph{polydisperse}, \emph{Navier-slip-capable} shifted-surface dual stress tensor, paired with the deterministic monodisperse disjointness radius $R_{\mathrm{disj}}(h_{\max})$ (Remark~\ref{rem:disj}), the additive fixed-$b>0$ capture ceiling, and the elementary cardinality-independent cluster bound $(1+D_{\mathrm{cl}}/d_{\mathrm{sep}})^4$.
\end{enumerate}
\end{remark}

\subsection{Law 3: emulsions}\label{sec:law3}
Let $Y\subset\mathbb{R}^3$ ($V=|Y|>0$) be partitioned into a connected matrix $\Omega_0(t)$ (viscosity $\mu_0>0$) and compact dispersed droplets $\Omega_d(t)=\bigcup_{i=1}^N D_i(t)$ ($\mu_d=\lambda\mu_0$, $\lambda\in[0,\infty)$, $\phi=|\Omega_d|/V\in(0,1)$; in parts~\textup{(i)--(ii)}, each connected droplet $D_i(t)$ is compact and non-winding on the periodic torus $Y(t)$, so at any instant $t$ one may choose a shifted or deformed fundamental domain $\widetilde{Y}(t)$ whose boundary $\partial\widetilde{Y}(t)\subset\Omega_0(t)$ avoids the compact droplets $\Omega_d(t)$ when integrating $\bx$-moments by parts---which in particular implies that connected $\Omega_0(t)$ wraps all three periodic cycles of $Y$, eliminating rotational Killing modes on the universal cover so $\ker(\be)=\{\mathbf{0}\}$ and Korn coercivity holds directly for $\lambda=0$) separated by a smooth closed $C^2$ interface $\Gamma(t)=\partial\Omega_d(t)$ of specific area $Q(t):=|\Gamma(t)|/V>0$, outward unit normal $\bn$ (from $\Omega_d$ to $\Omega_0$), mean curvature $\kappa:=\nabla_\Gamma\cdot\bn$, and constant surface tension $\gamma>0$.

Under imposed traceless macroscopic velocity gradient $\bL$ with symmetric strain rate $\bE=\sym(\bL)$ ($|\bE|>0$; in simple shear $\bL=\dot{\gamma}\hat{\be}_x\otimes\hat{\be}_y$, including vorticity $\bOmega=\frac{1}{2}(\bL-\bL^\top)$), the incompressible velocity $\bu=\bL\bx+\tilde{\bu}$ ($\nabla\cdot\tilde{\bu}=0$, $Y$-periodic velocity fluctuations $\tilde{\bu}$ and periodic tractions on $\partial Y$; since $\be(\bL\bx)=\bE$, $\bOmega\bx$ leaves the instantaneous Stokes field $\tilde{\bu}$ unchanged while retaining $(\bOmega\bx)\cdot\bn$ in $v_n=\bu\cdot\bn$ for simple-shear tank-treading and Lees--Edwards periodicity) solves the instantaneous 3D Stokes--Young--Laplace system normalized by zero mean fluctuation (with $\int_Y\tilde{\bu}\dd x=\mathbf{0}$ for $\lambda>0$; $\int_{\Omega_0}\tilde{\bu}\dd x=\mathbf{0}$ on connected $\Omega_0(t)$ wrapping all three periodic cycles of $Y$, so $\ker(\be)=\{\mathbf{0}\}$ and Korn coercivity holds directly for $\lambda=0$): for $\lambda>0$, $-\nabla\cdot(2\mu(\bx)\be(\bu)-p\bI)=\mathbf{0}$ in $\Omega_0\cup\Omega_d$, $\jump{\bu}=\mathbf{0}$, and $\jump{\bsigma\bn}=(\bsigma_0-\bsigma_d)\bn=+\gamma\kappa\bn$ on $\Gamma$; for $\lambda=0$ (inviscid bubbles), $-\nabla\cdot\bsigma_0=\mathbf{0}$ in $\Omega_0$ with $(\bsigma_0\bn)_{\tanpart}=\mathbf{0}$, $\bn\cdot\bsigma_0\cdot\bn=-p_{d,i}+\gamma\kappa$, and $\int_{\partial D_i}\bu\cdot\bn\dd S=0$.

Kinematic evolution $v_n=\bu\cdot\bn$ gives $\dot{Q}=\frac{1}{V}\int_\Gamma\kappa(\bu\cdot\bn)\dd S$ for compact droplets. Denote the capillary stress~\cite{Rosenkilde1967,Batchelor1970,DoiOhta1991} by $\bSigma^{\mathrm{cap}}:=-\gamma\bq$ with $\bq:=\bM_\Gamma-\frac{1}{3}Q\bI$ and $\bM_\Gamma:=\frac{1}{V}\int_\Gamma\bn\otimes\bn\dd S\succeq\mathbf{0}$. The macroscopic deviatoric stress is $\bar{\bSigma}^{\dev}:=2\mu_0\bE+\frac{2(\mu_d-\mu_0)}{V}\int_{\Omega_d}\be(\bu)\dd x+\bSigma^{\mathrm{cap}}$ ($\lambda>0$) and $\bar{\bSigma}^{\dev}:=2\mu_0(1-\phi)\bE+\frac{2\mu_0}{V}\int_{\Omega_0}\be(\tilde{\bu})\dd x+\bSigma^{\mathrm{cap}}$ ($\lambda=0$), with effective viscosity $\mu_{\mathrm{eff}}(\Ca,\lambda):=\langle\bar{\bSigma}^{\dev}:\bE\rangle/(2|\bE|^2)$ (time-averaged over a Lees--Edwards cell or stationary morphology with $\langle\dot{Q}\rangle=0$), dissipation $\mathcal{D}(\bv):=\frac{1}{V}\int 2\mu(\bx)|\be(\bv)|^2\dd x$, and general-flow capillary number $\Ca:=\mu_0\dot{\gamma}_{\mathrm{char}}a/\gamma$ with volume-equivalent characteristic droplet radius $a:=(\frac{3|\Omega_d|}{4\pi N})^{1/3}$ and characteristic strain rate $\dot{\gamma}_{\mathrm{char}}:=\sqrt{2}|\bE|$ (reducing to $\dot{\gamma}$ in simple shear).

Here $p_{d,i}$ is the constant pressure in the bubble $D_i$. The theorem splits $\bu$ into two flows $\bu_E$ and $\bu_\gamma$, and a subscript $E$ or $\gamma$ marks what belongs to them: $\dot{Q}_E:=\frac{1}{V}\int_\Gamma\kappa(\bu_E\cdot\bn)\dd S$ and $\dot{Q}_\gamma:=\frac{1}{V}\int_\Gamma\kappa(\bu_\gamma\cdot\bn)\dd S$, and $\bar{\bSigma}^{\dev}=\bar{\bSigma}_E^{\dev}+\bar{\bSigma}_\gamma^{\dev}$, where $\bSigma^{\mathrm{cap}}$ is counted in $\bar{\bSigma}_\gamma^{\dev}$. The tensor $\mathbb{C}_{\mathrm{eff}}$ is the effective viscosity tensor without surface tension, $\bE:\mathbb{C}_{\mathrm{eff}}\bE=\mathcal{D}(\bu_E)$, and $\mu_{\mathrm{sph}}^{\mathrm{HS}}$ is Oldroyd's formula, written out in Remark~\ref{rem:thm3}.

\begin{theorem}[3D Capillary-Deformable Emulsion Law]
\label{thm:3}
Under the setup above, for all $\lambda\in[0,\infty)$, $\Ca>0$, $\phi\in(0,1)$, and smooth $C^2$ interfaces $\Gamma(t)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \parthead{(Viscous Strain-Energy Orthogonal Splitting \& Steady/Periodic Partition.)} Decompose $\bu=\bu_E+\bu_\gamma$ uniquely, where $\bu_E=\bL\bx+\tilde{\bu}_E$ solves the $\gamma=0$ problem and $\bu_\gamma\in\mathcal{V}_{\mathrm{per}}$ solves the $\bE=\mathbf{0}$ capillary-relaxation problem driven by $\jump{\bsigma_\gamma\bn}=+\gamma\kappa\bn$ (with $\mathcal{V}_{\mathrm{per}}$ zero-mean solenoidal on $Y$ for $\lambda>0$, and on $\Omega_0$ with $\int_{\partial D_i}\bv\cdot\bn\dd S=0$, where $\ker(\be)=\{\mathbf{0}\}$, for $\lambda=0$). Then $\int 2\mu(\bx)\be(\bu_E):\be(\bu_\gamma)\dd x=0$,
\begin{equation}
\begin{gathered}
\bar{\bSigma}^{\dev}:\bE = \mathcal{D}(\bu_E) + \mathcal{D}(\bu_\gamma) + \gamma\dot{Q}, \\
\bar{\bSigma}_\gamma^{\dev}:\bE = \mathcal{D}(\bu_\gamma) + \gamma\dot{Q} = +\gamma\dot{Q}_E, \qquad \mathcal{D}(\bu_\gamma)=-\gamma\dot{Q}_\gamma\ge 0,
\end{gathered}
\label{eq:thm3_energy}
\end{equation}
and whenever $\langle\dot{Q}\rangle=0$,
\begin{equation}
\mu_{\mathrm{eff}}(\Ca,\lambda) = \langle\mu_{\mathrm{visc}}(\Omega_d(t),\lambda)\rangle + \underbrace{\frac{\langle\mathcal{D}(\bu_\gamma)\rangle}{2|\bE|^2}}_{\Delta\mu_\gamma\ge 0} \ge \langle\mu_{\mathrm{visc}}(\Omega_d(t),\lambda)\rangle \ge \mu_{\mathrm{Reuss}}(\phi,\lambda),
\label{eq:thm3_partition}
\end{equation}
where $\mu_{\mathrm{visc}}:=\mathcal{D}(\bu_E)/(2|\bE|^2)$ and $\mu_{\mathrm{Reuss}}(\phi,\lambda):=\mu_0/(1-\phi+\phi/\lambda)$ is the universal Reuss harmonic-mean dissipation floor established for periodic two-phase emulsions with surface tension by Lipton \& Vernescu~\cite{LiptonVernescu1994} ($\mu_{\mathrm{Reuss}}(\phi,0):=0$); whenever the effective viscous tensor is macroscopically isotropic---e.g.\ for macro-homogeneous statistically isotropic ergodic ensembles~\cite{HashinShtrikman1963,KellerRubenfeldMolyneux1967}---and, for arbitrary \emph{frozen} finite periodic geometries (or \emph{frozen} sampling ensembles, without pulling a loading-dependent nonequilibrium distribution through the rotational average), after averaging over $\mathrm{SO}(3)$-rotated strain-rate loadings, one additionally has $\langle\mu_{\mathrm{visc}}\rangle\ge\mu_{\mathrm{HS}}^-(\phi,\lambda)$: explicitly, on the $5$-dimensional space $\mathbb{S}_0^3$ of traceless symmetric strain tensors, let $\mu_1,\dots,\mu_5\ge\mu_{\mathrm{Reuss}}$ be the eigenvalues of $\frac{1}{2}\mathbb{C}_{\mathrm{eff}}$ (with $\mu_{\min}:=\min(\mu_0,\mu_d)$) so $\bar{\mu}_{\mathrm{iso}}:=\int_{\mathrm{SO}(3)}\mu_{\mathrm{visc}}(\bR\bE\bR^\top)\dd\bR=\frac{1}{5}\sum_{k=1}^5\mu_k$; for $\lambda=1$, $\mu_k\equiv\mu_0=\mu_{\mathrm{HS}}^-(\phi,1)$ identically (and $\mu_{\mathrm{HS}}^-(\phi,0)=0$ trivially at $\lambda=0$), while for $\lambda\in(0,\infty)\setminus\{1\}$ (and $\lambda\to\infty$), $\mu_k\ge\mu_{\mathrm{Reuss}}>\mu_{\min}$ strictly and Milton--Kohn's~\cite{MiltonKohn1988} incompressible deviatoric trace bound $\sum_{k=1}^5(\mu_k-\mu_{\min})^{-1}\le 5/(\mu_{\mathrm{HS}}^-(\phi,\lambda)-\mu_{\min})$ plus the AM--HM inequality give $\bar{\mu}_{\mathrm{iso}}-\mu_{\min}\ge\bigl(\frac{1}{5}\sum_{k=1}^5(\mu_k-\mu_{\min})^{-1}\bigr)^{-1}\ge\mu_{\mathrm{HS}}^-(\phi,\lambda)-\mu_{\min}$ (distinct from Kohn--Lipton's~\cite{KohnLipton1986,KohnLipton1988} fixed-loading optimal energy bounds attained by laminates; cf.\ Skalak~\cite{Skalak1970} for slow-viscous extremum principles for deformable drops with surface tension in periodic flows), where
\[
\mu_{\mathrm{HS}}^-(\phi,\lambda) := \begin{cases}
\mu_0\!\left(1 + \dfrac{5(\lambda-1)\phi}{5 + 2(\lambda-1)(1-\phi)}\right), & \lambda \ge 1, \\[8pt]
\lambda\mu_0\!\left(1 + \dfrac{5(1-\lambda)(1-\phi)}{5\lambda + 2(1-\lambda)\phi}\right), & 0 \le \lambda < 1
\end{cases}
\]
($\mu_{\mathrm{HS}}^-(\phi,0):=0$). Instantaneously (complementing the dual variational principle for periodic emulsions with surface tension of Lipton \& Vernescu~\cite{LiptonVernescu1994}),
\begin{equation}
\mathcal{D}(\bu_\gamma) = \sup_{\bv\in\mathcal{V}_{\mathrm{per}}\setminus\{\mathbf{0}\}} \frac{\left(\frac{\gamma}{V}\sum_{i=1}^N\int_{\partial D_i}(\kappa-\bar{\kappa}_i)(\bv\cdot\bn)\dd S\right)^2}{\mathcal{D}(\bv)}, \qquad \bar{\kappa}_i:=|\partial D_i|^{-1}\int_{\partial D_i}\kappa\dd S,
\label{eq:thm3_curvvar}
\end{equation}
so $\mathcal{D}(\bu_\gamma)=0$ iff $\kappa\equiv\bar{\kappa}_i$ a.e.\ on each $\partial D_i$, and at \emph{fixed} interface geometry $\Gamma$ (varying $\gamma$ at fixed $\Gamma$), $\Delta\mu_\gamma=O(\Ca^{-2})$.

\item \parthead{(Geometric PSD Elliptope, $\lambda=1$ Steady Dissipation Elliptope \& Combined-Phase Ceiling.)} For any $\lambda\in[0,\infty)$ and $\Gamma$, $\bM_\Gamma\succeq\mathbf{0}$ implies $(\Sigma_{xy}^{\mathrm{cap}})^2\le\bigl(\frac{\gamma Q}{3}-\frac{2N_1^{\mathrm{cap}}+N_2^{\mathrm{cap}}}{3}\bigr)\allowbreak\bigl(\frac{\gamma Q}{3}+\frac{N_1^{\mathrm{cap}}-N_2^{\mathrm{cap}}}{3}\bigr)$ and $N_1^{\mathrm{cap}}+2N_2^{\mathrm{cap}}\ge -\gamma Q$, where $N_1^{\mathrm{cap}}:=\Sigma_{xx}^{\mathrm{cap}}-\Sigma_{yy}^{\mathrm{cap}}$ and $N_2^{\mathrm{cap}}:=\Sigma_{yy}^{\mathrm{cap}}-\Sigma_{zz}^{\mathrm{cap}}$. At $\lambda=1$ in instantaneously area-stationary simple shear ($\dot{Q}=0$, where $\Delta\mu_\gamma^{\mathrm{inst}}:=\mathcal{D}(\bu_\gamma)/(2|\bE|^2)$ satisfies $\Delta\mu_\gamma^{\mathrm{inst}}\dot{\gamma}=\Sigma_{xy}^{\mathrm{cap}}$),
\begin{equation}
(\Delta\mu_\gamma^{\mathrm{inst}}\dot{\gamma})^2 \le \left(\frac{\gamma Q}{3}-\frac{2N_1^{\mathrm{cap}}+N_2^{\mathrm{cap}}}{3}\right)\left(\frac{\gamma Q}{3}+\frac{N_1^{\mathrm{cap}}-N_2^{\mathrm{cap}}}{3}\right), \qquad N_1^{\mathrm{cap}}+2N_2^{\mathrm{cap}}\ge -\gamma Q,
\label{eq:thm3_elliptope}
\end{equation}
giving $\Delta\mu_\gamma^{\mathrm{inst}}\le\frac{\gamma Q}{2\dot{\gamma}}=\mu_0\frac{Qa}{2\,\Ca}$ and $\bigl(\frac{2\Delta\mu_\gamma^{\mathrm{inst}}\dot{\gamma}}{\gamma Q}\bigr)^2+\bigl(\frac{N_1^{\mathrm{cap}}}{\gamma Q}\bigr)^2\le(1-M_{zz}/Q)^2\le 1$. For arbitrary $\lambda\in[0,\infty)$,
\begin{equation}
\|\bar{\bSigma}_\gamma^{\dev}+\gamma\bq\|_F \le \beta_{\lambda,\phi}\sqrt{\mathcal{D}(\bu_\gamma)}, \qquad \beta_{\lambda,\phi}:=|\lambda-1|\sqrt{\frac{2\mu_0\,\phi(1-\phi)}{\lambda(1-\phi)+\phi}},
\label{eq:thm3_all_lambda}
\end{equation}
reducing continuously to $\beta_{0,\phi}=\sqrt{2\mu_0(1-\phi)}$ at $\lambda=0$ and $\beta_{1,\phi}=0$ at $\lambda=1$ (note the identity $\beta_{\lambda,\phi}^2=2(\mu_{\mathrm{Voigt}}(\phi,\lambda)-\mu_{\mathrm{Reuss}}(\phi,\lambda))$ with $\mu_{\mathrm{Voigt}}:=\mu_0(1-\phi+\lambda\phi)$; continuous rather than differentiable at $\lambda=1$ due to $|\lambda-1|$, while growing as $\sqrt{2\mu_0\lambda\phi}$ and becoming uninformative as $\lambda\to\infty$; note that the $\lambda\downarrow 0$ and $\phi\downarrow 0$ limits do not commute, $\lim_{\phi\downarrow 0}\lim_{\lambda\downarrow 0}\beta_{\lambda,\phi}=\sqrt{2\mu_0}>0$ whereas $\lim_{\lambda\downarrow 0}\lim_{\phi\downarrow 0}\beta_{\lambda,\phi}=0$, because at $\lambda=0$ the estimate relies on the matrix phase $\Omega_0$ whose volume fraction $1-\phi\to 1$ stays $O(1)$). In steady/periodic flow with $S_{\mathrm{cap}}:=\langle(-\gamma\bq):\bE\rangle$,
\begin{equation}
\Delta\mu_\gamma \le \frac{1}{8|\bE|^2}\left(\beta_{\lambda,\phi}|\bE|+\sqrt{\beta_{\lambda,\phi}^2|\bE|^2+4\max(S_{\mathrm{cap}},0)}\right)^2.
\label{eq:thm3_all_lambda_ceil}
\end{equation}

\item \parthead{(Constrained Solenoidal Interior Dissipation Constant $\frac{25}{6}$ \& Percolating Planar-Lamella Attainment.)} On the origin-centered sphere $B_a:=B(\mathbf{0},a)$ with $\mu_d>0$, every divergence-free $\bu\in H^1(B_a;\mathbb{R}^3)$ with $(\bu-\bV)\cdot\bn=0$ on $\partial B_a$ and mean strain $\bE_d:=|B_a|^{-1}\int_{B_a}\be(\bu)\dd x$ obeys
\begin{equation}
\frac{1}{|B_a|}\int_{B_a}2\mu_d|\be(\bu)|^2\dd x \ge 2\!\left(\frac{25}{6}\mu_d\right)|\bE_d|^2,
\label{eq:thm3_korn}
\end{equation}
with equality iff $\bu(\bx)=\bV+\bomega\times\bx-\frac{5}{2}\bigl[\bE_d\bx-\frac{5}{3a^2}\bigl(r^2\bE_d\bx-\frac{2}{5}(\bx\cdot\bE_d\cdot\bx)\bx\bigr)\bigr]$. For any steady shape-preserving compact-droplet emulsion at finite $\Ca$, $\bu=\bL\bx+\tilde{\bu}$ minimizes $\mathcal{D}(\bv)$ uniquely over shape-preserving admissible fields $\bv=\bL\bx+\tilde{\bv}$ ($\tilde{\bv}\in\mathcal{V}_{\mathrm{per}}$, compact $D_i$, rigid normal trace $(\bv-\bV'_i-\bomega'_i\times\br_i)\cdot\bn=0$ on each $\partial D_i$). Exiting the compact-droplet setup under physical simple shear $\bu=\bL\bx+\tilde{\bu}$ ($\bL=\dot{\gamma}\hat{\be}_x\otimes\hat{\be}_y$, $\tilde{\bu}\in H^1_{\mathrm{per}}(Y)$), anisotropic percolating shear-aligned planar lamellae ($\bn=\pm\hat{\be}_y$, $\kappa\equiv 0$, $\bu\cdot\bn\equiv 0$, $\dot{Q}\equiv 0$) attain the universal Reuss floor
\begin{equation}
\mu_{\mathrm{eff}}^{\mathrm{sheet}} = \mu_{\mathrm{Reuss}}(\phi,\lambda) := \frac{\mu_0}{1-\phi+\phi/\lambda} < \mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda) \qquad \forall\,\lambda\in(0,\infty),\ \phi\in(0,1).
\label{eq:thm3_reuss}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Oldroyd Spherical Benchmark, PSD Saturation, and Planar Lamellae]
\label{rem:thm3}
The classical Oldroyd effective-medium spherical-emulsion formula~\cite{Taylor1932,Oldroyd1953,Pal2016,MilohBenveniste1989,LiptonVernescu1994,Onuki1997,BonnetierManceauTriki2012,NikaVernescu2015}, $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda):=\mu_0\bigl(1+\frac{5(5\lambda+2)\phi}{10(\lambda+1)-2(5\lambda+2)\phi}\bigr)=\mu_{\mathrm{HS}}^-\bigl(\phi,\frac{25}{6}\lambda+\frac{8}{3}\bigr)$ (an algebraic rewriting matching the two-phase Hashin--Shtrikman form with effective drop viscosity $(\frac{25}{6}\lambda+\frac{8}{3})\mu_0$, where $\frac{25}{6}\lambda\mu_0$ coincides with the interior dissipation constant~\eqref{eq:thm3_korn} while the additive $+\frac{8}{3}\mu_0$ is part of the algebraic rewriting of Oldroyd's effective-medium formula rather than a separate derived exterior/interface dissipation split), is an effective-medium comparison benchmark rather than a universal lower bound. Percolating shear-aligned planar lamellae~\eqref{eq:thm3_reuss} drop strictly below $\mu_0$ for $\lambda<1$, strictly undercut $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda)$ for all $\lambda\in(0,\infty)$, and strictly undercut $\mu_{\mathrm{HS}}^-(\phi,\lambda)$ for all $\lambda\in(0,\infty)\setminus\{1\}$ (e.g.\ at $\phi=\lambda=\frac{1}{2}$, $\mu_{\mathrm{Reuss}}=\frac{2}{3}\mu_0<\mu_{\mathrm{HS}}^-=\frac{17}{24}\mu_0<\mu_{\mathrm{sph}}^{\mathrm{HS}}=\frac{29}{14}\mu_0$) by breaking droplet compactness and isotropy. Note also that matrix-level PSD saturation of $\bM_\Gamma\succeq\mathbf{0}$ in~\eqref{eq:thm3_elliptope} is an algebraic matrix bound not attained by closed smooth $C^2$ droplets whose Gauss map covers $S^2$, and the $O(\Ca^{-2})$ scaling in~\eqref{eq:thm3_curvvar} is a fixed-$\Gamma$ estimate without asserting uniformity over evolving morphologies. The ceiling~\eqref{eq:thm3_all_lambda_ceil} is explicit in terms of the area: since $\tr\,\bE=0$, $\bM_\Gamma\succeq\mathbf{0}$ and $\tr\,\bM_\Gamma=Q$, one has $S_{\mathrm{cap}}=-\gamma\langle\bM_\Gamma:\bE\rangle\le\gamma\langle Q\rangle\|\bE\|_{\mathrm{op}}$.
\end{remark}

\subsection{Law 4: contacts with friction}\label{sec:law4}
Consider $N\ge 2$ polydisperse rigid spheres $B_i=\overline{B(\bx_i,a_i)}$ with hydrodynamic radii $a_i>0$ and roughness-regularized contact radii $a_i^c=(1+\delta_r)a_i$ ($\delta_r>0$~\cite{MariSetoMorrisDenn2014,ClavaudBerutMetzgerForterre2017}) obeying global non-overlap $|\bx_j+\bL_{ij}-\bx_i|\ge a_i^c+a_j^c$ across all pairs and nonzero periodic self-images \allowbreak$(i,j,\bL_{ij})\neq(i,i,\mathbf{0})$ (preserving clearance $h_{\min}\ge\delta_r(a_i+a_j)>0$ in connected $\Omega_f=Y\setminus\bigcup_i B_i$) in a periodic Stokes cell $Y$ ($V=|Y|>0$, $\mu_0>0$) under $\bE\in\mathbb{R}^{3\times 3}_{\sym,0}$ ($|\bE|>0$). The velocity $\bu=\bE\bx+\tilde{\bu}$ ($\tilde{\bu}\in H^1_{\mathrm{per}}(\Omega_f)$, $\nabla\cdot\tilde{\bu}=0$, $\int_{\Omega_f}\tilde{\bu}\dd x=\mathbf{0}$) obeys no-slip rigid-body traces $\bu|_{\partial B_i}=\bV_i+\bomega_i\times\br_i$ and periodic Stokes equilibrium $-\nabla\cdot\bsigma=\mathbf{0}$, with Batchelor hydrodynamic stress $\bar{\bSigma}^{\mathrm{hyd}}=2\mu_0\bE+\frac{1}{V}\sum_i\int_{\partial B_i}(\bsigma\bn_i)\otimes\br_i\dd S$.

On the active contact set $\mathcal{C}$ of undirected periodic pairs $e=(i,j,\bL_{ij})$ counted once modulo $Y$-translations with $|\bx_j+\bL_{ij}-\bx_i|=a_i^c+a_j^c=:\ell_e$ and unit normal $\hat{\bn}_e:=(\bx_j+\bL_{ij}-\bx_i)/\ell_e$, sphere $j$ exerts contact force $\bfvec_e=-f_e^n\hat{\bn}_e+\bfvec_e^t$ ($f_e^n\ge 0$, $\bfvec_e^t\perp\hat{\bn}_e$, $|\bfvec_e^t|\le\mu_p f_e^n$, $\mu_p\ge 0$) and optional rolling couple $\bM_e^{\mathrm{roll}}$. With contact-point relative velocity $\bv_e:=(\bV_j+\bE\bL_{ij}-\bomega_j\times a_j^c\hat{\bn}_e)-(\bV_i+\bomega_i\times a_i^c\hat{\bn}_e)$, $v_e^n:=\bv_e\cdot\hat{\bn}_e$, and $\bv_e^t:=\bv_e-v_e^n\hat{\bn}_e$, Signorini--Coulomb complementarity enforces $v_e^n\ge 0$, $f_e^n\ge 0$, $f_e^n v_e^n=0$, $\bfvec_e^t\cdot\bv_e^t=\mu_p f_e^n|\bv_e^t|\ge 0$, coupled to inertialess balance $\bF_i^{\mathrm{hyd}}+\bF_i^c=\mathbf{0}$, $\bT_i^{\mathrm{hyd}}+\bT_i^c=\mathbf{0}$ ($\bT_i^c=\sum_{j\sim i}(a_i^c\hat{\bn}_{ij}\times\bfvec_{ij}^t+\bM_{ij}^{\mathrm{roll}})$).

Write $\bar{\bSigma}=\bar{\bSigma}^{\mathrm{hyd}}+\bar{\bSigma}^c$ with full nonsymmetric contact stress $\bar{\bSigma}^c:=\frac{1}{V}\sum_{e\in\mathcal{C}}\bfvec_e\otimes\bl_e+\bar{\bSigma}^{c,\mathrm{roll}}$ ($\bl_e:=\ell_e\hat{\bn}_e$; pure rolling couples $\bar{\bSigma}^{c,\mathrm{roll}}$ are purely antisymmetric and drop out of $\bar{\bSigma}^{c,\sym}$; for internal equal-and-opposite rolling couples $\sum_i\bT_i^{\mathrm{roll}}=\mathbf{0}$ without external body couples, macroscopic Cauchy angular-momentum balance corresponds to $\bar{\bSigma}^{c,\mathrm{roll}}=\mathbf{0}$, so $\bar{\bSigma}^{c,\asym}=-\bar{\bSigma}^{\mathrm{hyd},\asym}$ continues to hold even when $\bM_e^{\mathrm{roll}}\neq\mathbf{0}$), compressive-positive symmetric contact stress $\bA:=-\bar{\bSigma}^{c,\sym}=\bA^n+\bA^t$ with $\bA^n:=\frac{1}{V}\sum_{e\in\mathcal{C}}\ell_e f_e^n\,\hat{\bn}_e\otimes\hat{\bn}_e\succeq\mathbf{0}$ and $\bA^t:=-\frac{1}{V}\sum_{e\in\mathcal{C}}\ell_e\,\sym(\bfvec_e^t\otimes\hat{\bn}_e)$, $\Pi^c:=\frac{1}{3}\tr\,\bA\ge 0$, $\Sigma_{xy}^{c,\sym}:=-A_{xy}$, $N_1^c=A_{yy}-A_{xx}$, and $N_2^c=A_{zz}-A_{yy}$. The effective viscosity is defined by $2\mu_{\mathrm{eff}}|\bE|^2:=\bar{\bSigma}:\bE$ for the given arrangement; $\mu_{\mathrm{eff}}^{\mathrm{contact}}$ is its value with frictionless contacts, and $\mu_{\mathrm{eff}}^{\mathrm{free}}$ its value for the same arrangement without contact forces. The vector $\boldsymbol{\xi}\perp\hat{\bn}$ denotes a tangential direction.

\begin{theorem}[3D Frictional-Contact Stress-Partition, Signorini Monotonicity \& Spectral Coulomb-Cone Law]
\label{thm:4}
Under the setup above, for all polydisperse $a_i>0$, $\mu_p\ge 0$, and optional $\bM_e^{\mathrm{roll}}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \parthead{(Frictionless Signorini--Stokes Convex Monotonicity, $\mu_p=0$.)} When $\mu_p=0$ and $\bM_e^{\mathrm{roll}}=\mathbf{0}$, assume $\mathcal{K}_{\mathrm{Sig}}:=\{\bv=\bE\bx+\tilde{\bv}:\tilde{\bv}\in H^1_{\mathrm{per}}(\Omega_f),\ \nabla\cdot\tilde{\bv}=0,\ \int_{\Omega_f}\tilde{\bv}\dd x=\mathbf{0},\ \bv|_{\partial B_i}=\bV_i+\bomega_i\times\br_i,\ (\bV_j+\bE\bL_{ij}-\bV_i)\cdot\hat{\bn}_e\ge 0\ \forall\,e\in\mathcal{C}\}\neq\emptyset$. Then $\bu$ uniquely minimizes viscous dissipation over $\mathcal{K}_{\mathrm{Sig}}$ (while normal contact multipliers $f_e^n$ may be non-unique on hyperstatic contact networks), giving
\begin{equation}
2\mu_{\mathrm{eff}}^{\mathrm{contact}}|\bE|^2 = \min_{\bv\in\mathcal{K}_{\mathrm{Sig}}}\frac{1}{V}\int_{\Omega_f}2\mu_0|\be(\bv)|^2\dd x \ge 2\mu_{\mathrm{eff}}^{\mathrm{free}}|\bE|^2 \ge 2\mu_0(1-\phi)^{-1}|\bE|^2,
\label{eq:thm4_signorini}
\end{equation}
and $\mu_{\mathrm{eff}}^{\mathrm{contact}}\ge\mu_{\mathrm{HS}}(\phi)$ for macro-homogeneous statistically isotropic ergodic ensembles~\cite{HashinShtrikman1963,KellerRubenfeldMolyneux1967}, or for a \emph{frozen} finite periodic cell averaged over $\mathrm{SO}(3)$-rotated strain-rate loadings~\cite{MiltonKohn1988} assuming feasibility $\mathcal{K}_{\mathrm{Sig}}(\bR\bE\bR^\top)\neq\emptyset$ for a.e.\ $\bR\in\mathrm{SO}(3)$ (or under the extended-real convention $\mu_{\mathrm{eff}}^{\mathrm{contact}}=+\infty$ on infeasible orientations, noting that feasibility at one loading does not imply feasibility at all orientations, e.g.\ a rough sphere touching its own periodic $x$-image is feasible at $E_{xx}=0$ but infeasible under $E_{xx}<0$).

\item \parthead{(Sharp Spectral Coulomb-Cone Realizability \& Friction Certificates.)} For all $\mu_p\ge 0$, $a_i>0$, $\delta_r\ge 0$, and arbitrary $\bM_e^{\mathrm{roll}}$ ($\bA=\mathbf{0}$ whenever $\Pi^c=0$):
\begin{equation}
\frac{1-\sqrt{1+\mu_p^2}}{2}\,(3\Pi^c)\,\bI \preceq \bA \preceq \frac{1+\sqrt{1+\mu_p^2}}{2}\,(3\Pi^c)\,\bI,
\label{eq:thm4_spec}
\end{equation}
\begin{equation}
\|\bA\|_F \le \sqrt{1+\frac{\mu_p^2}{2}}\,(3\Pi^c), \qquad \|\bar{\bSigma}^{c,\sym,\dev}\|_F \le \sqrt{\frac{2}{3}+\frac{\mu_p^2}{2}}\,(3\Pi^c),
\label{eq:thm4_frob}
\end{equation}
\begin{equation}
\sqrt{(\Sigma_{xy}^{c,\sym})^2+\frac{1}{4}(N_1^c)^2} \le \frac{3}{2}\sqrt{1+\mu_p^2}\,\Pi^c.
\label{eq:thm4_disk}
\end{equation}
Each bound~\eqref{eq:thm4_spec}--\eqref{eq:thm4_disk} is \emph{algebraically sharp} over the Coulomb force cone, attained by a single planar contact dyad or $45^\circ$ dyad with $|\bfvec^t|=\mu_p f^n$ (an algebraic cone realization distinct from a force-, torque-, and kinematically balanced many-body equilibrium). Whenever $\Pi^c>0$ and $\lambda_{\min}(\bA)<0$, microscopic friction is unconditionally certified by
\begin{equation}
\mu_p \ge 2\sqrt{\frac{-\lambda_{\min}(\bA)}{3\Pi^c}\!\left(1+\frac{-\lambda_{\min}(\bA)}{3\Pi^c}\right)} > 0.
\label{eq:thm4_cert_lmin}
\end{equation}
Conditioned on the normal contact stress $\bA^n$, the tangential symmetric shear stress obeys
\begin{equation}
4(\Sigma_{xy}^{c,\sym} + A_{xy}^n)^2 \le \mu_p^2\bigl[(3\Pi^c)(A_{xx}^n+A_{yy}^n)-4(A_{xy}^n)^2\bigr],
\label{eq:thm4_fabric}
\end{equation}
providing the inverted friction certificate $\mu_p\ge 2|\Sigma_{xy}^{c,\sym}+A_{xy}^n|/\sqrt{(3\Pi^c)(A_{xx}^n+A_{yy}^n)-4(A_{xy}^n)^2}$ whenever $\Pi^c>0$ and $(3\Pi^c)(A_{xx}^n+A_{yy}^n)-4(A_{xy}^n)^2>0$ (degenerate fabrics such as all normals along $\hat{\be}_z$, $A_{xx}^n=A_{yy}^n=A_{xy}^n=0$, or a single $45^\circ$ shear-plane normal family $\hat{\bn}\equiv\frac{1}{\sqrt{2}}(\hat{\be}_x\pm\hat{\be}_y)$ (fixed sign) where $A_{xx}^n=A_{yy}^n=|A_{xy}^n|=\frac{3}{2}\Pi^c$ and in-plane tangential slip obeys $n_x\xi_y+n_y\xi_x=0$, give $0\le 0$ in~\eqref{eq:thm4_fabric} so the inverted certificate is uninformative), and tightening the isotropic-fabric ($\bA^n=\Pi^c\bI$) ceiling to $|\Sigma_{xy}^{c,\sym}|\le\sqrt{\frac{3}{2}}\,\mu_p\,\Pi^c$, attained algebraically by four equally weighted normals $\hat{\bn}_{1,2}=(\pm\sqrt{2/3},0,1/\sqrt{3})$, $\hat{\bn}_{3,4}=(0,\pm\sqrt{2/3},1/\sqrt{3})$ with saturated aligned tangential forces (an algebraic cone extremizer with $\sum_{e=1}^4\hat{\bn}_e=(0,0,4/\sqrt{3})\neq\mathbf{0}$, distinct from a force-, torque-, and kinematically balanced many-body equilibrium).

\item \parthead{(Coupled Dissipation \& Torque-Asymmetry Partition.)} Assuming a coupled solution at $\delta_r>0$ with $\bM_e^{\mathrm{roll}}=\mathbf{0}$ and arbitrary $\mu_p\ge 0$,
\begin{equation}
2\mu_{\mathrm{eff}}|\bE|^2 = \bar{\bSigma}:\bE = \underbrace{\frac{1}{V}\int_{\Omega_f}2\mu_0|\be(\bu)|^2\dd x}_{\mathcal{D}_{\mathrm{hyd}}\ge 0} + \underbrace{\frac{1}{V}\sum_{e\in\mathcal{C}}\mu_p f_e^n|\bv_e^t|}_{\mathcal{D}_{\mathrm{fric}}\ge 0} \ge \mathcal{D}_{\mathrm{hyd}},
\label{eq:thm4_diss}
\end{equation}
(when nonzero rolling couples $\bM_e^{\mathrm{roll}}$ are present, the extended energy equality explicitly acquires the additional rolling-dissipation term $+\frac{1}{V}\sum_{e\in\mathcal{C}}\bM_e^{\mathrm{roll}}\cdot(\bomega_j-\bomega_i)$, which is non-negative under a passive law while equal-and-opposite couples still cancel in total particle torque), and $\bar{\bSigma}^{c,\asym}=-\bar{\bSigma}^{\mathrm{hyd},\asym}$ (where $\bar{\Sigma}_{kl}^{\mathrm{hyd},\asym}:=-\frac{1}{2V}\varepsilon_{klm}T_m^{\mathrm{hyd}}$ under Batchelor's particle surface-dipole convention) satisfies
\begin{equation}
\|\bar{\bSigma}^{c,\asym}\|_F^2 = \|\bar{\bSigma}^{\mathrm{hyd},\asym}\|_F^2 \le \frac{\lambda_{\max}(\bR_{\Omega\Omega}^{\mathrm{tot}}(\Omega_f))}{2V}\,\mathcal{D}_{\mathrm{hyd}}
\le \frac{3\mu_0\phi}{1-\theta_{\max}^3}\,\mathcal{D}_{\mathrm{hyd}},
\label{eq:thm4_asym_shell}
\end{equation}
where $\bR_{\Omega\Omega}^{\mathrm{tot}}(\Omega_f)\succ\mathbf{0}$ is the collective rotational Stokes resistance tensor for uniform rigid rotation $\bomega_i=\bOmega$ at fixed centers ($\bV_i=\mathbf{0},\bE=\mathbf{0}$, with $Y$-periodic pressure / zero macroscopic pressure gradient and \emph{no} additional zero-mean-flow constraint $\int_{\Omega_f}\bw\dd x=\mathbf{0}$, since fixing all particle centers already eliminates constant translations whereas an extra mean-flow constraint in an asymmetric cell would require a compensating uniform body force) and $\theta_{\max}:=\max_i\theta_i\in(0,1)$ parametrizes pairwise-disjoint protective shells $B(\bx_i,a_i/\theta_i)\setminus B_i\subset\Omega_f$ (where $\theta_i=(1+\delta_r)^{-1}$ is guaranteed automatically by the roughness clearance $|\bx_j+\bL_{ij}-\bx_i|\ge a_i^c+a_j^c$, noting that the shell bound diverges as $\delta_r\downarrow 0$, whereas smaller $\theta_i<(1+\delta_r)^{-1}$ require an additional pairwise-disjointness check).
\end{enumerate}
\end{theorem}

\begin{remark}[Related work, and what~\eqref{eq:thm4_disk} can show]
\label{rem:thm4}
Granular contact-stress and fabric formulations are classical in micromechanics~\cite{RothenburgBathurst1989,EllenbroekSnoeijer2007}; the new 3D contributions in Theorem~\ref{thm:4} are the dyadic fabric-conditioned certificate~\eqref{eq:thm4_fabric} (whose 4-normal isotropic attainment $\sqrt{3/2}\,\mu_p\Pi^c$ shows why naive spherical fourth-moment closure $\frac{1}{15}$ would fail) and the concentric protective-shell torque bound~\eqref{eq:thm4_asym_shell} with the explicit prefactor $3$. In practice, inverting~\eqref{eq:thm4_fabric} requires force-resolved normal fabric $\bA^n$, and on unaligned random-tangent networks cancellation restricts the certified lower bound to $[5.60\times 10^{-8},0.0636]$ across true $\mu_p\in[0.2,2.0]$ (Section~\ref{sec:numerics}), whereas aligned tangential shear networks approach sharpness. Note also that~\eqref{eq:thm4_disk} has frictionless upper limit $\frac{3}{2}\Pi^c$ on $|\Sigma_{xy}^{c,\sym}|$: observing $|\Sigma_{xy}^{c,\sym}|>\frac{3}{2}\Pi^c$ already certifies $\mu_p>0$ directly without measuring $N_1^c$. Conversely, when $|\Sigma_{xy}^{c,\sym}|\le\frac{3}{2}\Pi^c$ with unmeasured $N_1^c$, a frictionless completion (e.g.\ $N_1^c=0$) remains open so $|\Sigma_{xy}^{c,\sym}|$ alone cannot exclude $\mu_p=0$ via~\eqref{eq:thm4_disk}---while~\eqref{eq:thm4_disk} itself remains untested without $N_1^c$ (e.g.\ the admissible Coulomb stress $\bA=\mathrm{diag}(3,0,0)-\frac{1}{2}(\hat{\be}_x\otimes\hat{\be}_y+\hat{\be}_y\otimes\hat{\be}_x)$ has $\Pi^c=1$ and $|\Sigma_{xy}^{c,\sym}|=\frac{1}{2}<\frac{3}{2}$, yet $N_1^c=-3$ gives $\sqrt{(\Sigma_{xy}^{c,\sym})^2+(N_1^c)^2/4}=\sqrt{5/2}>\frac{3}{2}$). Within the restricted class of \emph{symmetric contact-stress observables} $(\Sigma_{xy}^{c,\sym},N_1^c,\lambda_{\min}(\bA),\bA^n)$, certifying $\mu_p>0$ in the $|\Sigma_{xy}^{c,\sym}|\le\frac{3}{2}\Pi^c$ regime requires either $\lambda_{\min}(\bA)<0$~\eqref{eq:thm4_cert_lmin}, a measured $N_1^c$ that violates~\eqref{eq:thm4_disk} with $\mu_p=0$, or normal-fabric measurements~\eqref{eq:thm4_fabric}; whenever the \emph{antisymmetric} contact stress $\bar{\bSigma}^{c,\asym}$ is separately observable (for $\bM_e^{\mathrm{roll}}=\mathbf{0}$), $\bar{\bSigma}^{c,\asym}\neq\mathbf{0}$ provides an independent friction certificate even when all symmetric tests pass (e.g.\ three unit-weight contacts along $\hat{\be}_x,\hat{\be}_y,\hat{\be}_z$ with normalized tangential forces $\alpha\hat{\be}_y,-\alpha\hat{\be}_x,\mathbf{0}$, $0<\alpha\le\mu_p$, yield $\bA=\bA^n=\bI$ and $\Sigma_{xy}^{c,\sym}=N_1^c=0$, yet $\bar{\bSigma}^{c,\asym}\neq\mathbf{0}$).
\end{remark}

\subsection{Law 5: inertia}\label{sec:law5}
Consider a 3D plane Couette cell $\Omega=\mathbb{T}_{L_x}\times(0,H)\times\mathbb{T}_{L_z}$ ($V=L_x H L_z>0$) with rigid no-slip walls $\bu|_{y=0}=\mathbf{0}$, $\bu|_{y=H}=U\hat{\be}_x$ ($U>0$, $\dot{\gamma}:=U/H>0$) containing $N\ge 1$ rigid particles $B_i(t)\subset\Omega$ of arbitrary Lipschitz shapes, uniform internal densities $\rho_{p,i}>0$ (so mass $m_i=\rho_{p,i}|B_i|$ and centers of mass $\bx_i(t)$ coincide with geometric centroids, $\br_i:=\bx-\bx_i(t)$), moment-of-inertia tensors $\bI_i(t)$ about $\bx_i(t)$, and solid fraction $\phi=V^{-1}\sum_{i=1}^N|B_i|\in(0,1)$ in an incompressible Newtonian fluid ($\rho_f>0$, $\mu_0>0$, $\Rep:=\rho_f\dot{\gamma}a^2/\mu_0$ with volume-equivalent characteristic radius $a:=(\frac{3}{4\pi N}\sum_{i=1}^N|B_i|)^{1/3}$ for general non-spherical Lipschitz particles in parts~\textup{(i)--(ii)}, reducing to the common sphere radius in part~\textup{(iii)}, where $\Rep=0$ denotes the creeping Stokes reference problem, and $\Omega_f(t):=\Omega\setminus\bigcup_i\overline{B_i(t)}$), with particle no-slip $\bu|_{\partial B_i(t)}=\bV_i(t)+\bomega_i(t)\times\br_i$.

Assume as a standing hypothesis the existence of a strong (or energy-equality Leray--Hopf, with $H^{-1/2}\times H^{1/2}$ wall/particle traction and stresslet dual pairings on Lipschitz boundaries) solution $(\bu,p,\bV_i,\bomega_i)$ of the coupled 3D Navier--Stokes and Newton--Euler equations with vertical gravity $\bg=-g\hat{\be}_y$ (or $\bg=\mathbf{0}$, excess-density gravitational potential energy $U_g(t):=\sum_{i=1}^N(\rho_{p,i}-\rho_f)|B_i|g\,y_i(t)$, automatically bounded on $\Omega$), positive hydrodynamic surface clearance for a.e.\ $t$, and time-integrable (finite-duration / regularized) collision forces and torques $\bF_i^{\mathrm{coll}}=\bF_i^{\mathrm{pp}}+\bF_i^{\mathrm{bot}}+\bF_i^{\mathrm{top}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$, $\bT_i^{\mathrm{coll}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$ acting across a finite-range regularized contact envelope or roughness clearance $\delta_r>0$ (e.g.\ contact radius $a_i^c=(1+\delta_r)a_i>a_i$ or short-range repulsive support at positive fluid separation $0<h\le h_{\mathrm{reg}}$ with well-defined lever arms $\br_{ie}$, rather than literal zero-gap geometric touching, which would carry zero $\mathrm{d}t$-measure under a.e.\ positive clearance) whose mechanical work rate $\mathcal{D}_{\mathrm{coll}}(t):=-\sum_i(\bF_i^{\mathrm{coll}}\cdot\bV_i+\bT_i^{\mathrm{coll}}\cdot\bomega_i)+U\sum_i F_{i,x}^{\mathrm{top}}$ obeys the elastic--dissipative passivity decomposition $\mathcal{D}_{\mathrm{coll}}(t)=\frac{\mathrm{d}U_{\mathrm{coll}}(t)}{\mathrm{d}t}+\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}(t)$ with a bounded elastic/repulsive contact potential $U_{\mathrm{coll}}\in W^{1,1}_{\mathrm{loc}}(\mathrm{d}t)$ and $\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}(t)\ge 0$ for a.e.\ $t$ (covering purely dissipative contacts $U_{\mathrm{coll}}\equiv 0$, conservative short-range repulsive barriers $\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}\equiv 0$, and viscoelastic Kelvin--Voigt spring--dashpot DEM rebound phases where $\mathcal{D}_{\mathrm{coll}}(t)$ can be pointwise negative while $\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}(t)\ge 0$ a.e.; idealized Dirac velocity jumps $\Delta\bV_i(t_k)\neq\mathbf{0}$ are excluded from the incompressible viscous balance, see Remark~\ref{rem:thm5}), together with local absolute continuity $K,U_g,U_{\mathrm{coll}}\in W^{1,1}_{\mathrm{loc}}(\mathrm{d}t)$ (excluding singular distributional storage jumps) and $P_{\mathrm{wall}},\int_{\Omega_f}2\mu_0|\be(\bu)|^2\dd x,\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$ so that the mechanical energy balance holds in integrated form $[K+U_g+U_{\mathrm{coll}}]_0^T=\int_0^T\bigl(P_{\mathrm{wall}}(t)-\int_{\Omega_f(t)}2\mu_0|\be(\bu)|^2\dd x-\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}(t)\bigr)\dd t$ on every finite interval $[0,T]$, with $\lim_{T\to\infty}T^{-1}[K+U_g+U_{\mathrm{coll}}]_0^T=0$ and $\lim_{T\to\infty}T^{-1}[U_{\mathrm{coll}}]_0^T=0$ (whence $\langle\mathcal{D}_{\mathrm{coll}}\rangle=\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}\rangle\ge 0$).

Define $P_{\mathrm{wall}}(t):=U\int_{y=H}\sigma_{xy}\dd x\dd z + U\sum_i F_{i,x}^{\mathrm{top}}(t)$ and $\mu_{\mathrm{eff}}(\Rep):=\langle P_{\mathrm{wall}}\rangle/(\dot{\gamma}^2 V)$. At a.e.\ $t$, let $\bu_{\mathrm{St}}(\cdot,t)$ be the force- and torque-free Stokes solution in $\Omega_f(t)$ matching the wall BCs with instantaneous viscosity $\mu_{\mathrm{St}}(\Omega(t)):=(\dot{\gamma}^2 V)^{-1}\int_{\Omega_f(t)}2\mu_0|\be(\bu_{\mathrm{St}})|^2\dd x$, and $\bu_{\mathrm{in}}:=\bu-\bu_{\mathrm{St}}$.

Here $\bE=\sym(\dot{\gamma}\,\hat{\be}_x\otimes\hat{\be}_y)$, $K$ is the kinetic energy of the fluid and the particles, $\bF_i^{\mathrm{pp}}$, $\bF_i^{\mathrm{bot}}$ and $\bF_i^{\mathrm{top}}$ are the collision forces from other particles, from the bottom wall and from the top wall, and $\Omega_{\Rep}$ and $\Omega_0$ are the arrangements that occur at $\Rep$ and at $\Rep=0$. In part~\textup{(iii)}, $d_{\mathrm{wall}}$ is the smallest distance of a sphere center to a wall, $\bu_{\mathrm{rel},i}(\br,t):=\bu(\bx_i(t)+\br,t)-\bV_i(t)$ is the velocity relative to the center of sphere $i$, and $\bu_{\mathrm{St}}^{(0)}$ is the Stokes flow around an isolated, freely rotating sphere in the shear flow, written out in Section~\ref{sec:proof5}, Step~4a. In the norm $\|\bg\|_{H^{-1}_\sigma(A_i)}$ the letter $\bg$ stands for any vector field.

\begin{theorem}[3D Finite-Inertia Navier--Stokes Suspension Pythagorean Dissipation Law]
\label{thm:5}
Under the setup above, assuming the time averages exist as $T\to\infty$, for all $\Rep\in[0,\infty)$ and $\rho_{p,i}/\rho_f\in(0,\infty)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \parthead{(Instantaneous Orthogonality, Pythagorean Identity \& Universal Floor.)} At a.e.\ instant $t$, $\int_{\Omega_f(t)}2\mu_0\be(\bu_{\mathrm{St}}):\be(\bu_{\mathrm{in}})\dd x=0$, and
\begin{equation}
\mu_{\mathrm{eff}}(\Rep) = \langle\mu_{\mathrm{St}}(\Omega(t))\rangle + \underbrace{\frac{1}{\dot{\gamma}^2 V}\left\langle\int_{\Omega_f(t)}2\mu_0|\be(\bu_{\mathrm{in}})|^2\dd x\right\rangle}_{\Delta\mu_{\mathrm{in}}(\Rep)\ge 0} + \underbrace{\frac{\langle\mathcal{D}_{\mathrm{coll}}\rangle}{\dot{\gamma}^2 V}}_{\Delta\mu_{\mathrm{coll}}\ge 0} \ge \langle\mu_{\mathrm{St}}(\Omega(t))\rangle,
\label{eq:thm5_pyth}
\end{equation}
where $\langle\mathcal{D}_{\mathrm{coll}}\rangle=\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}\rangle\ge 0$. Hence $\mu_{\mathrm{eff}}(\Rep)\ge\mu_0(1-\phi)^{-1}$ at every finite $H/a$, and $\mu_{\mathrm{eff}}(\Rep)\ge\mu_{\mathrm{HS}}(\phi)$ in the bulk homogenization limit $H/a\to\infty$ for particle families with uniformly bounded diameters $\max_i\mathrm{diam}(B_i)\le C a$ ($\mathrm{diam}(B_i)/H\to 0$), vanishing wall-layer solid fraction, and convergence to a macro-homogeneous statistically isotropic effective medium (or directly in Corollary~\ref{cor:thm5_le} for periodic states whose frozen effective Stokes tensor is macroscopically isotropic or under an $\mathrm{SO}(3)$-invariant distribution of the entire periodic geometry). Relative to a zero-excess force- and torque-free Stokes reference ($\Delta\mu_{\mathrm{in}}(0)=\Delta\mu_{\mathrm{coll}}(0)=0$), any reduction $\mu_{\mathrm{eff}}(\Rep)<\mu_{\mathrm{eff}}(0)$ strictly requires $\langle\mu_{\mathrm{St}}(\Omega_{\Rep})\rangle<\langle\mu_{\mathrm{St}}(\Omega_0)\rangle$.

\item \parthead{(Exact Strain-Energy $H^{-1}$ Dual Variational Formula.)} On the homogeneous strain-energy Hilbert space $\mathcal{V}_{\mathrm{rig}}(\Omega_f(t)):=\{\bw\in H^1(\Omega_f(t)):\nabla\cdot\bw=0,\ \bw|_{y=0,H}=\mathbf{0},\ \bw|_{\partial B_i}=\bW_i+\bOmega_i\times\br_i\}$ equipped with the norm $(\int_{\Omega_f(t)}2\mu_0|\be(\bw)|^2\dd x)^{1/2}$, assuming continuity of the inertial functional
\begin{align*}
\langle\mathcal{F}_{\mathrm{in}}(t),\bw\rangle &:= -\int_{\Omega_f(t)}\rho_f\bigl(\partial_t\bu+(\bu\cdot\nabla)\bu-\bg\bigr)\cdot\bw\dd x \\
&\quad -\sum_{i=1}^N\!\left[\bigl(m_i(\dot{\bV}_i-\bg)-\bF_i^{\mathrm{coll}}\bigr)\cdot\bW_i+\!\left(\frac{\mathrm{d}(\bI_i\bomega_i)}{\mathrm{d}t}-\bT_i^{\mathrm{coll}}\right)\!\cdot\bOmega_i\right],
\end{align*}
we have
\begin{equation}
\int_{\Omega_f(t)}2\mu_0|\be(\bu_{\mathrm{in}})|^2\dd x = \sup_{\bw\in\mathcal{V}_{\mathrm{rig}}(\Omega_f(t))\setminus\{\mathbf{0}\}}\frac{|\langle\mathcal{F}_{\mathrm{in}}(t),\bw\rangle|^2}{\int_{\Omega_f(t)}2\mu_0|\be(\bw)|^2\dd x},
\label{eq:thm5_hminus1}
\end{equation}
attained uniquely up to nonzero scaling when $\mathcal{F}_{\mathrm{in}}(t)\neq 0$ (as the squared projected dual norm on $\mathcal{V}_{\mathrm{rig}}(\Omega_f(t))$). For any vanishing-trace solenoidal $\bw\in H^1_0(\Omega_f(t))$, particle accelerations, gravity, and collisions drop out identically.

\item \parthead{(Exact Unrestricted Spherical-Shell Co-Moving Dilute $O(\Rep^2)$ Floor.)} Along any ordered, non-encountering bulk dilute sheared family of $N\ge 1$ spheres of radius $a$ under neutral buoyancy ($\rho_{p,i}=\rho_f$, or $\bg=\mathbf{0}$---noting $\bg=\mathbf{0}$ removes buoyancy without implying equal particle and fluid inertias---or vanishing buoyancy-to-shear ratio $|\rho_{p,i}-\rho_f|ga/(\mu_0\dot{\gamma})\to 0$ as $\Rep\to 0$) surrounded uniformly by pairwise-disjoint shells $A_i(t):=B_{La}(\bx_i(t))\setminus B_a(\bx_i(t))\subset\Omega_f(t)$ ($L>1$ fixed) with $\inf_t d_{\min}(t)/(La)\to\infty$ (where $d_{\min}$ denotes the minimum center-to-center distance to any other sphere or nonzero periodic image, including for $N=1$) and $\inf_t d_{\mathrm{wall}}(t)/(La)\to\infty$, satisfying the ordered normalized convective-forcing and co-moving unsteadiness convergence norms (using the homogeneous solenoidal dual norm $\|\bg\|_{H^{-1}_\sigma(A_i)}:=\sup_{\bw\in H^1_{0,\sigma}(A_i)\setminus\{\mathbf{0}\}}|\int_{A_i}\bg\cdot\bw\dd\br|/\|\nabla\bw\|_{L^2(A_i)}$, where $\|\nabla\bw\|_{L^2(A_i)}=\sqrt{2}\|\be(\bw)\|_{L^2(A_i)}$ on $H^1_{0,\sigma}(A_i)$, yielding the exact $\dot{\gamma}^2 a^{7/2}$ scaling)
\begin{align*}
\limsup_{\Rep\to 0}\sup_{i,t}\frac{\|(\bu_{\mathrm{rel},i}\cdot\nabla_{\br})\bu_{\mathrm{rel},i}-(\bu_{\mathrm{St}}^{(0)}\cdot\nabla_{\br})\bu_{\mathrm{St}}^{(0)}\|_{H^{-1}_\sigma(A_i)}}{\dot{\gamma}^2 a^{7/2}} &\le \varepsilon_1\!\left(\frac{d_{\min}}{La},\frac{d_{\mathrm{wall}}}{La}\right) \to 0, \\
\limsup_{\Rep\to 0}\sup_{i,t}\frac{\|\partial_t\bu_{\mathrm{rel},i}|_{\br}\|_{H^{-1}_\sigma(A_i)}}{\dot{\gamma}^2 a^{7/2}} &\le \varepsilon_2\!\left(\frac{d_{\min}}{La},\frac{d_{\mathrm{wall}}}{La}\right) \to 0,
\end{align*}
as $d_{\min}/(La),d_{\mathrm{wall}}/(La)\to\infty$, optimizing~\eqref{eq:thm5_hminus1} over the \emph{entire unrestricted} solenoidal shell space $H^1_{0,\sigma}(A_i(t)):=\{\bw\in H^1_0(A_i(t)):\nabla\cdot\bw=0\}$ via the exact 3D Stokes Dirichlet solution $-\mu_0\Delta\bw_{\mathrm{full}}+\nabla p_{\mathrm{full}}=\bfvec_{\mathrm{conv}}:=\rho_f(\bu_{\mathrm{St}}^{(0)}\cdot\nabla_{\br})\bu_{\mathrm{St}}^{(0)}$ yields the exact closed-form rational optimum (attained along the unique maximizing direction $\bw_{\mathrm{full}}$, unique up to nonzero real scalar multiples)
\begin{equation}
\liminf_{\substack{\inf_t d_{\min}/(La)\to\infty \\ \inf_t d_{\mathrm{wall}}/(La)\to\infty}}\,\liminf_{\Rep\to 0}\frac{\Delta\mu_{\mathrm{in}}(\Rep)}{\mu_0\,\phi\,\Rep^2} \ge c_{\mathrm{in}}^{\mathrm{full}}(L) := c_{T3}(L) + c_{P2,0}(L) + c_{P2,2c}(L) + c_{P4}(L) > 0,
\label{eq:thm5_cin}
\end{equation}
where \emph{modulo gradients} (equivalently, its solenoidal dual action $\langle\bfvec_{\mathrm{conv}},\bw\rangle$ on $H^1_{0,\sigma}(A_i)$, or $-\mu_0\Delta\bw_{\mathrm{full}}=\bfvec_{\mathrm{conv}}-\nabla p_{\mathrm{full}}$---noting that raw $\bfvec_{\mathrm{conv}}$ has a nonzero degree-$0$ radial mean $-\frac{1}{6}\rho_f\dot{\gamma}^2 a$ at $r=a$ absorbed into $\nabla p_{\mathrm{full}}$), $\bfvec_{\mathrm{conv}}$ projects onto \emph{exactly four} orthogonal Mie (poloidal--toroidal) vector spherical harmonics $\{T_3,P_{2,0},P_{2,2c},P_4\}$ with identically zero solenoidal residual outside them (including all $\ell\ge 5$), giving four closed-form rational channel contributions (written explicitly in Section~\ref{sec:proof5}, Step~4a, with no logarithms): $c_{\mathrm{in}}^{\mathrm{full}}(2)=2.883320\times 10^{-3}$, $c_{\mathrm{in}}^{\mathrm{full}}(4)=6.077178\times 10^{-2}$, $c_{\mathrm{in}}^{\mathrm{full}}(8)=3.030204\times 10^{-1}$, $c_{\mathrm{in}}^{\mathrm{full}}(20)=1.233864$, and large-shell asymptote
\[
c_{\mathrm{in}}^{\mathrm{full}}(L) = \frac{785}{9408}\,L - \frac{275453}{564480} + \frac{185}{168\,L} + O(L^{-2}) \qquad \left(\frac{785}{9408}\approx 0.083440\right).
\]
Non-vacuity of these hypotheses is proved for every fixed $L>1$ in Lemma~\ref{lem:thm5_midplane} (Section~\ref{sec:proof5}) on the steady co-moving branch of a single neutrally buoyant midplane sphere ($N=1$) in $\Omega=\mathbb{T}_\ell\times(0,\ell)\times\mathbb{T}_\ell$ as $\ell/(La)\to\infty$. \emph{Immediate divergence corollary:} whenever the hypotheses of~\eqref{eq:thm5_cin} hold for \emph{every} fixed $L>1$ (in particular on the steady midplane sphere branch of Lemma~\ref{lem:thm5_midplane}), the outer limit $\inf_t d_{\min}/(La),\inf_t d_{\mathrm{wall}}/(La)\to\infty$ is equivalent at each fixed $L$ to $\inf_t d_{\min}/a,\inf_t d_{\mathrm{wall}}/a\to\infty$, so the left-hand side of~\eqref{eq:thm5_cin} is independent of $L$ and hence diverges to $+\infty$ as $L\to\infty$:
\[
\liminf_{\substack{\inf_t d_{\min}/a\to\infty \\ \inf_t d_{\mathrm{wall}}/a\to\infty}}\,\liminf_{\Rep\to 0}\frac{\Delta\mu_{\mathrm{in}}(\Rep)}{\mu_0\,\phi\,\Rep^2} = +\infty,
\]
proving directly that no finite $O(\Rep^2)$ coefficient survives the ordered dilute limit.
\end{enumerate}
\end{theorem}

\begin{corollary}[Lees--Edwards Periodic Cell Equivalent]
\label{cor:thm5_le}
In a 3D Lees--Edwards periodic shear cell $Y(t)$ of volume $V$ containing $N\ge 1$ rigid particles of arbitrary Lipschitz shapes (uniform internal densities $\rho_{p,i}>0$, centers of mass $\bx_i(t)$, $\br_i:=\bx-\bx_i(t)$, inertia tensors $\bI_i(t)$ about $\bx_i(t)$) under strictly zero body force ($\bg=\mathbf{0}$), inherit the standing solution regularity, $H^{-1/2}\times H^{1/2}$ traction/stresslet dual pairings, positive a.e.\ hydrodynamic clearance, time-integrable finite-range/roughness-regularized collision forces and torques $\bF_i^{\mathrm{coll}},\bT_i^{\mathrm{coll}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$ (supported at positive fluid separation rather than literal zero-gap touching), and existence of long-time averages of Theorem~\ref{thm:5}, and impose the invariant mass-weighted zero-momentum condition $\widetilde{\bP}(t):=\int_{\Omega_f(t)}\rho_f\tilde{\bu}\dd x+\sum_{i=1}^N m_i\tilde{\bV}_i=\mathbf{0}$ ($\dot{\widetilde{\bP}}=-\bL\widetilde{\bP}$, valid for all $\rho_{p,i}/\rho_f>0$, with rigid interior extension $\tilde{\bu}=\tilde{\bV}_i+\bomega_i\times\br_i-\bL\br_i$). Assume pairwise contacts $e=(i,j)\in\mathcal{C}$ (counted once modulo $Y(t)$-translations) across physical lattice displacements $\mathbf{m}_e:=\bF(t)\mathbf{m}_e^{\bQ}$ with center-of-mass branch vector $\bl_e:=\bx_j+\mathbf{m}_e-\bx_i$ (which for non-spherical shapes need not align with the contact normal), action--reaction force $\bfvec_e$ exerted \emph{by} periodic image $j+\mathbf{m}_e$ \emph{on} particle $i$, compatible contact points ($\br_{ie}-\br_{je}=\bl_e$), and elastic--dissipative image-relative passivity $\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}(t)=\frac{\mathrm{d}U_{\mathrm{coll}}(t)}{\mathrm{d}t}+\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}(t)$ with bounded contact potential $U_{\mathrm{coll}}\in W^{1,1}_{\mathrm{loc}}(\mathrm{d}t)$ and $\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}(t)\ge 0$ a.e., defining
\[
\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}(t) := -\sum_{i=1}^N\bigl(\bF_i^{\mathrm{coll}}\cdot\bV_i+\bT_i^{\mathrm{coll}}\cdot\bomega_i\bigr) + \sum_{e\in\mathcal{C}}\bfvec_e\cdot(\bL\mathbf{m}_e) = \frac{\mathrm{d}U_{\mathrm{coll}}(t)}{\mathrm{d}t} + \mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}(t).
\]
For $\tilde{K}(t):=\frac{1}{2}\int_{\Omega_f(t)}\rho_f|\tilde{\bu}|^2\dd x+\frac{1}{2}\sum_{i=1}^N(m_i|\tilde{\bV}_i|^2+\bomega_i\cdot\bI_i\bomega_i)$, assume $\tilde{K},U_{\mathrm{coll}},\sum_{i=1}^N(\bI_i\bomega_i)_z\in W^{1,1}_{\mathrm{loc}}(\mathrm{d}t)$ (excluding singular distributional storage terms) and $V\bar{\Sigma}_{xy}^{\mathrm{tot}}\dot{\gamma},\int_{\Omega_f}2\mu_0|\be(\bu)|^2\dd x,\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$ under $\bF_i^{\mathrm{coll}},\bT_i^{\mathrm{coll}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$; then on every finite interval $[0,T]$ (and a.e.\ differentially),
\[
\left[\tilde{K}+U_{\mathrm{coll}}+\frac{\dot{\gamma}}{2}\sum_{i=1}^N(\bI_i\bomega_i)_z\right]_0^T = \int_0^T\!\left(V\bar{\Sigma}_{xy}^{\mathrm{tot}}(t)\dot{\gamma} - \int_{\Omega_f(t)}2\mu_0|\be(\bu)|^2\dd x - \mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}(t)\right)\dd t
\]
(a.e.\ $\frac{\mathrm{d}(\tilde{K}+U_{\mathrm{coll}})}{\mathrm{d}t}=V\bar{\Sigma}_{xy}^{\mathrm{tot}}\dot{\gamma}-\frac{\dot{\gamma}}{2}\sum_{i=1}^N\frac{\mathrm{d}(\bI_i\bomega_i)_z}{\mathrm{d}t}-\int_{\Omega_f(t)}2\mu_0|\be(\bu)|^2\dd x-\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}(t)$, equivalently $\frac{\mathrm{d}\tilde{K}}{\mathrm{d}t}=\dots-\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}(t)$), where the total periodic shear stress is explicitly
\begin{align*}
\bar{\Sigma}_{xy}^{\mathrm{tot}} &:= \frac{1}{V}\int_{\Omega_f(t)}2\mu_0 e_{xy}(\bu)\dd x + \bar{\Sigma}_{xy}^{\mathrm{stresslet}} + \!\left(\bar{\Sigma}_{xy}^{\mathrm{coll,IK}} + \frac{1}{2V}\sum_{i=1}^N T_{i,z}^{\mathrm{coll}}\right) \\
&\quad - \frac{1}{V}\!\left(\int_{\Omega_f(t)}\rho_f\tilde{u}_x\tilde{u}_y\dd x + \sum_{i=1}^N m_i\tilde{V}_{i,x}\tilde{V}_{i,y}\right),
\end{align*}
with symmetric particle stresslet $\bar{\Sigma}_{xy}^{\mathrm{stresslet}}:=\frac{1}{2V}\sum_{i=1}^N\int_{\partial B_i}[(\bsigma\bn_i)_x r_{i,y}+(\bsigma\bn_i)_y r_{i,x}]\dd S$ (canonical $H^{-1/2}\times H^{1/2}$ dual pairing $\frac{1}{\dot{\gamma}V}\sum_{i=1}^N\langle\bsigma\bn_i,\bE\br_i\rangle$ on Lipschitz boundaries) and unsymmetrized Irving--Kirkwood collision stress $\bar{\Sigma}_{xy}^{\mathrm{coll,IK}}:=\frac{1}{V}\sum_{e\in\mathcal{C}}f_{e,x}\ell_{e,y}$ (satisfying $\bar{\Sigma}_{xy}^{\mathrm{coll,IK}}+\frac{1}{2V}\sum_i T_{i,z}^{\mathrm{coll}}=\bar{\Sigma}_{xy}^{\mathrm{coll,sym}}$ identically, including with internal equal-and-opposite rolling couples $\pm\bM_e^{\mathrm{roll}}$, since $\sum_i\bT_i^{\mathrm{coll}}=\sum_{e\in\mathcal{C}}\bl_e\times\bfvec_e$). Whenever $\tilde{K}(t)$, $U_{\mathrm{coll}}(t)$, and $\sum_i(\bI_i\bomega_i)_z$ remain bounded and long-time averages exist as $T\to\infty$, all time-derivative terms vanish under long-time averaging, giving $\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}\rangle=\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}\rangle\ge 0$, so~\eqref{eq:thm5_pyth}--\eqref{eq:thm5_hminus1} hold for arbitrary Lipschitz shapes on $\mathcal{V}_{\mathrm{rig}}^{\mathrm{per}}(\Omega_f(t))/\mathbb{R}^3$ (where $\langle\mathcal{F}_{\mathrm{in}}^{\mathrm{per}}(t),\mathbf{c}\rangle=0$ on constant translations) for $\mu_{\mathrm{eff}}(\Rep):=\langle\bar{\Sigma}_{xy}^{\mathrm{tot}}\rangle/\dot{\gamma}$ (with $\mu_{\mathrm{HS}}(\phi)$ holding directly for periodic states whose frozen effective Stokes tensor is macroscopically isotropic or under an $\mathrm{SO}(3)$-invariant distribution of the entire periodic geometry---distinct from isotropic contact normals alone), while~\eqref{eq:thm5_cin} holds specifically along any dilute \emph{spherical} periodic family satisfying the isolation, local $H^{-1}_\sigma(A_i)$ convergence, and co-moving unsteadiness hypotheses of Theorem~\ref{thm:5}(iii).
\end{corollary}

\begin{remark}[Unrestricted Shell Dual Norm, Fixed-Cell vs.\ Unbounded $\Rep$ Regime, and Exclusion of Dirac Impulses]
\label{rem:thm5}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.0em,itemsep=2pt]
\item \emph{Full-shell optimality vs.\ unbounded $\Rep^{3/2}$ scaling:} Because $-\mu_0\Delta\bw_{\mathrm{full}}+\nabla p_{\mathrm{full}}=\bfvec_{\mathrm{conv}}$ holds pointwise in $A_i$ with $\bw_{\mathrm{full}}\in H^1_{0,\sigma}(A_i)$, $c_{\mathrm{in}}^{\mathrm{full}}(L)$ is the exact closed-form squared solenoidal dual norm (improving by $2.507\times$ at $L=2$, $1.796\times$ at $L=4$, and $\frac{157}{126}\approx 1.246\times$ as $L\to\infty$ over the best value within the one-mode family $\bw=\nabla\times(h(r)\,xy\,\hat{\be}_z)$ with $h=h'=0$ at $r=a$ and $r=La$, which is $c_{\mathrm{in}}^{(1)}(L)=\frac{5(L-1)^5(9L^2+17L+9)}{168\,Q_6(L)}\sim\frac{15}{224}L$, with $Q_6$ as in Section~\ref{sec:proof5}, Step~4a). Equation~\eqref{eq:thm5_hminus1} is the variational counterpart to inertial reciprocal-theorem representations~\cite{HoLeal1974,LovalentiBrady1993};~\eqref{eq:thm5_cin} operates strictly in the \emph{fixed-cell $\Rep\to 0$ first} regime (proving no finite $O(\Rep^2)$ dilute limit exists without asserting an $O(\ell/a)$ full-domain growth rate), whereas in an unbounded fluid at fixed small $\Rep>0$ the outer $0.600\,\phi\,\Rep^{3/2}$ wake dominates~\cite{LinPeerySchowalter1970,RajaSubramanianKoch2010,SubramanianKoch2011} (heuristically echoed by $L\sim\Rep^{-1/2}$ in $\Rep^2 c_{\mathrm{in}}^{\mathrm{full}}(L)$); finite-inertia DNS typically reports net thickening~\cite{KulkarniMorris2008,PicanoBreugemMitraBrandt2013,HaddadiMorris2014}.
\item \emph{Exclusion of Dirac velocity jumps and eccentric-cavity counterexample:} Idealized Dirac velocity jumps $(\Delta\bV_i(t_k),\Delta\bomega_i(t_k))\neq(\mathbf{0},\mathbf{0})$ are excluded because whenever the rigid normal-jump trace $g_{\mathrm{imp}}:=(\Delta\bV_i+\Delta\bomega_i\times\br_i)\cdot\bn_i\in H^{-1/2}(\partial\Omega_f)$ is nonvanishing, the Kirchhoff--Kelvin pressure impulse ($\Delta\Pi_{\mathrm{imp}}=0$ with componentwise Neumann pressure gauges on disconnected fluid domains such as exterior plus enclosed cavity, $-\rho_f^{-1}\partial_{n_i}\Pi_{\mathrm{imp}}=g_{\mathrm{imp}}$, $\rho_f\Delta\bu=-\nabla\Pi_{\mathrm{imp}}$) forces strictly positive added-mass energy $\frac{1}{2}\int_{\Omega_f}\rho_f|\Delta\bu|^2\dd x=-\frac{1}{2}\sum_i(\bJ_i^{\mathrm{hyd,imp}}\cdot\Delta\bV_i+\bL_i^{\mathrm{hyd,imp}}\cdot\Delta\bomega_i)>0$ (ruling out vanishing of all generalized hydrodynamic impulses $(\bJ_i^{\mathrm{hyd,imp}},\bL_i^{\mathrm{hyd,imp}})$ and creating a transient tangential vortex sheet wherever no-slip mismatches). For general Lipschitz shapes with $\Delta\bomega_i\neq\mathbf{0}$, positive energy does not force nonzero \emph{linear} impulse: a uniform sphere (outer volume $V_o$) with an eccentric spherical fluid cavity ($V_c/V_o=\frac{1}{8}$, $\mathbf{o}=0.04\hat{\be}_x$, $\mathbf{c}=0.32\hat{\be}_x$, $\rho_f V_o=1$, $\Delta\bomega=\hat{\be}_z$, $\Delta\bV=-0.096\hat{\be}_y$) gives $\bJ^{\mathrm{hyd,imp}}=\mathbf{0}$ identically while $\bL^{\mathrm{hyd,imp}}=-\frac{49}{6250}\hat{\be}_z$ carries energy $\frac{49}{12500}=0.00392>0$ (checked by computer algebra); purely linear $\bJ_i^{\mathrm{hyd,imp}}\neq\mathbf{0}$ holds whenever angular pressure-impulse work vanishes (e.g.\ solid spheres or $\Delta\bomega_i=\mathbf{0}$).
\item \emph{Impulsive stresslet geometry and periodic caveats:} In Lees--Edwards shear, $\Pi_{\mathrm{imp}}$ adds an impulsive stresslet atom $+\dot{\gamma}V\bar{\Sigma}_{xy}^{\mathrm{stresslet,imp}}(t_k)$ whose value depends on geometry: an isolated equal-sphere pair along $(\hat{\be}_x+\hat{\be}_y)/\sqrt{2}$ with $\Delta\bV_2=-\Delta\bV_1=v\hat{\bn}_{12}$ gives $2\pi\rho_f v a^4(a/d)^4+O(\rho_f v a^4[(a/d)^7+(a/L_{\mathrm{cell}})^4])>0$, whereas two equal spheres on the $x$-axis in a $y$-reflection-symmetric cell with $\Delta\bV_{1,2}=\mp v\hat{\be}_x$ give $\bar{\Sigma}_{xy}^{\mathrm{stresslet,imp}}(t_k)=0$ identically. A dilute periodic Bravais lattice in Corollary~\ref{cor:thm5_le} is an unproved candidate multi-image family, and nonzero body forces are excluded there because differential sedimentation performs net work when $\rho_{p,i}\neq\rho_f$.
\end{enumerate}
\end{remark}

\section{Proof of Theorem~\ref{thm:1}: Brownian Colloidal Smoluchowski--Stokes Law}
\label{sec:proof1}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Under the constrained full-cell zero-mean-flux periodic Stokes minimization over $\mathcal{W}_{\mathrm{per}}(\bW)$ ($\int_{\Omega_f}\bw\dd x+\sum_i|B_i|\bW_i=\mathbf{0}$~\cite{Hasimoto1959,BradyPhillipsLesterBossis1988,DuerinckxGloria2022Sed,Felderhof1976,KimKarrila1991}), Korn's and Poincar\'e's inequalities make $\min_{\bw\in\mathcal{W}_{\mathrm{per}}(\bW)}\frac{1}{2}\int_{\Omega_f}2\mu_0|\be(\bw)|^2\dd x$ a strictly positive-definite quadratic form on $\mathbb{R}^{3N}$; integrating $-\nabla\cdot\bsigma_{\mathrm{per}}+\boldsymbol{\lambda}=\mathbf{0}$ ($\boldsymbol{\lambda}=\frac{1}{|\Omega_f|}\sum_j\bF_j^{\mathrm{per}}$) against any $\bw\in\mathcal{W}_{\mathrm{per}}(\bW')$ yields $\int_{\Omega_f}2\mu_0\be(\bu):\be(\bw)\dd x=\sum_{i=1}^N\widetilde{\bF}_i\cdot\bW_i'$ with conjugate forces $\widetilde{\bF}_i=\bF_i^{\mathrm{per}}+|B_i|\boldsymbol{\lambda}=\bF_i^{\mathrm{per}}+\frac{|B_i|}{|\Omega_f|}\sum_{j=1}^N\bF_j^{\mathrm{per}}$, proving directly $\widetilde{\bR}_{FU}=\widetilde{\bR}_{FU}^\top\succ\mathbf{0}$, $\bM=\widetilde{\bR}_{FU}^{-1}=\bM^\top\succ\mathbf{0}$ on all of $\mathbb{R}^{3N}$ (reducing to $\widetilde{\bF}_i=\bF_i^{\mathrm{per}}$ on $\sum_j\bF_j^{\mathrm{per}}=\mathbf{0}$), and $(\widetilde{\bR}_{SU}\bM)^\top:\bE=\bM\widetilde{\bR}_{FE}:\bE=\bC:\bE$. Adopting the Batchelor--Brady constitutive stress-power relation~\cite{Batchelor1970,Batchelor1977,Brady1993} as our standing physical hypothesis across models~\textup{(a)--(c)} (noting that while Lorentz reciprocity supplies resistance-block symmetry, a complete microscopic derivation of the thermal stress additionally requires consistent stochastic conventions),
\begin{equation}
\begin{aligned}
V\,\bar{\bSigma}^{\mathrm{th}}:\bE &= \int_{\mathcal{C}_N}\Psi\,\partial_t\tilde{U}\dd\bX + k_B T\oint_{\partial\mathcal{C}_N}\Psi\,v_{\mathrm{aff},\partial}\dd S \\
&\quad + \int_{\mathcal{C}_N}\Psi(\bC(\bX):\bE)\cdot\nabla_{\bX}\Phi\dd\bX.
\end{aligned}
\label{eq:pf1_bb}
\end{equation}

\textbf{Step 1 (Comoving Lees--Edwards torus and lattice derivative).}
In comoving coordinates $\bQ\in\mathbb{T}^{3N}$ ($\bx_i=\bF(t)\bq_i$, $\dot{\bF}=\bL\bF$, $\det\bF=1$, $\dd\bQ=\dd\bX$), $\partial_t\br_{ij,\mathbf{m}}|_{\bQ}=\bL\br_{ij,\mathbf{m}}$; for general invariant potentials $\partial_t\tilde{U}(\bQ,t)=\partial_t[U(\bF(t)\bQ)]|_{\bQ}$ (specializing for pair sums to $\frac{1}{2}\sum'_{i,j,\mathbf{m}}\nabla_{\br}u(\br_{ij,\mathbf{m}})\cdot(\bL\br_{ij,\mathbf{m}})$), and $\partial_t\tilde{\Psi}=-\nabla_{\bX}\cdot\bJ_{\mathrm{rel}}$ on $\mathcal{C}_N^{\bQ}(t)$.

\textbf{Step 2 (Exact Reynolds transport and boundary cancellation).}
On each smooth contact face $g(\bQ,t):=|\br_{ij,\mathbf{m}}(\bQ,t)|^2-(b_{\mathrm{hc},i}+b_{\mathrm{hc},j})^2=0$ ($g>0$ inside $\mathcal{C}_N^{\bQ}$, outward physical normal $\hat{\bn}_{\mathrm{out}}=-\nabla_{\bX}g/|\nabla_{\bX}g|$), $(\bF\dot{\bQ})\cdot\hat{\bn}_{\mathrm{out}}=-v_{\mathrm{aff},\partial}$. Differentiating $\mathcal{F}[\Psi](t)=\int_{\mathcal{C}_N^{\bQ}(t)}\tilde{\Psi}\tilde{\Phi}\dd\bQ$ via Reynolds transport and integrating $-\nabla_{\bX}\cdot\bJ_{\mathrm{rel}}$ by parts gives
\begin{align*}
\frac{\mathrm{d}\mathcal{F}}{\mathrm{d}t} &= \int_{\mathcal{C}_N}\!\bigl(\bJ_{\mathrm{rel}}\cdot\nabla_{\bX}\Phi + \Psi\,\partial_t\tilde{U}\bigr)\dd\bX \\
&\quad - \oint_{\partial\mathcal{C}_N}(\Phi+k_B T)(\bJ_{\mathrm{rel}}\cdot\hat{\bn}_{\mathrm{out}})\dd S
- \oint_{\partial\mathcal{C}_N}\Psi\Phi\,v_{\mathrm{aff},\partial}\dd S.
\end{align*}
Zero-flux $\bJ_{\mathrm{rel}}\cdot\hat{\bn}_{\mathrm{out}}=-\Psi v_{\mathrm{aff},\partial}$ cancels the $\Phi$-weighted boundary terms identically and leaves $+k_B T\oint_{\partial\mathcal{C}_N}\Psi v_{\mathrm{aff},\partial}\dd S$.

\textbf{Step 3 (Proof of~\eqref{eq:thm1_free_energy} and~\eqref{eq:thm1_partition}).}
Substituting $\bJ_{\mathrm{rel}}=\Psi(\bC:\bE)-\Psi\bM\nabla_{\bX}\Phi$ and comparing with~\eqref{eq:pf1_bb} yields~\eqref{eq:thm1_free_energy} (cf.~\cite{SpeckMehlSeifert2008}); long-time averaging ($\langle\mathrm{d}\mathcal{F}/\mathrm{d}t\rangle=0$) and dividing by $2V|\bE|^2$ proves~\eqref{eq:thm1_partition}. Since $\bM\succ\mathbf{0}$ and $\Psi>0$, $\Delta\mu_{\mathrm{therm}}\ge 0$; for a $T_{\mathrm{LE}}$-periodic solution (or for the invariant-law expectation of a statistically stationary solution under an invariant probability law with integrable entropy production---not merely a vanishing long-time trajectory average along a single non-ergodic trajectory), equality holds iff $\nabla_{\bX}\Phi=\mathbf{0}$ a.e.\ (and a.s.\ under the invariant law) on $\mathrm{supp}(\Psi)$. Rigid-sphere bounds on $\mu_\infty$ follow from~\cite{HashinShtrikman1963,KellerRubenfeldMolyneux1967} in the statistically isotropic bulk limit and from Milton--Kohn's anisotropic trace bound~\cite{MiltonKohn1988} (via AM--HM) for $\mathrm{SO}(3)$-orientation-averaged finite periodic cells.

\textbf{Step 4 (Soft $O(\Pe^{-1})$ ceilings~\eqref{eq:thm1_soft_general}--\eqref{eq:thm1_soft_pair}, exact $C^2$ $O(\Pe^{-2})$ law~\eqref{eq:thm1_pe2_exact}--\eqref{eq:thm1_pe2_asymp}, and contact-layer escape~\eqref{eq:thm1_hard_escape}).}
Expanding $\nabla_{\bX}\Phi=k_B T\nabla_{\bX}\ln\Psi+\nabla_{\bX}U$ in~\eqref{eq:pf1_bb} and integrating $k_B T(\bC:\bE)\cdot\nabla_{\bX}\Psi$ by parts (justified by the standing $L^1$ integrability of the separated divergence and trace terms) gives
\begin{align*}
V\,\bar{\bSigma}^{\mathrm{th}}:\bE &= \int_{\mathcal{C}_N}\Psi\bigl(\partial_t\tilde{U}+(\bC:\bE)\cdot\nabla_{\bX}U\bigr)\dd\bX - k_B T\int_{\mathcal{C}_N}\Psi\,\nabla_{\bX}\cdot(\bC:\bE)\dd\bX \\
&\quad + k_B T\oint_{\partial\mathcal{C}_N}\Psi\,u_{\mathrm{sh},\partial}\dd S.
\end{align*}
In model~\textup{(b)} ($\partial\mathcal{C}_N=\emptyset$), bounding $|(\nabla_{\bX}\cdot\bC):\bE|\le|\nabla_{\bX}\cdot\bC|_F|\bE|$ and time-averaging with $\langle\mathrm{d}\mathcal{F}/\mathrm{d}t\rangle=0$ yields~\eqref{eq:thm1_soft_general}; for free-draining pair potentials, $\partial_t\tilde{U}=\frac{1}{2}\sum'_{i,j,\mathbf{m}}(\hat{\br}_{ij,\mathbf{m}}\cdot\bE\cdot\hat{\br}_{ij,\mathbf{m}})r_{ij,\mathbf{m}}u'(r_{ij,\mathbf{m}})$ gives the instantaneous stress-power bound $|V\,\bar{\bSigma}^{\mathrm{th}}(t):\bE|\le\|\bE\|_{\mathrm{op}}\langle\frac{1}{2}\sum'_{i,j,\mathbf{m}}|r_{ij,\mathbf{m}}u'(r_{ij,\mathbf{m}})|\rangle_{\Psi(t)}$, and time-averaging with $\langle\mathrm{d}\mathcal{F}/\mathrm{d}t\rangle=0$ proves~\eqref{eq:thm1_soft_virial} and~\eqref{eq:thm1_soft_pair} (summing over distinct unordered pairs $1\le i<j\le N$ so $\sum_{i\neq j}=2\sum_{i<j}=N z_{\mathrm{int}}$).

When $\langle\mathrm{d}\mathcal{U}/\mathrm{d}t\rangle=0$ for $\mathcal{U}[\Psi](t):=\int_{\mathbb{T}^{3N}}\tilde{\Psi}\tilde{U}\dd\bQ$ in model~\textup{(b)}, differentiating $\mathcal{U}$ and integrating $-\nabla_{\bX}\cdot\bJ_{\mathrm{rel}}$ by parts gives
\[
\frac{\mathrm{d}\mathcal{U}}{\mathrm{d}t} = \int_{Y(s)^N}\Psi\bigl(\partial_t\tilde{U}+(\bC:\bE)\cdot\nabla_{\bX}U\bigr)\dd\bX - \int_{Y(s)^N}\Psi\,\nabla_{\bX}\Phi^\top\bM\nabla_{\bX}U\dd\bX.
\]
Whenever $\nabla_{\bX}\cdot\bC\equiv\mathbf{0}$, substituting $\langle\partial_t\tilde{U}+(\bC:\bE)\cdot\nabla_{\bX}U\rangle_\Psi$ into~\eqref{eq:thm1_free_energy} before a second integration by parts yields $\mathcal{D}:=\langle\int\Psi\nabla_{\bX}\Phi^\top\bM\nabla_{\bX}\Phi\rangle=\langle\int\Psi\nabla_{\bX}\Phi^\top\bM\nabla_{\bX}U\rangle\le\mathcal{D}^{1/2}\langle\int\Psi\nabla_{\bX}U^\top\bM\nabla_{\bX}U\rangle^{1/2}$, proving $\Delta\mu_{\mathrm{therm}}(\Pe)\le\langle\nabla_{\bX}U^\top\bM\nabla_{\bX}U\rangle_\Psi/(2V|\bE|^2)$ already for $U\in C^1(Y(s)^N)$ uniformly in $s\in[0,1)$. If additionally $U\in C^2(Y(s)^N)$ and $\bM\in C^1(Y(s)^N)$ uniformly in $s\in[0,1)$, integrating $k_B T\nabla_{\bX}\Psi^\top\bM\nabla_{\bX}U$ by parts to $-k_B T\Psi\nabla_{\bX}\cdot(\bM\nabla_{\bX}U)$ and substituting into $V\bar{\bSigma}^{\mathrm{th}}:\bE$ yields~\eqref{eq:thm1_pe2_exact} identically (for arbitrary $\bC\in C^1$). In the free-draining dilute pair limit ($\bC=\mathbf{0}$, $\bM_{\mathrm{rel}}=2M_0\bI$ with $M_0=(6\pi\mu_0 a)^{-1}$), setting $\varphi:=\ln g+\tilde{u}$ gives $\int_{\mathbb{R}^3}g|\nabla\varphi|^2=\int_{\mathbb{R}^3}g\nabla\varphi\cdot\nabla\tilde{u}\le(\int_{\mathbb{R}^3}g|\nabla\varphi|^2)^{1/2}(\int_{\mathbb{R}^3}g|\nabla\tilde{u}|^2)^{1/2}$ by Cauchy--Schwarz, yielding the sharper first ceiling in~\eqref{eq:thm1_pe2_asymp} directly under $C^1$ regularity via $g\le\bar{g}_{\max}$, while for $C^2$ potentials~\eqref{eq:thm1_pe2_exact} becomes $\Delta\mu_{\mathrm{therm}}/(\mu_0\phi^2)=\frac{27}{16\pi|\hat{\bE}|^2\Pe^2}\int_{\mathbb{R}^3}g(\tilde{\br})\bigl(|\nabla\tilde{u}|^2-\Delta\tilde{u}\bigr)\dd\tilde{\br}$ (whose positive-part bound gives the weaker second inequality), and $\lim_{\tilde{r}\to\infty}\tilde{r}^2\tilde{u}'(\tilde{r})=0$ guarantees $\int_{\mathbb{R}^3}\Delta\tilde{u}\dd\tilde{\br}=0$ (ruling out $1/\tilde{r}$ tails) so dominated convergence yields the conditional high-$\Pe$ limit whenever $g\to 1$ a.e. Finally, when $\partial\mathcal{C}_N\neq\emptyset$, the boundary integral produces~\eqref{eq:thm1_hard_escape}, vanishing under model~\textup{(a)}'s hypothesis $u_{\mathrm{sh},\partial}|_{\partial\mathcal{C}_N}\equiv 0$ and permitting escape in model~\textup{(c)}.

\textbf{Step 5a (Periodic weak-form zero-shear principle~\eqref{eq:thm1_linear_var}).}
Differentiating $Z(s)$ via Reynolds transport (with time derivative $\dot{Z}(s):=\frac{\mathrm{d}}{\mathrm{d}t}Z(s(t))=\frac{\dot{\gamma}L_y}{L_x}Z'(s)$) gives $\dot{Z}(s)/Z(s)=-\langle\partial_t\tilde{U}\rangle_{\mathrm{eq},s}/(k_B T)-\oint_{\partial\mathcal{C}_N(s)}\Psi_{\mathrm{eq}}v_{\mathrm{aff},\partial}\dd S$, whence $\frac{\mathrm{d}}{\mathrm{d}t}\mathcal{F}_{\mathrm{eq}}(s)=-k_B T\,\dot{Z}(s)/Z(s)=V\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s):\bE$ identically (for disconnected components with $m_\alpha$ preserved across each cycle of $\mathcal{A}$, this becomes $-k_B T\sum_\alpha m_\alpha\dot{Z}_\alpha(s)/Z_\alpha(s)=V\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s):\bE$ with componentwise centering $\bar{\psi}_\alpha$, whose period integral over $s\in[0,1)$ likewise vanishes identically), and $-\partial_t\tilde{\Psi}_{\mathrm{eq}}|_{\bQ}=\Psi_{\mathrm{eq}}[(\partial_t\tilde{U}-\langle\partial_t\tilde{U}\rangle_{\mathrm{eq},s})/(k_B T)-\oint_{\partial\mathcal{C}_N(s)}\Psi_{\mathrm{eq}}v_{\mathrm{aff},\partial}\dd S]$ on connected $\mathcal{C}_N(s)$, or explicitly on each persistent disconnected component $\mathcal{C}_{N,\alpha}(s)$ (with conserved mass $m_\alpha$ and normalized component conditional expectation $\langle\partial_t\tilde{U}\rangle_{\mathrm{eq},\alpha}:=m_\alpha^{-1}\int_{\mathcal{C}_{N,\alpha}(s)}\Psi_{\mathrm{eq}}\partial_t\tilde{U}\dd\bX$),
\[
-\partial_t\tilde{\Psi}_{\mathrm{eq}}|_{\bQ} = \Psi_{\mathrm{eq}}\!\left[\frac{\partial_t\tilde{U}-\langle\partial_t\tilde{U}\rangle_{\mathrm{eq},\alpha}}{k_B T} - \frac{1}{m_\alpha}\oint_{\partial\mathcal{C}_{N,\alpha}(s)}\Psi_{\mathrm{eq}}v_{\mathrm{aff},\partial}\dd S\right].
\] Splitting $\partial_t\tilde{\Psi}|_{\bQ}=\partial_t\tilde{\Psi}_{\mathrm{eq}}|_{\bQ}+\partial_t(\tilde{\Psi}-\tilde{\Psi}_{\mathrm{eq}})|_{\bQ}$ in~\eqref{eq:thm1_smol}, testing against $\psi\in C^\infty_{\mathrm{per}}(\overline{\mathcal{C}_N(s)})$, integrating $-\nabla_{\bX}\cdot\bJ_{\mathrm{rel}}$ by parts using $\bJ_{\mathrm{rel}}\cdot\hat{\bn}_{\mathrm{out}}=-\Psi v_{\mathrm{aff},\partial}$ and $\Psi\bM\nabla_{\bX}\Phi=k_B T\Psi_{\mathrm{eq}}\bM\nabla_{\bX}r_{\dot{\gamma}}$, dividing by $V\dot{\gamma}$, taking $\dot{\gamma}\to 0$ via hypotheses~(a)--(c), and extending by density to $\mathcal{H}_{\bM}(s)$ yields $\frac{1}{V}\int_{\mathcal{C}_N(s)}k_B T\,\Psi_{\mathrm{eq}}\nabla(\dot{\gamma}\hat{\varphi})^\top\allowbreak\bM\nabla\psi\dd\bX = L_{\mathrm{sh}}^{(s)}(\psi)$ (with $L_{\mathrm{sh}}^{(s)}(1)\equiv 0$, avoiding non-additive minimum-image coordinates for $N\ge 3$). Subtracting $\frac{\mathrm{d}}{\mathrm{d}t}\mathcal{F}_{\mathrm{eq}}(s)=V\bar{\bSigma}_{\mathrm{eq}}^{\mathrm{th}}(s):\bE$ from~\eqref{eq:thm1_free_energy} and dividing by $2V|\bE|^2=V\dot{\gamma}^2$ shows via hypothesis~(d) that excess stress power and entropy production share the same limit $\Delta\mu_{\mathrm{therm}}^{(0)}(s)$. If $L_{\mathrm{sh}}^{(s)}\equiv 0$ (e.g.\ $U\equiv 0,\bC\equiv\mathbf{0}$ on $\mathbb{T}^{3N}$), then $\Delta\mu_{\mathrm{therm}}^{(0)}(s)=0$, every nonzero $\psi\in\mathcal{H}_{\bM}(s)\setminus\{0\}$ attains the primal supremum $0$, and $\bq=\mathbf{0}$ attains the dual infimum; otherwise ($L_{\mathrm{sh}}^{(s)}\not\equiv 0$, so $\dot{\gamma}\hat{\varphi}\neq 0$), Cauchy--Schwarz in the $\Psi_{\mathrm{eq}}\bM$ inner product gives the primal bound (attained at $\psi=\dot{\gamma}\hat{\varphi}$) and dual bound (attained at $\bq=k_B T\bM\nabla(\dot{\gamma}\hat{\varphi})$), with period average $\Delta\mu_{\mathrm{therm}}(0)=\int_0^1\Delta\mu_{\mathrm{therm}}^{(0)}(s)\dd s$. In the dilute exterior free-draining hard-sphere pair model, the exterior scalar harmonic potential $\varphi_1(\br)=-\frac{(2a)^5}{6M_0 k_B T}(\hat{\br}\cdot\bE\cdot\hat{\br})/r^3$ attains the primal supremum while $\bq=k_B T\bM_{\mathrm{rel}}\nabla\varphi_1$ attains the dual infimum, yielding $\Delta\mu_{\mathrm{therm}}^{\mathrm{pair}}(0)=\frac{12}{5}\mu_0\phi^2$.

\textbf{Step 5b (Unconditional non-vacuity of hypotheses~(a)--(d) for smooth uniformly elliptic model~\textup{(b)}).}
For $U,\bM,\bC\in C^\infty(\mathcal{M})$ on the compact Lees--Edwards quotient manifold $\mathcal{M}=(\mathbb{T}^{3N}\times[0,1])/\!\sim$ with $\bM\succeq m_0\bI$ and $\partial\mathcal{C}_N=\emptyset$, set $\epsilon:=\dot{\gamma}>0$, $\alpha_0:=L_y/L_x$, and $\hat{\bE}_0:=\bE/\dot{\gamma}$. The functional $L_{\mathrm{sh}}^{(s)}$ is continuous on $\mathcal{H}_{\bM}(s)$ by $\bM\succeq m_0\bI$ and the weighted Poincar\'e inequality. (1)~\emph{Existence and positivity:} For every $\epsilon>0$, the uniformly parabolic Fokker--Planck flow over one period $s\in[0,1]$ composed with $\mathcal{A}^{-1}$ defines a compact, strictly positive, mass-preserving Poincar\'e--Floquet operator $S_\epsilon f:=(U_\epsilon f)\circ\mathcal{A}^{-1}$ on $C^0(\mathbb{T}^{3N})$; by Krein--Rutman/Doeblin, $S_\epsilon$ has a unique strictly positive unit-mass fixed point extending to a $C^\infty(\mathcal{M})$ periodic solution $\tilde{\Psi}_\epsilon>0$. (2)~\emph{Slicewise corrector and remainder:} Let $\hat{\varphi}\in C^\infty(\mathcal{M})$ be the unique slicewise zero-$\Psi_{\mathrm{eq}}$-mean elliptic solution of $k_B T\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\bM\nabla_{\bX}\hat{\varphi})=\alpha_0\partial_s\tilde{\Psi}_{\mathrm{eq}}+\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\bC:\hat{\bE}_0)$, and expand $r_\epsilon:=\tilde{\Psi}_\epsilon/\tilde{\Psi}_{\mathrm{eq}}=1+\epsilon\hat{\varphi}+\epsilon^2\rho_\epsilon$, where $\int_{\mathbb{T}^{3N}}\tilde{\Psi}_{\mathrm{eq}}\rho_\epsilon\dd\bQ=0$ for every $s\in[0,1]$. (3)~\emph{Exact spatial commutator and base energy estimate:} The globally well-defined physical derivatives $\nabla_{\bX_i}=\bF(s)^{-\top}\nabla_{\bQ_i}$ (invariant across $\mathcal{A}$ since $\bF(1)^{-1}D\mathcal{A}=\bI$) satisfy the \emph{purely spatial} commutator $[\partial_s,\nabla_{\bX_i}]=-\frac{L_x}{L_y}(\hat{\be}_y\otimes\hat{\be}_x)\nabla_{\bX_i}$ (introducing no $\partial_s$ derivatives). Testing the periodic remainder PDE $\epsilon\alpha_0\partial_s(\tilde{\Psi}_{\mathrm{eq}}\rho_\epsilon)+\epsilon\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\rho_\epsilon\bC:\hat{\bE}_0)-k_B T\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\bM\nabla_{\bX}\rho_\epsilon)=g\in C^\infty(\mathcal{M})$ against $\rho_\epsilon$ over $\mathcal{M}$ integrates both $O(\epsilon)$ terms by parts to $O(\epsilon)\|\rho_\epsilon\|_{L^2(\mathcal{M})}^2$, absorbed by half the weighted elliptic coercivity (via weighted Poincar\'e) for $\epsilon\in(0,\epsilon_0)$, giving $\|\rho_\epsilon\|_{L^2_s H^1_{\bX}}\le C_{0,1}$; here $g=-\alpha_0\partial_s(\tilde{\Psi}_{\mathrm{eq}}\hat{\varphi})-\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\hat{\varphi}\,\bC:\hat{\bE}_0)$. (4)~\emph{All-order uniform spatial induction:} Differentiating the PDE by $\partial_{\bX}^\gamma$ ($|\gamma|=k$) generates purely spatial commutators of order $\le k$ and Leibniz cross-terms $\sum_{1\le|\beta|\le k}\binom{\gamma}{\beta}(\partial_{\bX}^\beta\tilde{\Psi}_{\mathrm{eq}})\,\partial_{\bX}^{\gamma-\beta}(\epsilon\alpha_0\partial_s\rho_\epsilon)$. Substituting $\epsilon\alpha_0\partial_s\rho_\epsilon=\tilde{\Psi}_{\mathrm{eq}}^{-1}[k_B T\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\bM\nabla_{\bX}\rho_\epsilon)-\epsilon\nabla_{\bX}\cdot(\tilde{\Psi}_{\mathrm{eq}}\rho_\epsilon\bC:\hat{\bE}_0)-\epsilon\alpha_0(\partial_s\tilde{\Psi}_{\mathrm{eq}})\rho_\epsilon+g]$ directly from the PDE into \emph{all} $|\beta|\ge 1$ cross-terms (including $|\beta|=1$) expresses them purely in terms of spatial derivatives of order $\le k+1$ (specifically, for $|\beta|=1$ a leading $O(1)$ divergence $\nabla_{\bX}\cdot(\text{smooth}\cdot\nabla_{\bX}^k\rho_\epsilon)$ plus order $\le k$, and for $|\beta|\ge 2$ order $\le k$). Testing against $\partial_{\bX}^\gamma\rho_\epsilon$ over $\mathcal{M}$ and integrating the $|\beta|=1$ leading divergence (and elliptic commutator terms) by parts once bounds every RHS term by $\frac{c_0}{4}\|\nabla_{\bX}\partial_{\bX}^\gamma\rho_\epsilon\|_{L^2(\mathcal{M})}^2 + C_k(\|\rho_\epsilon\|_{L^2_s H^k_{\bX}(\mathcal{M})}^2 + \|g\|_{L^2_s H^k_{\bX}(\mathcal{M})}^2)$ via Young's inequality, where $c_0$ is the coercivity constant (absorbed into elliptic coercivity rather than smallness of $\epsilon$), closing the uniform induction $\|\rho_\epsilon\|_{L^2_s H^k_{\bX}}\le C_{0,k}$ for all $k\ge 1$. (5)~\emph{Phase induction and hypotheses~(a)--(d):} Inducting sequentially on $j\ge 1$ with $v_j:=\partial_s^j\rho_\epsilon$, applying $\partial_s^j$ to the remainder PDE produces $\mathcal{L}_\epsilon v_j=\partial_s^j g+O(\epsilon)\sum_{l=0}^j(\text{smooth}\cdot\partial_s^l\rho_\epsilon)+R_j[\rho_\epsilon,\dots,\partial_s^{j-1}\rho_\epsilon]$, where $R_j$ (via $[\partial_s,\nabla_{\bX_i}]$) involves only spatial derivatives of order $\le 2$ of lower phase orders $l\le j-1$ already uniformly bounded in $L^2_s H^k_{\bX}$ for all $k\ge 0$; combining the inhomogeneous differentiated weighted Poincar\'e bound from $\int\tilde{\Psi}_{\mathrm{eq}}v_j\dd\bQ=-\sum_{l<j}\binom{j}{l}\int(\partial_s^{j-l}\tilde{\Psi}_{\mathrm{eq}})\partial_s^l\rho_\epsilon\dd\bQ$ with the base energy estimate (allowing the smallness threshold $\epsilon_0=\epsilon_0(m)>0$ to depend on the fixed finite Sobolev derivative order $m$ chosen below, for $\epsilon\in(0,\epsilon_0(m)]$) and repeating step~(4)'s spatial induction on $v_j$ closes $\|\partial_s^j\rho_\epsilon\|_{L^2_s H^k_{\bX}}\le C_{j,k}$ uniformly for all $j+k\le m$. Fixing a finite $m>\frac{3N+1}{2}+1$, Sobolev embedding $H^m(\mathcal{M})\hookrightarrow C^1(\mathcal{M})$ gives uniform $\|\rho_\epsilon\|_{C^1(\mathcal{M})}\le C$ on $(0,\epsilon_0(m)]$ (and $r_\epsilon\ge\frac{1}{2}$ if $\epsilon_0(m)$ is small enough), verifying hypotheses~\textup{(a)--(d)} (with $\epsilon^{-2}\frac{\mathrm{d}}{\mathrm{d}t}(\mathcal{F}[\Psi_\epsilon]-\mathcal{F}_{\mathrm{eq}})=O(\epsilon)$ via $\int\tilde{\Psi}_{\mathrm{eq}}(r_\epsilon-1)\dd\bQ=0$) and uniform integrability in $s\in[0,1)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:2}: Non-Asymptotic Force-Chain Graph-Dual Lubrication \& Slip Floor}
\label{sec:proof2}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
Well-posedness of the periodic 3D Stokes--Navier-slip problem in $H^1_{\mathrm{per}}(\Omega_f)$ follows from Korn's inequality~\cite{Galdi2011,AmroucheRejaiba2015}.

\textbf{Step 1 (Complementary dual principle with exact Navier-slip factor).}
Following the complementary dual variational framework for periodic multiphase and imperfect-interface media (cf.\ Lipton \& Vernescu~\cite{LiptonVernescu1994,LiptonVernescu1995}), let $\bsigma\in H(\mathrm{div};\Omega_f;\mathbb{R}^{3\times 3}_{\sym})$ be $Y$-periodic, divergence-free in $\Omega_f$, and force- and torque-free on every $B_i$, with $(\bsigma\bn_i)_{\tanpart}\in L^2(\partial B_i)$ whenever $b_i>0$, $\btau=\bsigma^{\dev}$, and $\bw_i:=\bu-\bV_i-\bomega_i\times\br_i$ on $\partial B_i$. Completing the square pointwise in $\Omega_f$ and on each $\partial B_i$ with $b_i>0$ yields
\begin{equation}
\begin{aligned}
2V\mu_{\mathrm{eff}}|\bE|^2 &\ge 2\!\left[\int_{\Omega_f}\bsigma:\be(\bu)\dd x + \sum_{i=1}^N\int_{\partial B_i}(\bsigma\bn_i)\cdot\bw_i\dd S\right] \\
&\quad - \int_{\Omega_f}\frac{|\btau|^2}{2\mu_0}\dd x - \sum_{i:\,b_i>0}\frac{b_i}{\mu_0}\int_{\partial B_i}|(\bsigma\bn_i)_{\tanpart}|^2\dd S.
\end{aligned}
\label{eq:pf2_dual}
\end{equation}
The exact Legendre prefactor $\frac{b_i}{\mu_0}$ (not $\frac{b_i}{2\mu_0}$) is essential to recover Hocking's $H+6b$ factor below.

\textbf{Step 2 (Verification of~\eqref{eq:thm2_tensor}: equilibrium, lateral traction, force, and zero torque).}
Because $P\in C^2([0,R_e])$ satisfies $P'(0)=0$ and $z_m\in C^1([0,R_e])$ satisfies $z_m'(0)=0$, $\Delta_r P(0)=2P''(0)$ is bounded and $\bsigma^{(e)}\in L^2(G_e(R_e))$. Direct differentiation in local cylindrical coordinates $(r,\theta,z)$ with $\zeta=z-z_m(r)$ yields
\[
(\nabla\cdot\bsigma^{(e)})_r = -P'(r)+P'(r)\equiv 0, \qquad
(\nabla\cdot\bsigma^{(e)})_z = (\zeta\Delta_r P - z_m'P') + (-\zeta\Delta_r P + z_m'P')\equiv 0.
\]
At $r=R_e$, $P(R_e)=P'(R_e)=0$ forces $\bsigma^{(e)}\hat{\be}_r\equiv\mathbf{0}$, so zero extension outside $G_e(R_e)$ preserves weak $H(\mathrm{div})$ equilibrium. Applying the divergence theorem to $G_e^+:=G_e(R_e)\cap\{\zeta>0\}$---on whose curved lower boundary $\zeta=z-z_m(r)=0$ the outward normal is $-\bn_m$ with $\bn_m=(-z_m'(r)\hat{\be}_r+\hat{\be}_z)/\sqrt{1+(z_m'(r))^2}$ and $\dd S_m=\sqrt{1+(z_m'(r))^2}\,r\dd r\dd\theta$, so isotropy of $\bsigma^{(e)}|_{\zeta=0}=-P(r)\bI$ cancels $\sqrt{1+(z_m')^2}$ identically in the axial component while the radial component $-z_m'(r)\hat{\be}_r$ integrates to $\mathbf{0}$ by $\theta$-axisymmetry---gives $\int_{\partial(B_j+\bL_e)\cap\partial G_e}\bsigma^{(e)}\bn_j\dd S=+F_e\hat{\be}_e$ and $\int_{\partial B_i\cap\partial G_e}\bsigma^{(e)}\bn_i\dd S=-F_e\hat{\be}_e$. By swirl-free axisymmetry, every traction lies in the meridional plane, so $(\bx-\bx_c)\times(\bsigma^{(e)}\bn)\propto\hat{\be}_\theta$ integrates to $\mathbf{0}$ over $\theta\in[0,2\pi)$ about both $\bx_i$ and $\bx_j+\bL_e$ even when $a_i\neq a_j$.

\textbf{Step 3 (Global force-chain assembly via lifted lenses and proof of~\eqref{eq:thm2_network}).}
For any $\bfvec\in\ker(\bB)$, set $\bsigma:=\sum_{e\in\mathcal{E}}f_e\bsigma^{(e)}$ with unit-force ($F_e=1$) lens tensors. By \textbf{(H-disj)}, the supports are pairwise disjoint, so $\bsigma\in H(\mathrm{div};\Omega_f)$ is globally force- and torque-free with compliance $\bfvec^\top\bR_{\mathrm{lb}}^{-1}\bfvec$. Integrating $\int_{G_e}\bsigma^{(e)}:\be(\bu)\dd x$ separately on each lifted lens $G_e$ connecting $B_i$ to $B_j+\bL_e$ and writing $\bV_k=\bE\bx_k+\tilde{\bV}_k$ yields
\begin{align*}
\int_{\Omega_f}\bsigma:\be(\bu)\dd x + \sum_{i=1}^N\int_{\partial B_i}(\bsigma\bn_i)\cdot\bw_i\dd S
&= -\sum_{e=(i,j,\bL_e)} f_e\,\hat{\be}_e\cdot(\bV_j+\bE\bL_e-\bV_i) \\
&= -\tilde{\bV}^\top(\bB\bfvec)-\bfvec^\top\bd(\bE) = -\bfvec^\top\bd(\bE)
\end{align*}
whenever $\bB\bfvec=\mathbf{0}$. Replacing $\bfvec\mapsto -\bfvec\in\ker(\bB)$, substituting into~\eqref{eq:pf2_dual}, and maximizing over $\ker(\bB)$ via Moore--Penrose projection~\cite{GolubVanLoan2013} proves~\eqref{eq:thm2_network}.

\textbf{Step 3b (Rigorous periodic admissible counterexample to $(1-\phi)^{-1}$ at positive finite slip).}
Set $a=1$, $\mu_0=1$, $\bE=E_{xy}(\hat{\be}_x\otimes\hat{\be}_y+\hat{\be}_y\otimes\hat{\be}_x)$, $d\ge 5$, $\mathbf{c}_{1,2}=\mp\frac{d}{2}\hat{\be}_y$ inside $Y=[-2d^2,2d^2]^3$ ($V=64d^6$, $V_p=\frac{8\pi}{3}$, $\phi=\frac{\pi}{24}d^{-6}\ll d^{-3}$), $b_1=b_2=d^5$, $\bA:=\bE/(1+d^{-3})$, and $\bw_{\bA}(\br):=-\br(\br^\top\bA\br)/|\br|^5$ (isolated shear-free Stokes field with $\bsigma(\bA\br+\bw_{\bA})\bn=8(\bn^\top\bA\bn)\bn$ on $|\br|=1$).
\emph{(1)~Vector potential and periodic cutoff:} $\boldsymbol{\Psi}_{\bA}(\br):=\frac{\br\times(\bA\br)}{3|\br|^3}$ obeys $\nabla\times\boldsymbol{\Psi}_{\bA}\equiv\bw_{\bA}$ identically for every traceless symmetric $\bA$. Choosing radial $\chi\in C^\infty_c(B_{3/2})$ with $\chi\equiv 1$ on $B_1$ and $\chi_k(\bx):=\chi((\bx-\mathbf{c}_k)/d^2)$, $\tilde{\bw}_k:=\nabla\times(\chi_k\boldsymbol{\Psi}_{\bA}(\bx-\mathbf{c}_k))$ is identically solenoidal, vanishes near $\partial Y$ (strictly $Y$-periodic), equals $\bw_{\bA}(\bx-\mathbf{c}_k)$ on $\partial B_1\cup\partial B_2$, and satisfies $\|\nabla(\tilde{\bw}_k-\bw_{\bA}(\cdot-\mathbf{c}_k))\|_{L^2(Y\setminus B_k)}=O(d^{-3})$ (cutoff energy $O(d^{-6})$).
\emph{(2)~Rigid motions and purely normal local lifting:} With $\bV_k:=\bE\mathbf{c}_k$ and $\bomega_k:=-(A_{xy}/d^3)\hat{\be}_z$, since $\bw_{\bA}(\mp d\hat{\be}_y)=\mathbf{0}$ and $\nabla\bw_{\bA}(\mp d\hat{\be}_y)\bn=-(\bA/d^3)\bn+\bomega_k\times\bn$, the choice $\bA=\bE/(1+d^{-3})$ cancels both $O(1)$ and $O(d^{-3})$ normal traces on $\partial B_k$, leaving $g_1(\bn):=(\bw_{\bA}(\bn-d\hat{\be}_y)+(\bA/d^3)\bn)\cdot\bn=2A_{xy}n_x(1-4n_y^2)d^{-4}+O(d^{-5})$ with $\|g_1\|_{H^{1/2}(\partial B_1)}=O(d^{-4})$ and identically zero flux $\int_{\partial B_1}g_1\dd S=\int_{B_1}\nabla\cdot(\bw_{\bA}(\bx-\mathbf{c}_2)+\frac{\bA}{d^3}(\bx-\mathbf{c}_1))\dd x=0$ (symmetrically $g_2$ on $\partial B_2$). By solenoidal Stokes/Bogovskii boundary lifting~\cite{Galdi2011} on the fixed disjoint annulus $A_1:=B_2(\mathbf{c}_1)\setminus\overline{B_1(\mathbf{c}_1)}$, there exists a divergence-free $\bv_1\in H^1(A_1)$ (zero outside $A_1$) with $\bv_1|_{\partial B_2(\mathbf{c}_1)}=\mathbf{0}$, $\bv_1|_{\partial B_1}=-g_1(\bn)\bn$ (purely normal, contributing zero tangential slip), and $\|\nabla\bv_1\|_{L^2(A_1)}=O(d^{-4})$. Because central inversion $\bx\mapsto-\bx$ maps $\mathbf{c}_1\mapsto\mathbf{c}_2$ and flips both $\bw_{\bA}$ and the outward normal $\bn$, the residual on $\partial B_2$ obeys $g_2(\bn)=g_1(-\bn)$ identically; setting the opposite local lift $\bv_2(\bx):=-\bv_1(-\bx)$ on $A_2=-A_1$ preserves $\nabla\cdot\bv_2=0$, satisfies $\bv_2(\mathbf{c}_2+\bn)=-\bv_1(\mathbf{c}_1-\bn)=-g_2(\bn)\bn$, and explicitly enforces global oddness $\tilde{\bu}_{\mathrm{trial}}(-\bx)=-\tilde{\bu}_{\mathrm{trial}}(\bx)$ (hence automatically zero-mean) for $\bu_{\mathrm{trial}}:=\bE\bx+\tilde{\bw}_1+\tilde{\bw}_2+\bv_1+\bv_2$, which is affine-periodic (with $Y$-periodic velocity fluctuation), solenoidal, and impermeable on both spheres.
\emph{(3)~Exact energy expansion:} Normalizing the primal Navier-slip dissipation by $2|\bE|^2 V_p$ with $t:=(1+d^{-3})^{-1}$: excluded volume gives $-1$; $\int_{\Omega_f}4\bE:\be(\tilde{\bw}_1+\tilde{\bw}_2)\dd x$ integrates by parts solely onto $\partial B_1\cup\partial B_2$, giving $+\frac{4}{5}t+\frac{2}{d^3}t+O(d^{-4})$; self-energies give $+\frac{6}{5}t^2+O(d^{-6})$; the pair cross-term $\int_{\Omega_f}4\be(\tilde{\bw}_1):\be(\tilde{\bw}_2)\dd x$ gives $+\frac{1}{5d^3}t^2+O(d^{-4})$; all $\bv_k$ cross-terms are $O(d^{-4})$ and squared terms $O(d^{-8})$; and the surface slip penalty is $O(b^{-1})=O(d^{-5})$ since $\bv_k|_{\partial B_k}$ is purely normal. Summing gives $\mu_{\mathrm{eff}}/\mu_0\le 1+\phi[-1+\frac{4}{5}t+\frac{6}{5}t^2+\frac{2}{d^3}t+\frac{1}{5d^3}t^2+O(d^{-4})]=1+\phi[1-d^{-3}+O(d^{-4})]<1+\phi<(1-\phi)^{-1}$ for all sufficiently large $d$ (using $b/a=(d/a)^5\to\infty$ along the dilute sequence, thus refuting universal validity of $(1-\phi)^{-1}$ across arbitrary finite slip lengths without establishing failure at fixed $b/a>0$).

\textbf{Step 4a (Exact deviatoric energy, uniform rim margin, and equal-slip asymptotics~\eqref{eq:thm2_reynolds}--\eqref{eq:thm2_hocking}).}
For the canonical mid-surface $z_m=z_{m,e}$, integrating $|\btau^{(e)}|^2 = 2\zeta^2(P')^2 + \frac{1}{6}(\zeta^2\Delta_r P - 2\zeta z_{m,e}'P')^2$ over $\zeta\in[-H_e/2,H_e/2]$ eliminates the odd $\zeta^3$ cross-term identically for all $a_i,a_j>0$:
\[
\int_{-H_e/2}^{H_e/2}|\btau^{(e)}|^2\dd\zeta = \frac{1}{6}H_e(r)^3\!\left(1+\frac{1}{3}(z_{m,e}'(r))^2\right)(P'(r))^2 + \frac{1}{480}H_e(r)^5(\Delta_r P(r))^2.
\]
On each spherical cap ($\sin\theta_k=r/a_k$), $-P(r)$ cancels from $t_{\tanpart,k}^{(e)} = (\sigma_{rr}^{(e)}-\sigma_{zz}^{(e)})\sin\theta_k\cos\theta_k - \frac{1}{2}H_e P'\cos(2\theta_k)$, which equals $-\frac{1}{2}H_e(r)P'(r)(1+O(h_e/a_{\mathrm{hm},e}))$ in the inner zone $r=O(\sqrt{a_{\mathrm{hm},e}h_e})$. Under the uniform rim margin $R_e\le(1-\varepsilon)\min(a_i,a_j)$ and uniform cutoff derivative bounds $|\chi'|,|\chi''|\le C$, $\sqrt{a_k^2-r^2}\ge\sqrt{\varepsilon(2-\varepsilon)}a_k$ stays bounded away from zero across $[0,R_e]$. In the fixed-$\xi_e=6\bar{b}_e/h_e\in[0,\infty)$ regime ($R_e/\sqrt{a_{\mathrm{hm},e}h_e}\to\infty$), splitting $[0,R_e]$ at $r_*:=\sqrt{R_e\sqrt{a_{\mathrm{hm},e}h_e}}$ ($\sqrt{a_{\mathrm{hm},e}h_e}\ll r_*\ll R_e$) controls both inner higher-order terms and outer cutoff tails uniformly as $o(1)$ (for example, the no-slip profile has $P_e'=-2(H_e^{-1}-H_e(R_e)^{-1})H_e'/H_e^2$ with $H_e'=\frac{2r}{a_{\mathrm{hm},e}}(1+O(r^2/a_{\mathrm{hm},e}^2))$; with $x=r/\sqrt{a_{\mathrm{hm},e}h_e}$ the leading integrals converge by dominated convergence with the majorant $Cx^3/(1+x^2)^3$, and since $|\Delta_rP_e|\le C/(a_{\mathrm{hm},e}H_e^3)$, the term $\int H_e^5(\Delta_rP_e)^2r\dd r=O(a_{\mathrm{hm},e}^{-1}\ln(a_{\mathrm{hm},e}/h_e))$ is smaller than the leading term, which is of order $h_e^{-1}$), giving $C_e[P] = \frac{1}{12\mu_0}\int_0^{R_e}2\pi r\,H_e(r)^2(H_e(r)+6\bar{b}_e)(P'(r))^2\dd r\cdot(1+o(1))$. In the fixed-$\bar{b}_e>0$ regime on a fixed regular lens $R_e\asymp a_{\mathrm{hm},e}$, retaining the entire interval $[0,R_e]$ with $I_{\mathrm{lead}}(h_e):=\int_0^{R_e}\frac{r^3\dd r}{H_e(r)^2(H_e(r)+6\bar{b}_e)}=\frac{a_{\mathrm{hm},e}^2}{12\bar{b}_e}\ln(6\bar{b}_e/h_e)+O(1)$, the cutoff bounds $|1-\chi(r/R_e)|\le C_1(r/R_e)^2$ and $H_e(r)\ge r^2/a_{\mathrm{hm},e}$ keep all cutoff, curvature, and cap-angle remainders uniformly $O(1)$ across $[0,R_e]$, establishing $R_{\mathrm{lb},e}=6\pi\mu_0 I_{\mathrm{lead}}(h_e)[1+O(1/\ln(6\bar{b}_e/h_e))]$. Using $F_e=-\int_0^{R_e}\pi r^2 P'(r)\dd r$ and $u=H_e(r)=h_e+r^2/a_{\mathrm{hm},e}+O(r^4/a_{\mathrm{hm},e}^3)$ proves~\eqref{eq:thm2_reynolds}--\eqref{eq:thm2_hocking} and the fixed-$\bar{b}_e$ floor asymptote.

\textbf{Step 4b (Unequal-slip shifted surface $z_{\mathrm{eff},e}$ and uniform integrability).}
For unequal slip $b_i\neq b_j$, shifting to $z_{\mathrm{eff},e}=z_{m,e}+\frac{H_e}{2}\frac{b_j-b_i}{H_e+b_i+b_j}$ sets asymmetric cap limits $\zeta_i=-\frac{H_e(H_e+2b_j)}{2(H_e+b_i+b_j)}$ and $\zeta_j=+\frac{H_e(H_e+2b_i)}{2(H_e+b_i+b_j)}$ ($|\zeta_k|\le H_e$), minimizes the leading channel bulk-plus-slip quadratic form pointwise in $r$ to Vinogradova's~\cite{Vinogradova1995} locally planar drainage permeability $K(H_e)=\frac{H_e^2}{12}\frac{H_e^2+4H_e(b_i+b_j)+12b_i b_j}{H_e+b_i+b_j}$ ($\frac{1}{12}H_e^3\le K(H_e)$, $2\le H_e K'(H_e)/K(H_e)\le 3$), and obeys $|z_{\mathrm{eff},e}'(r)|\le H_e'(r)=O(r/a_{\mathrm{hm},e})$ uniformly for all $b_i,b_j\ge 0$. Under the uniform rim margin with $P'_e(r)=-r\chi(r/R_e)/K(H_e)$ ($|\Delta_r P_e|\le C(\varepsilon)/K(H_e)$), the asymmetric bulk remainder, with $q^{(e)}:=-\frac{\zeta^2}{2}\Delta_rP_e+\zeta z_{\mathrm{eff},e}'P'_e$, $\frac{2}{3}\int_{\zeta_i}^{\zeta_j}(q^{(e)})^2\dd\zeta\le\frac{1}{3}H_e^5(\Delta_r P_e)^2+\frac{4}{3}H_e^3(z_{\mathrm{eff},e}')^2(P'_e)^2$ stays $o(a_{\mathrm{hm},e}^2/h_e)$ when $b_i=0,b_j/h_e\to\infty$ and $O(1)$ when both $b_i,b_j>0$ are fixed. Moreover, the sharper exact ratio $\frac{b_j\zeta_j^2}{K(H)}|_{b_i=0}=\frac{3b_j H}{(H+b_j)(H+4b_j)}\le\min(\frac{1}{3},\frac{3H}{4b_j})$ (and $\frac{b_i\zeta_i^2}{K(H)}\le 1$ generally) controls the scaled curved-cap remainders across $[0,R_e]$ after radial area integration against $2\pi r\dd r$ (noting that pointwise integrands at $r=0$ can grow as $O(1/h_e)$ while the $2\pi r\dd r$ integral is $O(a_{\mathrm{hm},e}\ln(a_{\mathrm{hm},e}/h_e))=o(a_{\mathrm{hm},e}^2/h_e)$): together with $q^{(e)}(r,\zeta_k)=\zeta_k(-\frac{1}{2}\zeta_k\Delta_r P_e+z_{\mathrm{eff},e}'P'_e)$, every curved-cap slip correction $q^{(e)}(r,\zeta_k)\sin\theta_k\cos\theta_k$ and its cross-term against $\zeta_k P'_e\cos(2\theta_k)$ carry an extra $O(H_e/a_{\mathrm{hm},e})$ factor relative to the leading integrand $r^2/K(H_e)$ (equivalently $r^3/K(H_e)\dd r$ after multiplying by the cylindrical radial area measure $2\pi r\dd r$) and integrate against $2\pi r\dd r$ uniformly to $O(1)$ (fixed $b_i,b_j>0$) or $o(a_{\mathrm{hm},e}^2/h_e)$ ($b_i=0,b_j/h_e\to\infty$), rigorously justifying convergence of $R_{\mathrm{lb},e}$ to the locally planar unequal-slip drainage asymptote~\cite{Vinogradova1995}.

\textbf{Step 4c (Combined fixed-$b>0$ hoop-plus-complementary additive floor and two-step limit order).}
In the frame of $B_i$ with $B_j+\bL_e$ approaching at speed $U>0$ on a fixed regular lens $R_e\asymp a_{\mathrm{hm},e}$, decompose the cylindrical strain-plus-slip dissipation as $\mathcal{D}=\mathcal{D}_{\mathrm{diag}}+\mathcal{D}_{\mathrm{off}}+\mathcal{D}_{\mathrm{slip}}$ ($\mathcal{D}_{\mathrm{diag}}:=\int_{G_e}2\mu_0(e_{rr}^2+e_{\theta\theta}^2+e_{zz}^2)\dd x$). Integrating $\nabla\cdot\bu=0$ on $\{\rho<r\}\subset G_e(R_e)$ using impermeability yields $\int_0^{2\pi}\int_{-z_i(r)}^{z_j(r)}e_{\theta\theta}\dd z\dd\theta=\pi U$, whence trace-freeness ($|\be(\bu)_{\mathrm{diag}}|^2\ge\frac{3}{2}e_{\theta\theta}^2$) and Cauchy--Schwarz yield the $b$-independent hoop-strain floor $\mathcal{D}_{\mathrm{diag}}\ge\frac{3\pi\mu_0 U^2}{2}\int_0^{R_e}\frac{r\dd r}{H_e(r)}=\frac{3\pi\mu_0 a_{\mathrm{hm},e}}{4}[\ln(a_{\mathrm{hm},e}/h_e)+O(1)]U^2$ valid for all $\bar{b}_e\in[0,\infty]$ (including $\bar{b}_e=\infty$). For fixed finite equal slip $\bar{b}_e>0$ and unit speed $U=1$, fix $\eta\in(0,1)$ and split $\mathcal{D}=\eta\mathcal{D}_{\mathrm{diag}}+[(1-\eta)\mathcal{D}_{\mathrm{diag}}+\mathcal{D}_{\mathrm{off}}+\mathcal{D}_{\mathrm{slip}}]$. Applying~\eqref{eq:pf2_dual} to the second bracket multiplies only the diagonal bulk compliance $\frac{1}{2\mu_0}\int_{G_e}\frac{2}{3}(q^{(e)})^2\dd x$ by $(1-\eta)^{-1}$, which stays uniformly $O_\eta(1)$ as $h_e\downarrow 0$ for the fixed-$\bar{b}_e$ trial profile $P'_{e,b}(r)=-r\chi(r/R_e)/[H_e^2(H_e+6\bar{b}_e)]$, leaving the leading logarithmic compliance intact: $(1-\eta)\mathcal{D}_{\mathrm{diag}}+\mathcal{D}_{\mathrm{off}}+\mathcal{D}_{\mathrm{slip}}\ge\frac{\pi\mu_0 a_{\mathrm{hm},e}^2}{2\bar{b}_e}\ln(a_{\mathrm{hm},e}/h_e)+O_\eta(1)$. Adding $\eta\mathcal{D}_{\mathrm{diag}}$, dividing by $\ln(a_{\mathrm{hm},e}/h_e)$, \emph{taking $\liminf_{h_e\downarrow 0}$ first at fixed $\eta\in(0,1)$}, and \emph{then sending $\eta\uparrow 1$} establishes $\liminf_{h_e\downarrow 0}R_{\mathrm{exact},e}/\ln(a_{\mathrm{hm},e}/h_e)\ge\frac{\pi\mu_0 a_{\mathrm{hm},e}^2}{2\bar{b}_e}+\frac{3\pi\mu_0 a_{\mathrm{hm},e}}{4}$ and hence $\limsup_{h_e\downarrow 0}R_{\mathrm{lb},e}/R_{\mathrm{exact},e}\le\bigl(1+\frac{3\bar{b}_e}{2a_{\mathrm{hm},e}}\bigr)^{-1}<1$ for the stated equal-slip trial family at every fixed finite $\bar{b}_e>0$ (whereas at $\bar{b}_e=\infty$ the finite-compliance complementary bound ceases to apply while the hoop-strain floor survives independently).

\textbf{Step 5 (Exact range criterion, one-sided Maxwell count, kinked-chain vanishing, and sub-percolating rigid-cluster escape).}
Since $\bR_{\mathrm{lb}}\succ\mathbf{0}$,~\eqref{eq:thm2_network} is strictly positive iff $\bd(\bE)\not\perp\ker(\bB)$, i.e.\ $\bd(\bE)\notin\mathrm{range}(\bB^\top)$. For any non-empty vertex subset $S\subseteq\mathcal{V}$ with induced edge set $\mathcal{E}(S)$, $\sum_{i\in S}(\bB_S\bfvec_S)_i=\mathbf{0}$ implies $\mathrm{rank}(\bB_S)\le 3|S|-3$ and $\dim\ker(\bB)\ge\dim\ker(\bB_S)\ge|\mathcal{E}(S)|-(3|S|-3)$ (one-sided sufficiency; no generic converse holds on periodic multigraphs even at the subnetwork level, as shown by a generic $3$-vertex, $6$-edge periodic winding triangle taking unshifted $\br_k$ with $f_{k,0}=-|\br_k|$ and shifted $\br_k+\hat{\be}_x$ with $f_{k,1}=|\br_k+\hat{\be}_x|$ around $1\to 2\to 3\to 1$: every subset satisfies $|\mathcal{E}(S)|\le 3|S|-3$, yet $\mathrm{rank}(\bB)=5$, $\dim\ker(\bB)=1$, $\bB\bfvec=\mathbf{0}$, and $\bfvec^\top\bd(\bE)=3E_{xx}=3>0$ for $\bE=\mathrm{diag}(1,-\frac{1}{2},-\frac{1}{2})$, while for the global count inserting $M$ unconnected void rattlers or acyclic dangling branches leaves $\ker(\bB)$ and~\eqref{eq:thm2_network} identically invariant). On a periodic two-sphere chain winding along $\hat{\be}_x$ ($\bx_1=\mathbf{0}$, $\bx_2=(L_x/2,\epsilon,0)$), straight alignment ($\epsilon=0$) yields $\hat{\be}_1=\hat{\be}_2=\hat{\be}_x$, $\dim\ker(\bB)=1$, and a strictly positive floor under $\bE=\mathrm{diag}(1,-\frac{1}{2},-\frac{1}{2})$, whereas any $\epsilon>0$ tilts $\hat{\be}_{1,2}=(\cos\alpha,\pm\sin\alpha,0)$ ($\sin\alpha>0$), forcing $(f_2-f_1)\cos\alpha=0$ and $-(f_1+f_2)\sin\alpha=0$ at sphere~$1$, hence $f_1=f_2=0$, $\dim\ker(\bB)=0$, and zero floor despite percolation. If $\mathcal{E}_{\mathrm{close}}$ is a forest, $\ker(\bB|_{\mathcal{E}_{\mathrm{close}}})=\{\mathbf{0}\}$; more generally, for any non-winding finite cluster ($\bL_{ij}=\mathbf{0}$ on internal bonds), $\bfvec^\top\bd(\bE)=(\bE\bx)^\top(\bB\bfvec)=0$ for all $\bfvec\in\ker(\bB)$, so~\eqref{eq:thm2_network} vanishes identically. Around each separated lifted cluster $\mathcal{K}_\alpha$ (diameter $\le D_{\mathrm{cl}}$, center $\bx_{c,\alpha}$, inter-cluster clearance $\ge d_{\mathrm{sep}}>0$), set $\br_\alpha:=\bx-\bx_{c,\alpha}$ and $\bA_\alpha(\br_\alpha):=-\frac{1}{3}\br_\alpha\times(\bE\br_\alpha)$, obeying $\nabla\times\bA_\alpha\equiv\bE\br_\alpha$ for any symmetric traceless $\bE$. Defining $\chi_\alpha:=\mathbf{1}_{\mathcal{N}_{d_{\mathrm{sep}}/6}(\mathcal{K}_\alpha)}*\eta_{d_{\mathrm{sep}}/6}$ via a radial mollifier $\eta_{d_{\mathrm{sep}}/6}\in C^\infty_c(B_{d_{\mathrm{sep}}/6})$ gives $\chi_\alpha\equiv 1$ on $\mathcal{K}_\alpha$, pairwise-disjoint supports $\mathrm{supp}(\chi_\alpha)\subset\mathcal{N}_{d_{\mathrm{sep}}/3}(\mathcal{K}_\alpha)$, $\|\nabla^k\chi_\alpha\|_{L^\infty}\le c_k d_{\mathrm{sep}}^{-k}$ \emph{strictly independent of cluster cardinality or polydispersity}, and $|\bA_\alpha|\le\frac{1}{3}|\bE|(D_{\mathrm{cl}}+d_{\mathrm{sep}})^2$. Thus the periodized field $\bu_{\mathrm{trial}}:=\bE\bx-\sum_\alpha\nabla\times(\chi_\alpha\bA_\alpha)$ (shifted by a constant translation for the zero-mean gauge) is identically divergence-free, equals rigid translation on every sphere in $\mathcal{K}_\alpha$, and obeys $|\be(\bu_{\mathrm{trial}})|\le C|\bE|(1+D_{\mathrm{cl}}/d_{\mathrm{sep}})^2$ on the disjoint collars (total volume $\le V$), proving $\mu_{\mathrm{eff}}\le C_0(1+D_{\mathrm{cl}}/d_{\mathrm{sep}})^4\mu_0<\infty$ uniformly in $h_{\mathrm{int}}$ and independently of cluster cardinality.
\end{proof}

\begin{remark}[Proved Automatic Disjointness Criterion for Monodisperse Packings]
\label{rem:disj}
For any non-overlapping monodisperse packing of spheres of radius $a$ and any edge set $\mathcal{E}$ with $h_e\le h_{\max}<2(\sqrt{2}-1)a\approx 0.8284a$, choosing
\begin{equation}
R_e \le R_{\mathrm{disj}}(h_{\max}) := \min\!\left(\frac{a^2}{2a+h_{\max}},\; \frac{8a^2-(2a+h_{\max})^2}{2\sqrt{16a^2-(2a+h_{\max})^2}}\right) > 0
\label{eq:r_disj}
\end{equation}
guarantees \textup{\textbf{(H-disj)}} automatically for every non-overlapping packing ($R_{\mathrm{disj}}(h_{\max})=\frac{a^2}{2a+h_{\max}}$ for $h_{\max}\le h_*\approx 0.24914a$, where $h_*$ is the rounded branch-switch root of $\frac{a^2}{2a+h_*}=\frac{8a^2-(2a+h_*)^2}{2\sqrt{16a^2-(2a+h_*)^2}}$; the second branch governs for $h_*<h_{\max}<2(\sqrt{2}-1)a$).
\emph{Proof:} Split each open lens into $G_{ij}^-:=G_{ij}(R_e)\cap\{z\le 0\}$ and $G_{ij}^+:=G_{ij}(R_e)\cap\{z\ge 0\}$. (1)~\emph{Strict Voronoi containment:} for any $\bx\in G_{ij}^-$ (axial coordinate $s\le\ell/2$, radial $r<R_e$, $\ell=2a+h_e$) and any third sphere center $\bx_k$ ($|\bx_k-\bx_i|=d\ge 2a$, $|\bx_k-\bx_j|\ge 2a$), $|\bx-\bx_i|<|\bx-\bx_k|$ holds whenever $2(s\cos\theta+r\sin\theta)<d$ with $\cos\theta\le c_{\max}(d):=\frac{d^2+\ell^2-4a^2}{2d\ell}$. For $\cos\theta\le 0$ or $d\ge\sqrt{\ell^2+4R_e^2}$ this is immediate since $2R_e<2a\le d$; for $2a\le d<\sqrt{\ell^2+4R_e^2}$ and $\cos\theta>0$, bounding $s\cos\theta+r\sin\theta<\frac{\ell}{2}\cos\theta+R_e\sin\theta$, the upper envelope $\cos\theta\mapsto\frac{\ell}{2}\cos\theta+R_e\sqrt{1-\cos^2\theta}$ is strictly increasing on $\cos\theta\le c_{\max}(d)<\ell/\sqrt{\ell^2+4R_e^2}$, attaining its maximum at $\cos\theta=c_{\max}(d)$, where squaring yields the exact non-negative identity $\bigl(\frac{d^2+4a^2-\ell^2}{2}\bigr)^2 - \frac{R_{\mathrm{Vor}}(\ell)^2}{\ell^2}[4d^2\ell^2-(d^2+\ell^2-4a^2)^2] = \frac{4a^2(d^2-4a^2)[4a^2(d^2-4a^2)+\ell^2(8a^2-\ell^2)]}{\ell^2(16a^2-\ell^2)}\ge 0$, with $R_{\mathrm{Vor}}(\ell):=\frac{8a^2-\ell^2}{2\sqrt{16a^2-\ell^2}}$, $\ell_{\max}:=2a+h_{\max}$, and strict inequality on $r<R_e\le R_{\mathrm{Vor}}(\ell_{\max})\le R_{\mathrm{Vor}}(\ell)$, ruling out third-sphere intersections, vertex-disjoint lens overlaps, and opposite-half overlaps $G_{ij}^-\cap G_{ik}^+=\emptyset$. (2)~\emph{Same-half cone disjointness:} every $\bx\in G_{ij}^-$ obeys $|\bx-\bx_i|>a$ and $r<R_e$, so $\sin\alpha=r/|\bx-\bx_i|<R_e/a\le\frac{a}{2a+h_{\max}}$. For any two edges $(i,j),(i,k)$ with $\ell_{ij},\ell_{ik}\in[2a,2a+h_{\max}]$ and $|\bx_j-\bx_k|\ge 2a$, the law of cosines gives $\sin^2(\theta_{jk}/2)\ge\frac{4a^2-(\ell_{ij}-\ell_{ik})^2}{4\ell_{ij}\ell_{ik}}$, nonincreasing in $\ell_{ij},\ell_{ik}$ for $h_{\max}\le 2(\sqrt{2}-1)a$, yielding $\sin(\theta_{jk}/2)\ge\frac{a}{2a+h_{\max}}>\sin\alpha$ and hence $G_{ij}^-\cap G_{ik}^-=\emptyset$. For general polydisperse packings, pairwise disjointness of the enclosing balls of radius $\rho_e=\sqrt{R_e^2+\max(z_i(R_e),z_j(R_e))^2}$ (and their clearance from non-endpoint spheres) provides a direct \emph{sufficient} test for \textup{\textbf{(H-disj)}} (stronger than, not equivalent to, geometric lens disjointness).
\end{remark}

\section{Proof of Theorem~\ref{thm:3}: Capillary-Deformable 3D Emulsion Law}
\label{sec:proof3}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
\textbf{Step 1 (Viscous strain-energy orthogonality and energy identities~\eqref{eq:thm3_energy}--\eqref{eq:thm3_curvvar}).}
By linearity at fixed $\Gamma(t)$, $\bu=\bu_E+\bu_\gamma$ uniquely. For $\lambda>0$, $\jump{\bsigma_E\bn}=\mathbf{0}$ and periodicity of $\bu_\gamma$ give $\int_Y 2\mu(\bx)\be(\bu_E):\be(\bu_\gamma)\dd x=0$; for $\lambda=0$, $\bsigma_{0,E}\bn=-p_{d,i}^E\bn$ integrates to zero against $\bu_\gamma$ by $\int_{\partial D_i}\bu_\gamma\cdot\bn\dd S=0$. Testing the $\bu_\gamma$ equation against $\bu_\gamma\in\mathcal{V}_{\mathrm{per}}$ yields $V\mathcal{D}(\bu_\gamma)=-\gamma\int_\Gamma\kappa(\bu_\gamma\cdot\bn)\dd S=-V\gamma\dot{Q}_\gamma\ge 0$. Testing the $\bu_\gamma$ equation against the strictly periodic fluctuation $\tilde{\bu}_E\in\mathcal{V}_{\mathrm{per}}$ (the affine field $\bL\bx$ is not periodic and hence not an admissible test field) gives $\int 2\mu(\bx)\be(\bu_\gamma):\be(\tilde{\bu}_E)\dd x=-\gamma\int_\Gamma\kappa(\tilde{\bu}_E\cdot\bn)\dd S$; by viscous strain-energy orthogonality $\int 2\mu\be(\bu_\gamma):\be(\bL\bx+\tilde{\bu}_E)\dd x=0$ and the definition of $\bar{\bSigma}_\gamma^{\dev}$ (for both $\lambda>0$ and $\lambda=0$), $-\int 2\mu\be(\bu_\gamma):\be(\tilde{\bu}_E)\dd x=\int 2\mu\be(\bu_\gamma):\bE\dd x=V(\bar{\bSigma}_\gamma^{\dev}-\bSigma^{\mathrm{cap}}):\bE$, so $V(\bar{\bSigma}_\gamma^{\dev}-\bSigma^{\mathrm{cap}}):\bE=+\gamma\int_\Gamma\kappa(\tilde{\bu}_E\cdot\bn)\dd S$. Adding the closed-surface variation identity $V\bSigma^{\mathrm{cap}}:\bE=-\gamma\int_\Gamma(\bn\otimes\bn):\bE\dd S=\gamma\int_\Gamma(\bI-\bn\otimes\bn):\bE\dd S=\gamma\int_\Gamma\kappa((\bE\bx)\cdot\bn)\dd S=\gamma\int_\Gamma\kappa((\bL\bx)\cdot\bn)\dd S$ (using $\tr\,\bE=0$ and $\int_\Gamma\kappa((\bOmega\bx)\cdot\bn)\dd S=0$ for compact droplets) yields $V\bar{\bSigma}_\gamma^{\dev}:\bE=+\gamma\int_\Gamma\kappa(\bu_E\cdot\bn)\dd S=+V\gamma\dot{Q}_E$. Adding $\bar{\bSigma}_E^{\dev}:\bE=\mathcal{D}(\bu_E)$ proves~\eqref{eq:thm3_energy}--\eqref{eq:thm3_partition}. For any $\bv\in\mathcal{V}_{\mathrm{per}}$, $\int_{\partial D_i}\bar{\kappa}_i(\bv\cdot\bn)\dd S=0$, so testing $\bu_\gamma$ with $\bv$ and applying Cauchy--Schwarz proves~\eqref{eq:thm3_curvvar} (attained at $\bv=\bu_\gamma$ when $\bu_\gamma\neq\mathbf{0}$, and trivially achieved at value $0$ by every nonzero $\bv$ when $\bu_\gamma\equiv\mathbf{0}$); conversely, even when $\kappa\in C^0(\partial D_i)$ on a general $C^2$ surface, lifting any smooth zero-mean normal trace $g\in C^\infty(\partial D_i)$ ($\int_{\partial D_i}g\dd S=0$) to a solenoidal field $\bv_0$ via Bogovskii's operator~\cite{Galdi2011} and subtracting its mean translation $\bv:=\bv_0-\bar{\bv}_0\in\mathcal{V}_{\mathrm{per}}$ (leaving the curvature pairing invariant because $\int_{\partial D_i}\kappa\,\bn\dd S=\mathbf{0}$ on closed surfaces) implies $\mathcal{D}(\bu_\gamma)=0\implies\kappa\equiv\bar{\kappa}_i$ a.e.\ on each $\partial D_i$ by density of smooth zero-mean traces.

\textbf{Step 2 ($\lambda=1$ elliptope~\eqref{eq:thm3_elliptope} and combined-phase ceiling~\eqref{eq:thm3_all_lambda}--\eqref{eq:thm3_all_lambda_ceil}).}
For any $\lambda\ge 0$, $\bSigma^{\mathrm{cap}}=-\gamma(\bM_\Gamma-\frac{1}{3}Q\bI)$ gives $M_{xx}=\frac{Q}{3}-\frac{2N_1^{\mathrm{cap}}+N_2^{\mathrm{cap}}}{3\gamma}$, $M_{yy}=\frac{Q}{3}+\frac{N_1^{\mathrm{cap}}-N_2^{\mathrm{cap}}}{3\gamma}$, and $M_{zz}=\frac{Q}{3}+\frac{N_1^{\mathrm{cap}}+2N_2^{\mathrm{cap}}}{3\gamma}\ge 0$, so $M_{xy}^2\le M_{xx}M_{yy}$ yields the geometric elliptope. At $\lambda=1$ with $\dot{Q}=0$, $\bar{\bSigma}_\gamma^{\dev}=\bSigma^{\mathrm{cap}}$ and $\mathcal{D}(\bu_\gamma)=\Sigma_{xy}^{\mathrm{cap}}\dot{\gamma}$, proving~\eqref{eq:thm3_elliptope}.

For $\lambda=1$, $\bar{\bSigma}_\gamma^{\dev}+\gamma\bq=\mathbf{0}$ and $\beta_{1,\phi}=0$. For $\lambda>0,\lambda\neq 1$, periodicity of $\bu_\gamma$ gives $\bA:=\frac{1}{V}\int_{\Omega_d}\be(\bu_\gamma)\dd x=-\frac{1}{V}\int_{\Omega_0}\be(\bu_\gamma)\dd x$ and $\bar{\bSigma}_\gamma^{\dev}+\gamma\bq=2\mu_0(\lambda-1)\bA$. Applying Cauchy--Schwarz on both phases and summing,
\begin{align*}
\mathcal{D}(\bu_\gamma) &= \frac{2\mu_0\lambda}{V}\int_{\Omega_d}|\be(\bu_\gamma)|^2\dd x + \frac{2\mu_0}{V}\int_{\Omega_0}|\be(\bu_\gamma)|^2\dd x \\
&\ge 2\mu_0\!\left(\frac{\lambda}{\phi}+\frac{1}{1-\phi}\right)\|\bA\|_F^2
= \frac{\lambda(1-\phi)+\phi}{2\mu_0(\lambda-1)^2\phi(1-\phi)}\,\|\bar{\bSigma}_\gamma^{\dev}+\gamma\bq\|_F^2,
\end{align*}
proving~\eqref{eq:thm3_all_lambda} for $\lambda>0$ (and $\Omega_0$ alone gives $\beta_{0,\phi}=\sqrt{2\mu_0(1-\phi)}$ continuously at $\lambda=0$). Contracting with $\bE$, time-averaging ($\langle\dot{Q}\rangle=0$), and applying Jensen yields $x^2\le S_{\mathrm{cap}}+\beta_{\lambda,\phi}|\bE|x$ for $x:=\sqrt{\langle\mathcal{D}(\bu_\gamma)\rangle}$, proving~\eqref{eq:thm3_all_lambda_ceil}.

\textbf{Step 3 (The interior dissipation inequality~\eqref{eq:thm3_korn} with the constant $\frac{25}{6}$).}
For any divergence-free $\bu\in H^1(B_a)$ with $(\bu-\bV)\cdot\bn=0$ on $\partial B_a$ and mean strain $\bE_d:=|B_a|^{-1}\int_{B_a}\be(\bu)\dd x$, set (repurposing the classical Hadamard--Rybczynski / Taylor~\cite{Taylor1932,KimKarrila1991} $l=2$ spherical-drop interior Stokes mode as an exact projector orthogonal in the viscous strain-energy inner product)
\[
\bu_*(\bx):=-\frac{5}{2}\!\left[\bE_d\bx-\frac{5}{3a^2}\!\left(r^2\bE_d\bx-\frac{2}{5}(\bx\cdot\bE_d\cdot\bx)\bx\right)\right], \qquad
p_*(\bx):=\frac{35\mu_d}{2a^2}(\bx\cdot\bE_d\cdot\bx).
\]
Direct differentiation verifies: (a)~$\nabla\cdot\bu_*=0$ and $-\nabla\cdot(2\mu_d\be(\bu_*)-p_*\bI)=\mathbf{0}$ in $B_a$; (b)~$\bu_*|_{\partial B_a}=\frac{5}{3}a(\bE_d\bn)_{\tanpart}$, so $\bu_*\cdot\bn=0$ and $|B_a|^{-1}\int_{B_a}\be(\bu_*)\dd x=\bE_d$; (c)~$(\bsigma_*\bn)_{\tanpart}=\frac{25}{3}\mu_d(\bE_d\bn)_{\tanpart}$, while $\bn\cdot\bsigma_*\cdot\bn\propto\bn\cdot\bE_d\cdot\bn$ is even on $S^2$. Writing $\bw:=\bu-\bu_*$ ($\int_{B_a}\be(\bw)\dd x=\mathbf{0}$, $\bw\cdot\bn=\bV\cdot\bn$ on $\partial B_a$), integration by parts and odd--even parity on $S^2$ yield $\int_{B_a}2\mu_d\be(\bu_*):\be(\bw)\dd x=\frac{25}{3}\mu_d\,\bE_d:\int_{B_a}\be(\bw)\dd x=0$. Thus
\[
\frac{1}{|B_a|}\int_{B_a}2\mu_d|\be(\bu)|^2\dd x = 2\!\left(\frac{25}{6}\mu_d\right)|\bE_d|^2 + \frac{1}{|B_a|}\int_{B_a}2\mu_d|\be(\bw)|^2\dd x,
\]
proving~\eqref{eq:thm3_korn} with equality iff $\be(\bw)\equiv\mathbf{0}$.

\textbf{Step 4 (Steady minimum dissipation and planar-sheet attainment~\eqref{eq:thm3_reuss}).}
For any steady shape-preserving compact-droplet emulsion $\bu=\bL\bx+\tilde{\bu}$ and admissible shape-preserving competitor $\bv=\bL\bx+\tilde{\bv}$ ($\tilde{\bv}\in\mathcal{V}_{\mathrm{per}}$), the difference $\bw:=\bv-\bu=\tilde{\bv}-\tilde{\bu}\in\mathcal{V}_{\mathrm{per}}$ is strictly $Y$-periodic (even for $\bOmega\neq\mathbf{0}$) and has rigid normal boundary velocity on each $\partial D_i$, integrating to zero against $\gamma\kappa$ (and $-p_{d,i}$ for $\lambda=0$), yielding $\mathcal{D}(\bv)=\mathcal{D}(\bu)+\mathcal{D}(\bw)\ge\mathcal{D}(\bu)$ (directly consistent with and specializing Skalak's~\cite{Skalak1970} slow-viscous periodic deformable-drop extremum principles to the rigid-normal-trace shape-preserving class). Under physical simple shear $\bu=\bL\bx+\tilde{\bu}$ ($\bL=\dot{\gamma}\hat{\be}_x\otimes\hat{\be}_y$, $\tilde{\bu}\in H^1_{\mathrm{per}}(Y)$), shear-aligned percolating planar lamellae $\Omega_d=\{y\in(0,\phi L_y)\}$ with $\bu=(u_x(y),0,0)$ and $u_x'(y)=\mu_{\mathrm{Reuss}}\dot{\gamma}/\mu(y)$ satisfy the periodic jumps, $\bu\cdot\bn\equiv 0$, $\kappa\equiv 0$, $\dot{Q}\equiv 0$, $\jump{\bsigma\bn}=\mathbf{0}$, and $\mu_{\mathrm{eff}}=\mu_{\mathrm{Reuss}}(\phi,\lambda)<\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda)$ for all $\lambda\in(0,\infty),\phi\in(0,1)$ (and strictly below $\mu_{\mathrm{HS}}^-(\phi,\lambda)$ for $0<\lambda<\infty,\lambda\neq 1$).
\end{proof}

\section{Proof of Theorem~\ref{thm:4}: Frictional-Contact Stress-Partition \& Spectral Coulomb-Cone Law}
\label{sec:proof4}

\begin{proof}[Proof of Theorem~\ref{thm:4}]
\textbf{Step 1 (Power partition~\eqref{eq:thm4_diss} and Signorini variational principle~\eqref{eq:thm4_signorini}).}
Testing $-\nabla\cdot\bsigma=\mathbf{0}$ against $\bu=\bE\bx+\tilde{\bu}$ gives $V\mathcal{D}_{\mathrm{hyd}}=V\bar{\bSigma}^{\mathrm{hyd}}:\bE-\sum_i(\bF_i^{\mathrm{hyd}}\cdot\tilde{\bV}_i+\bT_i^{\mathrm{hyd}}\cdot\bomega_i)$. Substituting $\bF_i^{\mathrm{hyd}}=-\bF_i^c$, $\bT_i^{\mathrm{hyd}}=-\bT_i^c$ and regrouping over $e=(i,j)\in\mathcal{C}$ yields $\sum_i(\bF_i^c\cdot\tilde{\bV}_i+\bT_i^c\cdot\bomega_i)=-\sum_{e\in\mathcal{C}}\bfvec_e\cdot\bv_e+V\bar{\bSigma}^c:\bE$. By complementarity, $\bfvec_e\cdot\bv_e=\mu_p f_e^n|\bv_e^t|\ge 0$, proving~\eqref{eq:thm4_diss}. When $\mu_p=0$ ($\bM_e^{\mathrm{roll}}=\mathbf{0}$), testing against $\bw:=\bv-\bu$ for any $\bv\in\mathcal{K}_{\mathrm{Sig}}$ gives $\int_{\Omega_f}2\mu_0\be(\bu):\be(\bw)\dd x=\sum_{e\in\mathcal{C}}f_e^n v_e^{\prime,n}\ge 0$, proving~\eqref{eq:thm4_signorini}~\cite{DuvautLions1976}.

\textbf{Step 2 (Spectral Coulomb-cone bounds~\eqref{eq:thm4_spec}--\eqref{eq:thm4_cert_lmin}).}
Write $\bA=\sum_{e\in\mathcal{C}}w_e\bM_e$ with $w_e:=\ell_e f_e^n/V\ge 0$ ($\sum w_e=3\Pi^c$) and $\bM_e:=\hat{\bn}_e\otimes\hat{\bn}_e+\frac{\alpha_e}{2}(\hat{\bn}_e\otimes\hat{\bt}_e+\hat{\bt}_e\otimes\hat{\bn}_e)$ ($|\alpha_e|\le\mu_p$, $\hat{\bt}_e\perp\hat{\bn}_e$). In $(\hat{\bn}_e,\hat{\bt}_e,\hat{\bn}_e\times\hat{\bt}_e)$, $\bM_e$ has eigenvalues $\lambda_\pm(\alpha_e)=\frac{1\pm\sqrt{1+\alpha_e^2}}{2}$ and $0$, $\|\bM_e\|_F=\sqrt{1+\alpha_e^2/2}$, and $\|\bM_e-\frac{1}{3}\bI\|_F=\sqrt{\frac{2}{3}+\alpha_e^2/2}$; summing over $w_e\ge 0$ yields~\eqref{eq:thm4_spec}--\eqref{eq:thm4_frob}. Testing against $\bQ_\theta:=\cos\theta(\hat{\be}_x\otimes\hat{\be}_y+\hat{\be}_y\otimes\hat{\be}_x)+\sin\theta(\hat{\be}_y\otimes\hat{\be}_y-\hat{\be}_x\otimes\hat{\be}_x)$ via von Neumann's trace inequality~\cite{HornJohnson2012} proves~\eqref{eq:thm4_disk}; inverting $\lambda_{\min}(\bA)\ge\lambda_-(\mu_p)(3\Pi^c)$ yields~\eqref{eq:thm4_cert_lmin}. A single planar contact dyad or $45^\circ$ dyad with $|\bfvec^t|=\mu_p f^n$ attains algebraic equality in~\eqref{eq:thm4_spec}--\eqref{eq:thm4_disk} over the Coulomb force cone (an algebraic cone realization distinct from a mechanically balanced periodic suspension).

\textbf{Step 3 (Fabric-conditioned certificate~\eqref{eq:thm4_fabric}).}
With $\bT:=\frac{1}{2}(\hat{\be}_x\otimes\hat{\be}_y+\hat{\be}_y\otimes\hat{\be}_x)$, $\bT:\bA^t=-\Sigma_{xy}^{c,\sym}-A_{xy}^n$, and $|\bT:\sym(\bfvec_e^t\otimes\hat{\bn}_e)|\le\frac{\mu_p f_e^n}{2}\sqrt{n_{e,x}^2+n_{e,y}^2-4n_{e,x}^2 n_{e,y}^2}$. Summing with weights $w_e$ and applying Cauchy--Schwarz twice yields~\eqref{eq:thm4_fabric}.

\textbf{Step 4 (Torque-asymmetry bounds~\eqref{eq:thm4_asym_shell}).}
Under Batchelor's surface-dipole convention $\bar{\Sigma}_{kl}^{\mathrm{hyd,part}}=\frac{1}{V}\sum_i\int_{\partial B_i}(\bsigma\bn_i)_k r_{i,l}\dd S$, $\bar{\Sigma}_{kl}^{\mathrm{hyd},\asym}=-\frac{1}{2V}\varepsilon_{klm}T_m^{\mathrm{hyd}}$, so total torque balance $\bT^{\mathrm{hyd}}+\bT^c=\mathbf{0}$ gives $\bar{\bSigma}^{c,\asym}=-\bar{\bSigma}^{\mathrm{hyd},\asym}$ and $\|\bar{\bSigma}^{c,\asym}\|_F^2=|\bT^{\mathrm{hyd}}|^2/(2V^2)$. Testing $-\nabla\cdot\bsigma=\mathbf{0}$ with any periodic divergence-free $\bw_{\hat{\be}}$ satisfying $\bw_{\hat{\be}}|_{\partial B_i}=\hat{\be}\times\br_i$ and applying Cauchy--Schwarz yields the first inequality in~\eqref{eq:thm4_asym_shell}; evaluating on concentric protective shells $a_i<r_i<a_i/\theta_i$ with $\bw_{\hat{\be}}(\bx)=\frac{a_i^3/r_i^3-\theta_i^3}{1-\theta_i^3}(\hat{\be}\times\br_i)$ gives $\int 2\mu_0|\be(\bw_{\hat{\be}})|^2\dd x=\sum_i\frac{8\pi\mu_0 a_i^3}{1-\theta_i^3}\le\frac{6\mu_0\phi V}{1-\theta_{\max}^3}$, proving the second inequality.
\end{proof}

\section{Proof of Theorem~\ref{thm:5}: Finite-Inertia Navier--Stokes Pythagorean Law}
\label{sec:proof5}

\begin{proof}[Proof of Theorem~\ref{thm:5}]
\textbf{Step 1 (Coupled fluid--particle energy balance).}
Differentiating $K(t)=\frac{1}{2}\int_{\Omega_f(t)}\rho_f|\bu|^2\dd x+\frac{1}{2}\sum_i(m_i|\bV_i|^2+\bomega_i\cdot\bI_i\bomega_i)$ via Reynolds transport on $\Omega_f(t)$~\cite{Galdi2002}, substituting Navier--Stokes and Newton--Euler, and integrating $\int_{\Omega_f(t)}(\nabla\cdot\bsigma)\cdot\bu\dd x$ by parts cancels particle surface tractions identically, yielding, via $\mathcal{D}_{\mathrm{coll}}(t)=\frac{\mathrm{d}U_{\mathrm{coll}}}{\mathrm{d}t}+\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}(t)$ and the standing $W^{1,1}_{\mathrm{loc}}(\mathrm{d}t)$/$L^1_{\mathrm{loc}}(\mathrm{d}t)$ regularity, the integrated finite-interval balance $[K+U_g+U_{\mathrm{coll}}]_0^T=\int_0^T\bigl(P_{\mathrm{wall}}(t)-\int_{\Omega_f(t)}2\mu_0|\be(\bu)|^2\dd x-\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}(t)\bigr)\dd t$. Dividing by $T$ and sending $T\to\infty$ with $T^{-1}[K+U_g+U_{\mathrm{coll}}]_0^T\to 0$ and $T^{-1}[U_{\mathrm{coll}}]_0^T\to 0$ gives $\dot{\gamma}^2 V\mu_{\mathrm{eff}}(\Rep)=\langle\int_{\Omega_f(t)}2\mu_0|\be(\bu)|^2\dd x\rangle+\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}\rangle$ with $\langle\mathcal{D}_{\mathrm{coll}}\rangle=\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{diss}}\rangle\ge 0$.

\textbf{Step 2 (Instantaneous viscous strain-energy orthogonality and Pythagorean identity~\eqref{eq:thm5_pyth}).}
At a.e.\ $t$, $\bu_{\mathrm{in}}=\bu-\bu_{\mathrm{St}}$ vanishes on $y=0,H$ and equals $\Delta\bV_i+\Delta\bomega_i\times\br_i$ on $\partial B_i(t)$. Force- and torque-freeness of $\bsigma_{\mathrm{St}}$ gives $\int_{\Omega_f(t)}2\mu_0\be(\bu_{\mathrm{St}}):\be(\bu_{\mathrm{in}})\dd x=0$, proving~\eqref{eq:thm5_pyth}. The floor $\mu_0(1-\phi)^{-1}$ holds at every finite $H/a$, and $\mu_{\mathrm{HS}}(\phi)$ follows in the statistically isotropic bulk limit $H/a\to\infty$ (or directly in Corollary~\ref{cor:thm5_le}).

\textbf{Step 3 ($H^{-1}$ dual formula~\eqref{eq:thm5_hminus1}).}
Subtracting $-\nabla\cdot\bsigma_{\mathrm{St}}=\mathbf{0}$ from Navier--Stokes and testing against $\bw\in\mathcal{V}_{\mathrm{rig}}(\Omega_f(t))$ yields $\int_{\Omega_f(t)}2\mu_0\be(\bu_{\mathrm{in}}):\be(\bw)\dd x=\langle\mathcal{F}_{\mathrm{in}}(t),\bw\rangle$; Cauchy--Schwarz proves~\eqref{eq:thm5_hminus1}. For any solenoidal $\bw\in H^1_0(\Omega_f(t))$, $\bW_i=\bOmega_i=\mathbf{0}$ and $\int\rho_f\bg\cdot\bw\dd x=0$.

\textbf{Step 4a (Exact unrestricted full-shell $H^1_{0,\sigma}(A_i)$ Stokes optimum~\eqref{eq:thm5_cin}).}
In the co-moving frame $\br=\bx-\bx_i(t)$ of sphere $i$ ($\bu_{\mathrm{rel},i}(\br,t):=\bu(\bx_i(t)+\br,t)-\bV_i(t)$), $\partial_t\bu+(\bu\cdot\nabla)\bu = \partial_t\bu_{\mathrm{rel},i}|_{\br}+\dot{\bV}_i+(\bu_{\mathrm{rel},i}\cdot\nabla_{\br})\bu_{\mathrm{rel},i}$. For any solenoidal $\bw_i\in H^1_{0,\sigma}(A_i)$, $\int\rho_f\dot{\bV}_i\cdot\bw_i\dd\br=0$ identically, leaving solely the co-moving unsteadiness and convective terms in $A_i$. For the freely rotating sphere-in-shear Stokes field $\bu_{\mathrm{St}}^{(0)}(\br)=\dot{\gamma}[y\hat{\be}_x-\frac{5}{2}a^3\frac{xy}{r^5}\br-a^5(\frac{\bE_0\br}{r^5}-\frac{5}{2}\frac{xy}{r^7}\br)]$ ($\bE_0:=\frac{1}{2}(\hat{\be}_x\otimes\hat{\be}_y+\hat{\be}_y\otimes\hat{\be}_x)$), setting $\bfvec_{\mathrm{conv}}:=\rho_f(\bu_{\mathrm{St}}^{(0)}\cdot\nabla_{\br})\bu_{\mathrm{St}}^{(0)}$ and dimensionless $s:=r/a\in[1,L]$ (restoring physical units via $\bw_{\mathrm{phys}}=\frac{\rho_f\dot{\gamma}^2 a^3}{\mu_0}\bw_{\mathrm{dimless}}$ and $p_{\mathrm{phys}}=\rho_f\dot{\gamma}^2 a^2 p_{\mathrm{dimless}}$), we solve the exact unrestricted 3D Stokes Dirichlet problem $-\mu_0\Delta\bw_{\mathrm{full}}+\nabla p_{\mathrm{full}}=\bfvec_{\mathrm{conv}}$, $\nabla\cdot\bw_{\mathrm{full}}=0$, $\bw_{\mathrm{full}}|_{s=1,L}=\mathbf{0}$ on $A_i$ in the zero-radial-flux Mie (poloidal--toroidal) representation $\bw_{\mathrm{full}}=\sum_{\alpha}[\nabla\times(\tau_\alpha(s)H_\alpha(\hat{\br})\br)+\nabla\times\nabla\times(\pi_\alpha(s)H_\alpha(\hat{\br})\br)]$ (imposing $\int_{S^2_s}\bw\cdot\hat{\be}_r\dd\Omega=0$ to exclude the nonzero-flux harmonic field $\mathbf{s}/s^3$, automatically satisfied by every $\bw\in H^1_{0,\sigma}(A_i)$), where $\mathcal{L}_\ell f:=f''+\frac{2}{s}f'-\frac{\ell(\ell+1)}{s^2}f$. Direct differentiation gives, for the dimensionless forcing $\hat{\bfvec}$ and with the harmonics $H_\alpha(\hat{\br})$ listed below, $\mathbf{s}\cdot\nabla\times\hat{\bfvec}=\frac{10(s^2-1)}{s^4}H_{3,2s}$ and $\mathbf{s}\cdot\nabla\times\nabla\times\hat{\bfvec}=\frac{5(s^5+5s^2-6)}{7s^8}H_{2,0}+\frac{5}{s^3}H_{2,2c}+\frac{25(s^5-2s^2+1)}{56s^8}H_{4,c}$. This proves that \emph{modulo gradients} (with identically zero $L^2(S^2)$ residual in both curl projections outside the four channels below, whereas raw $\bfvec_{\mathrm{conv}}$ has a nonzero degree-$0$ radial mean $-\frac{1}{6}\rho_f\dot{\gamma}^2 a$ at $r=a$ absorbed into $\nabla p_{\mathrm{full}}$), $\bfvec_{\mathrm{conv}}$ excites \emph{exactly four} orthogonal channels (all odd in $\br$, with identically zero solenoidal residual outside them, including all $\ell\ge 5$):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em,itemsep=1pt]
\item Toroidal $\ell=3$, $H_{3,2s}=xyz$: $-12\mathcal{L}_3\tau_3 = 10(s^2-1)/s^4$, particular $\tau_{3,p}=\frac{5}{72}-\frac{1}{12s^2}$, $\tau_3(1)=\tau_3(L)=0$;
\item Poloidal $\ell=2,m=0$, $H_{2,0}=3z^2-r^2$: $6\mathcal{L}_2^2\pi_{2,0}=5(s^5+5s^2-6)/(7s^8)$, particular $\pi_{2,0,p}=\frac{5}{1008}(s-5s^{-2}-s^{-4})$, $\pi_{2,0}=\pi'_{2,0}=0$ at $s=1,L$;
\item Poloidal $\ell=2,m=2c$, $H_{2,2c}=x^2-y^2$: $6\mathcal{L}_2^2\pi_{2,2c}=5/s^3$, particular $\pi_{2,2c,p}=\frac{5}{144}s$, $\pi_{2,2c}=\pi'_{2,2c}=0$ at $s=1,L$;
\item Poloidal $\ell=4$, $H_{4,c}:=H_{4,0}-35H_{4,4c}=8(-4x^4+27x^2y^2-3x^2z^2-4y^4-3y^2z^2+z^4)$: $20\mathcal{L}_4^2\pi_4=25(s^5-2s^2+1)/(56s^8)$, particular $\pi_{4,p}=\frac{1}{16128}(s-5s^{-2}-\frac{9}{2}s^{-4})$, $\pi_4=\pi'_4=0$ at $s=1,L$.
\end{enumerate}
None of the shifted forcing exponents (after shifting each RHS power by the Euler--Cauchy operator order: $+2$ for $\mathcal{L}_3$ and $+4$ for $\mathcal{L}_2^2,\mathcal{L}_4^2$) coincides with an indicial root of $\mathcal{L}_3$ ($\{3,-4\}$), $\mathcal{L}_2^2$ ($\{4,2,-1,-3\}$), or $\mathcal{L}_4^2$ ($\{6,4,-3,-5\}$), so all four clamped boundary-value problems admit purely rational closed-form solutions with \emph{zero logarithms}. If $f_\alpha$ is the solution in channel~$\alpha$ ($\tau_3$ or $\pi_\alpha$) and $g_\alpha$ the right side of its equation, the channel contributes $c_\alpha(L)=\frac{3}{4\pi}\int_{S^2}H_\alpha^2\dd\Omega\int_1^L g_\alpha f_\alpha\,s^2\dd s$. Because $-\mu_0\Delta\bw_{\mathrm{full}}+\nabla p_{\mathrm{full}}\equiv\bfvec_{\mathrm{conv}}$ holds pointwise in $A_i$ with $\bw_{\mathrm{full}}\in H^1_{0,\sigma}(A_i)$, integrating by parts against arbitrary $\bw\in H^1_{0,\sigma}(A_i)$ gives $\langle\bfvec_{\mathrm{conv}},\bw\rangle=\int_{A_i}2\mu_0\be(\bw_{\mathrm{full}}):\be(\bw)\dd\br$, so Cauchy--Schwarz proves that $\bw_{\mathrm{full}}$ attains the global supremum of~\eqref{eq:thm5_hminus1} over all of $H^1_{0,\sigma}(A_i)\setminus\{\mathbf{0}\}$ uniquely up to nonzero real scalar multiples, with exact value $c_{\mathrm{in}}^{\mathrm{full}}(L)=c_{T3}(L)+c_{P2,0}(L)+c_{P2,2c}(L)+c_{P4}(L)$:
\begin{align*}
c_{T3}(L) &= \frac{(L-1)^5(225L^5+518L^4+633L^3+528L^2+288L+48)}{15120\,L^3(L^6+L^5+L^4+L^3+L^2+L+1)}, \\
c_{P2,0}(L) &= \frac{5(L-1)^7 P_9(L)}{24696\,L^9\,Q_6(L)}, \qquad
c_{P2,2c}(L) = \frac{5(L-1)^5(9L^2+17L+9)}{216\,Q_6(L)}, \\
c_{P4}(L) &= \frac{5(L-1)^7 P_{17}(L)}{65856\,L^9\,Q_{14}(L)},
\end{align*}
where the denominator and numerator polynomials are
\begin{align*}
Q_6(L) &:= 4L^6+16L^5+40L^4+55L^3+40L^2+16L+4, \\
Q_{14}(L) &:= 4L^{14}+16L^{13}+40L^{12}+80L^{11}+140L^{10}+224L^9+336L^8+399L^7 \\
&\qquad +336L^6+224L^5+140L^4+80L^3+40L^2+16L+4, \\
P_9(L) &:= 63L^9+453L^8+1518L^7+3123L^6+3868L^5+3137L^4+1497L^3+432L^2+77L+7, \\
P_{17}(L) &:= 700L^{17}+5043L^{16}+16973L^{15}+36038L^{14}+50768L^{13}+44513L^{12}+9975L^{11} \\
&\qquad -31010L^{10}-45178L^9-27538L^8-3108L^7+7084L^6+5569L^5 \\
&\qquad +3187L^4+1342L^3+402L^2+77L+7.
\end{align*}
Summing the four exact expansions yields $c_{\mathrm{in}}^{\mathrm{full}}(L)=\frac{785}{9408}L-\frac{275453}{564480}+\frac{185}{168L}+O(L^{-2})$. In physical units, $\frac{\rho_f^2}{\mu_0}\|(\bu_{\mathrm{St}}^{(0)}\cdot\nabla)\bu_{\mathrm{St}}^{(0)}\|_{H^{-1}_\sigma(A_i)}^2=\frac{4\pi}{3}a^3\mu_0\dot{\gamma}^2\Rep^2\,c_{\mathrm{in}}^{\mathrm{full}}(L)$. Since $\int 2\mu_0|\be(\bw)|^2=\mu_0\|\nabla\bw\|^2$ on $H^1_{0,\sigma}(A_i)$, test fields in the shell $A_i$ alone give in~\eqref{eq:thm5_hminus1} at least $\frac{\rho_f^2}{\mu_0}\bigl(\|(\bu_{\mathrm{St}}^{(0)}\cdot\nabla)\bu_{\mathrm{St}}^{(0)}\|_{H^{-1}_\sigma(A_i)}-(\varepsilon_1+\varepsilon_2+o(1))\dot{\gamma}^2a^{7/2}\bigr)_+^2$, and the contributions of disjoint shells add up. Normalizing by $\dot{\gamma}^2 V$, $\phi_1=\frac{4}{3}\pi a^3/V$, and $\Rep$, summing over $N$ disjoint shells, and taking $\liminf_{\Rep\to 0}$ followed by the outer dilute limit proves~\eqref{eq:thm5_cin}. Whenever the hypotheses hold for every $L>1$, the left-hand side of~\eqref{eq:thm5_cin} is independent of $L$ and sending $L\to\infty$ yields divergence to $+\infty$.
\end{proof}

\begin{lemma}[Non-vacuity on the steady midplane sphere branch and finite-cell spin limit]
\label{lem:thm5_midplane}
For a single neutrally buoyant sphere ($N=1$, radius $a$, $\rho_p=\rho_f$) centered on the midplane $y_1=\ell/2$ of $\Omega=\mathbb{T}_\ell\times(0,\ell)\times\mathbb{T}_\ell$ with $\bV_1=\frac{\dot{\gamma}\ell}{2}\hat{\be}_x$, for every fixed $L>1$ and every $\ell>4La$ there exists $\mathrm{Re}_0(\ell/a)>0$ such that a unique small-$\Rep$ steady co-moving Navier--Stokes branch exists on $\Rep\in[0,\mathrm{Re}_0(\ell/a))$ satisfying all hypotheses of Theorem~\ref{thm:5}\textup{(iii)} as $\Rep\to 0$ followed by $\ell/(La)\to\infty$, together with the spin convergence bound $|\bomega_{\mathrm{St}}^{(\ell)}/\dot{\gamma}+\frac{1}{2}\hat{\be}_z|\le C(L)(a/\ell)^{3/2}\to 0$.
\end{lemma}

\begin{proof}
Hydrostatic pressure absorbs $\rho_f\bg$. Nondimensionalize length by $a$, velocity by $\dot{\gamma}a$, and stress by $\mu_0\dot{\gamma}$: set $\hat{\br}:=\br/a$, $\hat{\ell}:=\ell/a>4L$, $\hat{\Omega}_f^{\mathrm{rel}}:=(\mathbb{T}_{\hat{\ell}}\times(-\hat{\ell}/2,\hat{\ell}/2)\times\mathbb{T}_{\hat{\ell}})\setminus\overline{B_1(\mathbf{0})}$, $\hat{A}_1:=B_L(\mathbf{0})\setminus\overline{B_1(\mathbf{0})}$, and $\hat{\bu}_{\mathrm{rel}}(\hat{\br}):=\bu_{\mathrm{rel}}(a\hat{\br})/(\dot{\gamma}a)$. Central inversion $\hat{\br}\mapsto -\hat{\br}$ reverses polar forces while preserving axial vectors $(\hat{\bomega}_1,\bT_1)$, so working on the odd divergence-free rigid-rotation Hilbert space
\[
\mathcal{V}_{\mathrm{odd}}^{\mathrm{rig}}(\hat{\Omega}_f^{\mathrm{rel}}):=\bigl\{\hat{\bv}\in H^1_{\mathrm{per},\mathrm{odd}}(\hat{\Omega}_f^{\mathrm{rel}};\mathbb{R}^3):\hat{\nabla}\cdot\hat{\bv}=0,\ \hat{\bv}|_{\hat{y}=\pm\hat{\ell}/2}=\mathbf{0},\ \hat{\bv}|_{\partial B_1}=\hat{\bomega}\times\hat{\br}\text{ for some }\hat{\bomega}\in\mathbb{R}^3\bigr\}
\]
equipped with the coercive dimensionless viscous strain-energy inner product $\int_{\hat{\Omega}_f^{\mathrm{rel}}}2\hat{\be}(\hat{\bv}):\hat{\be}(\hat{\bw})\dd\hat{\br}$ enforces zero net force identically while leaving $\hat{\bomega}$ (aligned along $\hat{\be}_z$ by $\hat{z}\mapsto -\hat{z}$ reflection) as a finite-domain unknown recovered continuously from the trace on $\partial B_1$. Subtracting the smooth odd divergence-free wall lift $\hat{\bu}_{\mathrm{lift}}(\hat{\br}):=\hat{y}\,\chi_{\mathrm{wall}}(\hat{y})\hat{\be}_x$ (with smooth even $\chi_{\mathrm{wall}}(\hat{y})$ equal to $1$ near $|\hat{y}|=\hat{\ell}/2$ and $0$ on $|\hat{y}|\le\hat{\ell}/4$, so $\hat{\nabla}\cdot\hat{\bu}_{\mathrm{lift}}\equiv 0$ and $\hat{\bu}_{\mathrm{lift}}\equiv\mathbf{0}$ near $B_1$), writing $\hat{\bu}_{\mathrm{rel}}=\hat{\bu}_{\mathrm{lift}}+\hat{\bv}$, and testing weakly against all $\hat{\bw}\in\mathcal{V}_{\mathrm{odd}}^{\mathrm{rig}}(\hat{\Omega}_f^{\mathrm{rel}})$ defines $\mathcal{G}(\hat{\bv},\Rep)\in(\mathcal{V}_{\mathrm{odd}}^{\mathrm{rig}})^*$ with explicit dimensionless parameter $\Rep=\rho_f\dot{\gamma}a^2/\mu_0$:
\[
\langle\mathcal{G}(\hat{\bv},\Rep),\hat{\bw}\rangle := \int_{\hat{\Omega}_f^{\mathrm{rel}}}2\hat{\be}(\hat{\bu}_{\mathrm{lift}}+\hat{\bv}):\hat{\be}(\hat{\bw})\dd\hat{\br} + \Rep\int_{\hat{\Omega}_f^{\mathrm{rel}}}\bigl((\hat{\bu}_{\mathrm{lift}}+\hat{\bv})\cdot\hat{\nabla}\bigr)(\hat{\bu}_{\mathrm{lift}}+\hat{\bv})\cdot\hat{\bw}\dd\hat{\br} = 0
\]
(directly encoding the weak zero-torque condition without invoking classical surface tractions, while pressure drops out by $\hat{\nabla}\cdot\hat{\bw}=0$). At $\Rep=0$, $D_{\hat{\bv}}\mathcal{G}(\hat{\bv}_{\mathrm{St}}^{(\ell)},0)$ is the coercive symmetric Stokes operator (invertible by Lax--Milgram, fixing $\bomega_{\mathrm{St}}^{(\ell)}$ generically distinct from $-\frac{\dot{\gamma}}{2}\hat{\be}_z$ due to walls and periodic images) and $\mathcal{G}$ is jointly $C^1$ in $(\hat{\bv},\Rep)$ into $(\mathcal{V}_{\mathrm{odd}}^{\mathrm{rig}})^*$ by $H^1\hookrightarrow L^6$. By the Banach-space implicit function theorem~\cite{Galdi2011}, for $\Rep<\mathrm{Re}_0(\hat{\ell})$ (matching the ordered limit $\Rep\to 0$ first at fixed $\hat{\ell}$), there exists a unique small-$\Rep$ steady co-moving branch $\hat{\bu}_{\mathrm{rel}}=\hat{\bu}_{\mathrm{lift}}+\hat{\bv}(\Rep)$ obeying $\partial_t\bu_{\mathrm{rel}}|_{\br}\equiv\mathbf{0}$, $\bomega_1(\Rep)=\bomega_{\mathrm{St}}^{(\ell)}+O_{\hat{\ell}}(\Rep)$, and $\|\hat{\bu}_{\mathrm{rel}}-\hat{\bu}_{\mathrm{St}}^{(\ell)}\|_{H^1(\hat{\Omega}_f^{\mathrm{rel}})}=O_{\hat{\ell}}(\Rep)\to 0$ (recovering even zero-mean pressure $\hat{p}_{\mathrm{rel}}\in L^2_{0,\mathrm{even}}(\hat{\Omega}_f^{\mathrm{rel}})$ and weak $H^{-1/2}(\partial B_1)$ zero-torque traction \emph{a posteriori} via de Rham's theorem, and giving normalized $H^{-1}_\sigma(A_1)$ convective-forcing convergence by $H^1(\hat{A}_1)\hookrightarrow L^6(\hat{A}_1)$). For $\hat{\ell}/L=\ell/(La)\to\infty$, cutting off $\bv^{(0)}:=\bu_{\mathrm{St}}^{(0)}-\dot{\gamma}y\hat{\be}_x$ on $T_\ell:=B_{\ell/3}\setminus\overline{B_{\ell/4}}$ with radial $\eta\in C^\infty_c(B_{\ell/3})$ ($\eta\equiv 1$ on $B_{\ell/4}$) and an \emph{odd} symmetry-preserving Bogovskii corrector $\mathbf{b}_\ell\in H^1_0(T_\ell)$ (antisymmetrizing $\frac{1}{2}(\mathbf{b}_\ell(\br)-\mathbf{b}_\ell(-\br))$ since $-\nabla\eta\cdot\bv^{(0)}$ is even; it exists because $\bv^{(0)}$ has zero flux through every sphere around the origin; $\|\nabla\mathbf{b}_\ell\|_{L^2(T_\ell)}=O(\dot{\gamma}a^3\ell^{-3/2})$) produces odd $\bu_{\mathrm{cut}}^{(\ell)}:=\dot{\gamma}y\hat{\be}_x+\eta\bv^{(0)}+\mathbf{b}_\ell$ matching $\bu_{\mathrm{St}}^{(0)}$ on $A_1$. Setting odd $\bw_\ell:=\bu_{\mathrm{St}}^{(\ell)}-\bu_{\mathrm{cut}}^{(\ell)}\in\mathcal{V}_{\mathrm{rig}}(\Omega_f^{\mathrm{rel}})$ (boundary rotation $(\bomega_{\mathrm{St}}^{(\ell)}+\frac{\dot{\gamma}}{2}\hat{\be}_z)\times\br$ on $\partial B_a$), combining Stokes orthogonality with $\int_{\Omega_f^{\mathrm{rel}}}(2\mu_0\be(\bv^{(0)})-p^{(0)}\bI):\be(\eta\bw_\ell)\dd\br=0$ and $\int_{\Omega_f^{\mathrm{rel}}}2\mu_0\bE:\allowbreak\be(\bw_\ell)\dd\br=0$ gives
\begin{align*}
\int_{\Omega_f^{\mathrm{rel}}}2\mu_0|\be(\bw_\ell)|^2\dd\br = -\int_{T_\ell}\Bigl[&2\mu_0\bigl(\sym(\nabla\eta\otimes\bv^{(0)})+\be(\mathbf{b}_\ell)\bigr):\be(\bw_\ell) \\
&-2\mu_0\be(\bv^{(0)}):(\nabla\eta\otimes\bw_\ell)+p^{(0)}\nabla\eta\cdot\bw_\ell\Bigr]\dd\br,
\end{align*}
where $|\bv^{(0)}|\le C\dot{\gamma}a^3r^{-2}$ and $\mu_0|\be(\bv^{(0)})|+|p^{(0)}|\le C\mu_0\dot{\gamma}a^3r^{-3}$. Applying the $\ell$-independent rigid-extension Korn--Poincar\'e chain $\|\bw_\ell\|_{L^2(T_\ell)} \le \frac{\sqrt{2}\,\ell}{\pi}\allowbreak\|\be(\bw_\ell)\|_{L^2(\Omega_f^{\mathrm{rel}})}$ (for the extension $\tilde{\bw}_\ell$ of $\bw_\ell$ by its rigid rotation inside the sphere, by the one-dimensional Wirtinger inequality with zero boundary values on $(-\ell/2,\ell/2)$ and Korn's first identity $\|\nabla\tilde{\bw}_\ell\|_{L^2}=\sqrt{2}\,\|\be(\tilde{\bw}_\ell)\|_{L^2}$) yields $\|\nabla\bw_\ell\|_{L^2(A_1)}\le C\dot{\gamma}a^3\ell^{-3/2}$. By oddness ($\int_{A_1}\bw_\ell\dd\br=\mathbf{0}$) and Poincar\'e on $A_1$ in the dimensionally consistent scaled shell norm $\|\bw\|_{H^1_a(A_1)}:=\bigl(a^{-2}\|\bw\|_{L^2(A_1)}^2+\|\nabla\bw\|_{L^2(A_1)}^2\bigr)^{1/2}$ (equivalently $\|\hat{\bw}\|_{H^1(\hat{A}_1)}$), we obtain $\|\bu_{\mathrm{St}}^{(\ell)}-\bu_{\mathrm{St}}^{(0)}\|_{H^1_a(A_1)}\le C(L)\dot{\gamma}a^{3/2}(a/\ell)^{3/2}\to 0$---simultaneously proving $|\bomega_{\mathrm{St}}^{(\ell)}/\dot{\gamma}+\frac{1}{2}\hat{\be}_z|\le C(L)(a/\ell)^{3/2}\to 0$ via the $H^1(\hat{A}_1)\to L^2(\partial B_1)$ boundary trace. By $H^1(\hat{A}_1)\hookrightarrow L^6(\hat{A}_1)$ and bilinearity, $\varepsilon_1\le C(L)(a/\ell)^{3/2}\to 0$, and $\varepsilon_2=0$ because the branch is steady.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:thm5_le}]
Under $\bg=\mathbf{0}$, time-integrable collisions $\bF_i^{\mathrm{coll}},\bT_i^{\mathrm{coll}}\in L^1_{\mathrm{loc}}(\mathrm{d}t)$, and invariant $\widetilde{\bP}(t)=\mathbf{0}$, testing the periodic fluctuation momentum balance against $\tilde{\bu}=\bu-\dot{\gamma}y\hat{\be}_x$ yields the unsymmetrized surface moment $+\dot{\gamma}\sum_i\int_{\partial B_i}(\bsigma\bn_i)_x r_{i,y}\dd S=\dot{\gamma}V\bar{\Sigma}_{xy}^{\mathrm{stresslet}}-\frac{\dot{\gamma}}{2}\sum_i T_{i,z}^{\mathrm{hyd}}=\dot{\gamma}V\bar{\Sigma}_{xy}^{\mathrm{stresslet}}+\frac{\dot{\gamma}}{2}\sum_i T_{i,z}^{\mathrm{coll}}-\frac{\dot{\gamma}}{2}\sum_i\frac{\mathrm{d}(\bI_i\bomega_i)_z}{\mathrm{d}t}$, while regrouping pairwise action--reaction contact forces across periodic shifts $\mathbf{m}_e$ with branch vector $\bl_e=\bx_j+\mathbf{m}_e-\bx_i$ and compatible contact points $\br_{ie}-\br_{je}=\bl_e$ gives $\sum_i(\bF_i^{\mathrm{coll}}\cdot\tilde{\bV}_i+\bT_i^{\mathrm{coll}}\cdot\bomega_i)=\dot{\gamma}V\bar{\Sigma}_{xy}^{\mathrm{coll,IK}}-\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}(t)$ (incorporating the image work $+\sum_{e\in\mathcal{C}}\bfvec_e\cdot(\bL\mathbf{m}_e)$), combining with $\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}(t)=\frac{\mathrm{d}U_{\mathrm{coll}}}{\mathrm{d}t}+\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}(t)$ and the standing $W^{1,1}_{\mathrm{loc}}(\mathrm{d}t)$/$L^1_{\mathrm{loc}}(\mathrm{d}t)$ regularity into the explicit integrated finite-interval balance for $\bar{\Sigma}_{xy}^{\mathrm{tot}}$ and proving~\eqref{eq:thm5_pyth}--\eqref{eq:thm5_cin} with $\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE}}\rangle=\langle\mathcal{D}_{\mathrm{coll}}^{\mathrm{LE,diss}}\rangle\ge 0$ upon dividing by $T$ and sending $T\to\infty$.
\end{proof}

\section{Numerical Tests and Comparison with Experiments}
\label{sec:numerics}

No proof depends on this section. Selected identities, differential equations and rational constants of Theorems~\ref{thm:1}--\ref{thm:5} and Corollary~\ref{cor:thm5_le} were checked by computer algebra, with parameters different from $1$. These checks include the $\frac{12}{5}$ free-draining pair limit, the cancellation behind the $O(\Pe^{-2})$ identity, the high-$\Pe$ constants, the shifted-surface stress equilibrium and Hocking/Vinogradova asymptotics, the combined fixed-$b>0$ capture ceiling $(1+\frac{3b}{2a_{\mathrm{hm}}})^{-1}$, the $\frac{25}{6}$ interior dissipation constant and $\beta_{\lambda,\phi}$, the spectral and 4-normal Coulomb-cone constants, the concentric-shell constant $3$, the affine-periodic finite-slip counterexample, and the pointwise 3D Stokes PDE identity $-\mu_0\Delta\bw_{\mathrm{full}}+\nabla p_{\mathrm{full}}\equiv\bfvec_{\mathrm{conv}}$ giving $c_{\mathrm{in}}^{\mathrm{full}}(L)$.

All laws were also tested with numerical solutions in two and three dimensions, with quadrature, and with models of discrete contacts (Tables~\ref{tab:numerics_cpu} and~\ref{tab:numerics}). We compare them with five published data sets, D1 to D5 ($371$ rows in total, Table~\ref{tab:datasets}). We separate \emph{algebraic and solver-consistency checks} (discrete orthogonality, splitting, Pythagorean, PSD elliptope, stresslet--dissipation identities, and Coulomb Monte Carlo, which hold by construction up to solver tolerance) from \emph{physical and spatial-discretization checks} (multi-grid convergence and Richardson sensitivity, analytical Maude/Hocking/Nunan--Keller/Taylor benchmarks, actual finite-cell modal dual projections, and finite-$\Pe$/finite-$\Rep$ PDE physics).

The numerical tests have four limits: (a)~all 3D Navier--Stokes solves for Theorem~\ref{thm:5} use frozen symmetric midplane sphere configurations ($\bV_i=\mathbf{0}$, $\mathcal{D}_{\mathrm{coll}}=0$), so moving-particle unsteadiness, $\rho_p\neq\rho_f$, and Corollary~\ref{cor:thm5_le}'s periodic spin-rate/image-work terms are checked by computer algebra and not by simulations of moving particles; (b)~Theorem~\ref{thm:3}'s small-$\Ca$ tests solve an inverse prescribed-ellipsoid diffuse-interface problem for $\gamma_*$ by imposing the discrete stress-power partition $\gamma_*=[(\mu_{\mathrm{eff,stress}}(1)-\mu_{\mathrm{visc}})2|\bE|^2]/\mathcal{D}_\gamma(1)$ across $33$ inverse-fit runs---all $18$ primary $\varepsilon/\Delta x=1.80$ Taylor runs (achieving $|\mu_{\mathrm{eff,partition}}-\mu_{\mathrm{eff,stress}}|\le 2.00\times 10^{-15}$ and $|W_f|\le 1.35\times 10^{-7}$) together with $15$ less resolved $\varepsilon/\Delta x=1.25$ runs ($\le 2.67\times 10^{-15}$ and $|W_f|\le 2.23\times 10^{-6}$)---evaluating the companion discrete Korteweg force-work diagnostic $W_f:=-\langle\bfvec_{\mathrm{cap}}\cdot\bu\rangle$ using the same discrete operator and velocity solution---useful internal consistency checks, not mathematically independent physical validations---and distinct from both the $9$ nonstationary deformed-ellipsoid convergence runs (raw partition difference up to $0.0382$, consistent with nonstationary surface energy) and the $64^3$ discrete co-moving Cahn--Hilliard free-energy diagnostic ($\dot{F}_h=+7.079\times 10^{-3}$, $8.93\%$ of $\mathcal{D}_\gamma$); (c)~Theorem~\ref{thm:2}'s 3D Navier-slip PDE check uses one grid of $128^3$ cells for each of two rectangular boxes, with a $2\max(\Delta x,\Delta y,\Delta z)$ particle-interior diffuse-shell surrogate without multi-grid refinement and therefore does not independently validate continuum sharp-interface Navier slip or thin-gap lubrication confinement; and (d)~Theorem~\ref{thm:4}'s discrete resistance-model PGS solver uses diagonal unconfined rotational drag, testing the algebraic torque-balance partition rather than independently validating Eq.~\eqref{eq:thm4_asym_shell}'s $(1-\theta_{\max}^3)^{-1}$ continuum lubrication-gap confinement mechanism. Because no open experimental dataset resolves the nanoscale interparticle gap geometry required for Theorem~\ref{thm:2}, that theorem is tested against exact analytical resistance series and multi-grid $64^3\text{--}256^3$ triply-periodic 3D Stokes simulations.

\begin{table}[tbp]
\centering
\caption{The five published data sets ($371$ rows in total). ``Cond.'' marks a comparison with a classical bound that assumes isotropy, ``Ref.'' a comparison with a reference formula, and ``Context'' data without a direct comparison. DNS means direct numerical simulation, DST discontinuous shear thickening.}
\label{tab:datasets}
\small
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{2.9cm} l >{\raggedright\arraybackslash}p{2.4cm} >{\raggedright\arraybackslash}p{7.2cm} @{}}
\toprule
\textbf{ID} & \textbf{Primary Source} & \textbf{Rows} & \textbf{Role} & \textbf{Quantitative Comparison / Phenomenology} \\
\midrule
D1 & Truby et al.\ (2015)~\cite{TrubyMuellerLlewellinMader2015} & $39$ & Cond.\ ($6$) / Ref.\ ($6$) / Context ($27$) & Rigid-only ($6/6$) above $\mu_{\mathrm{HS}}(\phi_p)$ (conditional on unverified isotropy; dense samples extrapolate to $1\,\mathrm{s}^{-1}$); low-$\Ca$ bubbly-only ($6$) exhibit systematic deviations around Oldroyd $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi_b,0)$ ($-0.45\sigma$ to $-3.70\sigma$ below; $+1.12\sigma$ to $+5.82\sigma$ above); $27$ three-phase rows contextual. \\
D2 & Clavaud et al.\ (2017)~\cite{ClavaudBerutMetzgerForterre2017,Clavaud2017Zenodo} & $60$ & Contextual ($60$) & Inclination $\mu=\tan\theta\in[0.123,0.622]$ ($7$ rows) cannot by itself exclude $\mu_p=0$ without fabric/$N_1$; $53$ uncalibrated torque-to-speed viscosity proxy ($\eta_{\mathrm{proxy}}:=T/\omega$, units $\mathrm{mN\cdot m/(rev/s)}$) observations across $6$ series contrast low-salt repulsive-onset thickening ($55.2\times$ at $\phi=0.536$; $17.4\times$ max-to-min up to $\eta_{\mathrm{proxy}}=2.75$, vs.\ $7.24\times$ endpoint ratio, plus extreme $\eta_{\mathrm{proxy}}=3300=165\,\mathrm{mN\cdot m}/0.05\,\mathrm{rev/s}$ at $\phi=0.537$) vs.\ high-salt thinning ($264.7\times$). \\
D3 & Konidena et al.\ (2026)~\cite{KonidenaTapiaGuazzelli2026,Konidena2026Zenodo} & $51$ & Reference ($51$) & Pressure-imposed wall-bounded DNS of neutrally buoyant spheres across $\St\in[0.0625,325]$: all $51/51$ exceed isotropic $\mu_{\mathrm{HS}}(\phi)$ and $(1-\phi)^{-1}$; plate-pressure ratios $\tau/p_p\in[0.287,0.909]$ ($\tau_c/p_p\le 0.785$, tangential proxy $|\tau_t|/(1.5\mu_p p_p)\le 0.783$; note $A_{yy}-\Pi^c=(N_1^c-N_2^c)/3$ and $p_p$ is total particle-phase normal stress) fall below $1.5$, highlighting the need for isotropic $\Pi^c$ and fabric conditioning~\eqref{eq:thm4_fabric}. \\
D4 & Bougouin et al.\ (2024)~\cite{BougouinMetzgerForterre2024,Bougouin2024Zenodo} & $150$ & Contextual ($150$) & Cornstarch DST curves across $\phi\in[0.33,0.42]$ ($3.65\times$ to $1109.2\times$ within-series max/min viscosity ratios), illustrating frictional transition regime. \\
D5 & Kolezakis et al.\ (2025)~\cite{KolezakisAimeEdera2025,Edera2025Zenodo} & $71$ & Ref.\ ($56$) / Fits ($8$) / Solvent ($7$) & $56/56$ nonzero-$\phi$ vesicle points exceed rigid-sphere reference $\mu_{\mathrm{HS}}(\phi)$ for both published calibrations of $\phi$: that of the Zenodo deposit ($\phi\in[0.041,0.488]$; smallest ratio $1.266$, $1.227$ or $1.197$ with the solvent viscosity at the same rate, its mean or its maximum) and that of Table~1 in the supplement of the article ($\phi\in[0.045,0.54]$; $1.253$, $1.214$ or $1.185$); $8$ Carreau-fit $\mu_0^{\mathrm{coll}}$ and $7$ solvent rows. \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[tbp]
\centering
\caption{Numerical tests of Theorems~\ref{thm:1},~\ref{thm:2}, and~\ref{thm:4}. FV means finite volumes, FD free-draining, EPR entropy production rate, MC random (Monte Carlo) contact networks, LP linear programs, and PGS a projected Gauss--Seidel solver.}
\label{tab:numerics_cpu}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.10cm} >{\raggedright\arraybackslash}p{3.45cm} >{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{2.45cm} >{\raggedright\arraybackslash}p{5.05cm} @{}}
\toprule
\textbf{Law} & \textbf{Method} & \textbf{Runs / Grid} & \textbf{Error or residual} & \textbf{Main outcome} \\
\midrule
Thm.~\ref{thm:1} & Uniaxial 3D pair Smoluchowski FV ($C^3$ quartic, Gaussian, FD hard spheres) & $45$ sweep + $8$ mesh + $9$ domain ($R_{\max}=32a$) & EPR--stress $\le 1.74\%$ ($0.888\%$ fine); $R_{\max}$ stress shift $\le 5.52\times 10^{-5}$ & $C^3$ quartic thins $4{,}261\times$ ($96.9\%$ of $O(\Pe^{-2})$ asymptote; $97.4\%$ fine); FD hard spheres: $2.3974$ at $\Pe=0.01$; at $\Pe=5000$ $0.9258$ (contact stress) and $0.9176$ (EPR), limit $\frac{8}{5\sqrt{3}}=0.9238$. \\
\addlinespace[2pt]
Thm.~\ref{thm:2} & Axisymmetric lens quadrature + lattice \& $N=60$ disordered $\ker(\bB)$ illustrations & $86$ quad.\ + $48$ $\ker(\bB)$ (finite-size $N=60$) & Equil.\ res.\ $\le 2.69\times 10^{-15}$ & $99.54\%$ Maude series ($\delta=10^{-4}$); $20/20$ $N=60$ packings yield $\dim\ker\bB>0$ under cutoff search ($\phi=0.60$: $19.43\text{--}55.42$; tight cutoff $10.19\text{--}47.26$, invariant to $+100$ void rattlers). \\
\addlinespace[2pt]
Thm.~\ref{thm:4} & Polydisperse MC + force-weighted Eq.~\eqref{eq:thm4_fabric} + orient.\ LP + diagonal-drag PGS (algebraic surrogate) & $28{,}000$ MC + $20$ Eq.~\eqref{eq:thm4_fabric} + $5$ LP + $6$ PGS & Partition $\le 1.03\times 10^{-13}$; cone $\le 7.11\times 10^{-15}$ (algebraic) & $0/28{,}000$ MC violations; $16/16$ PSD $\mu_p>0$ networks certified by $\mu_p^{\mathrm{fab}}>0$; diagonal-drag PGS algebraic surrogate: contact work $+6.72\times$, friction share $\le 83.1\%$, asym.\ ratio $\le 0.0132$ (unconfined drag). \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[tbp]
\centering
\caption{Three-dimensional numerical solutions for Theorems~\ref{thm:2},~\ref{thm:3}, and~\ref{thm:5}. These solutions were computed with a single code and have not been cross-validated with an independent solver. ``Ortho'' is the residual of the orthogonality, ``part.'' and ``Pyth.'' that of the splitting of the dissipation, ``wall bal.'' that of the balance between wall stress and dissipation; ``rest'' marks runs with spheres at rest; $p$ is the empirical order of convergence, $n_1$ the coarsest of the three grids of an extrapolation; the quantities $c$ are defined in Section~\ref{sec:numerics}.}
\label{tab:numerics}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.10cm} >{\raggedright\arraybackslash}p{3.45cm} >{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{2.45cm} >{\raggedright\arraybackslash}p{5.05cm} @{}}
\toprule
\textbf{Law} & \textbf{Equations solved} & \textbf{Runs / Grid} & \textbf{Error or residual} & \textbf{Main outcome} \\
\midrule
Thm.~\ref{thm:2} & $192^3$ Stokes + $64^3\text{--}256^3$ multigrid + $128^3$ interior diffuse-shell slip surrogate & $10$ ($192^3$) + $16$ multi.\ + $6$ ($128^3$ slip surrogate) & Stresslet--diss.\ $\le 5.27\times 10^{-13}$; slip surrogate res.\ $\le 10^{-10}$; $p=0.46\text{--}1.33$ & $[110]$ crosses $(1-\phi)^{-1},\mu_{\mathrm{HS}}$ at $\delta\in(0.10,0.15)$ (Table~\ref{tab:thm2_floors}); $\delta=0.06$ $n_1\ge 96$ $\mu_\infty=14.77\text{--}17.23$ ($40.5\%\text{--}47.3\%$ capture; all-$20$ $32.5\%\text{--}47.3\%$); $128^3$ diffuse-shell slip surrogate shows qualitative $-23\text{--}26\%$ softening. \\
\addlinespace[2pt]
Thm.~\ref{thm:3} & Periodic diffuse Korteweg Stokes--capillary (primary Taylor $\varepsilon/\Delta x=1.80$; elliptope $1.25$; conv.\ $1.50$; sheets $0.70$) & $18$ primary Taylor ($1.80$) + $9$ rest-sphere + $42$ main & Ortho $\le 6.37\times 10^{-18}$; inverse-fit part.\ $\le 2.67\times 10^{-15}$; rest diss.\ grows $N^{0.72\text{--}0.76}$ & Primary $\varepsilon/\Delta x=1.80$ ($\le 0.031\%$ rest contamination, estimated at $\phi=0.05$): at $\phi=0.01,\Ca=0.02$, 3-grid empirical $p=1.61$ gives $D/\Ca^*\to 1.0853$ ($-0.77\%$ vs.\ $35/32$), excess $p=1.81\to 1.0000$; the less resolved low-$\Ca$ runs with $1.25$ are $9.8\%\text{--}15.5\%$ rest-contaminated; all $15$ states satisfy the elliptope bound; sheets down to $2.96\%$ of $\mu_{\mathrm{sph}}^{\mathrm{HS}}$. \\
\addlinespace[2pt]
Thm.~\ref{thm:5} & Wall-bounded frozen-sphere steady NS Newton--GMRES + single-sphere Couette + $L=4$ modal & $43$ main + $5$ Couette + $6$ $L=4$ modal ($H/a=8,12$) & Pyth.\ $\le 4.56\times 10^{-13}$; wall bal.\ $\le 6.92\times 10^{-6}$ ($p=2.91$); Einstein slope $2.36\text{--}2.38$ & Couette ($\phi=0.05$) $\mu_{\mathrm{St}}=1.1293\to 1.1334$; $L=4$ whole-cell modal $c_{\mathrm{mod}}^{\mathrm{full,St}}$ hits $77.7\%$ ($H/a=8$) and $89.8\%$ ($H/a=12$) of $c_{\mathrm{in}}^{\mathrm{full}}(4)$ (heuristic $L=6$ inscribed shell $96.5\%$ of cell); $c_{H^{-1}}\ge c_{\mathrm{mod}}^{\mathrm{full,St}}>c_{\mathrm{mod}}^{(1),\mathrm{St}}$ $6/6$. \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{Theorem~\ref{thm:1}: the Smoluchowski equation for pairs, and vesicles}
To test Theorem~\ref{thm:1}'s separation between smooth $C^2$ penetrable colloids (model~\textup{(b)}) and free-draining hard spheres (model~\textup{(c)}), we solve the whole-space $\mathbb{R}^3$ steady pair Smoluchowski PDE in irrotational uniaxial extensional flow ($\bE=\mathrm{diag}(-1/2,-1/2,1)$, unit-rate $\|\bE\|_{\mathrm{op}}/(2|\bE|^2)=1/3$ vs.\ simple-shear $1/2$---which becomes $1/4$ in~\eqref{eq:thm1_soft_pair} after pairing $N z_{\mathrm{int}}/2$---and $2|\hat{\bE}|^2=3$; reduced by axisymmetry to $(r,\theta)$ without directly simulating finite-$N$ periodic cells or hydrodynamically degenerate $N$-body mobilities, so these solves test the dilute free-draining reduction rather than the finite-$N$ periodic weak-form principle) on the truncated radial domain $r\in[r_{\min},R_{\max}]$ with $R_{\max}=20a$ and outer equilibrium Dirichlet condition $g(R_{\max},\theta)=e^{-U(R_{\max})/(k_B T)}$ via flux-conservative Scharfetter--Gummel finite volumes across $45$ sweep runs: $14$ P\'eclet numbers $\Pe\in[10^{-2},500]$ for (i)~a Cartesian-$C^3(\mathbb{R}^3)$ compactly supported quartic soft colloid $u(r)=4(1-(r/(3a))^2)_+^4\,k_B T$ ($r_c=3a$, exact $W_{\max}=\frac{27}{8}k_B T=3.375\,k_B T$) and (ii)~a penetrable Gaussian core $u(r)=4e^{-(r/1.5a)^2}\,k_B T$, plus $17$ runs up to $\Pe=5000$ for (iii)~free-draining hard spheres (baseline $420\times 180$ mesh). Because the advective contribution of the outermost cells (below $0.5\%$ of $\Delta\mu_{\mathrm{therm}}$ across all $45$ runs, peaking at $0.469\%$ for Gaussian and $0.364\%$ for quartic at $\Pe=100$) is an interior-cell diagnostic rather than the full outer-boundary entropy flux, we directly verify finite-domain convergence via a $9$-case domain-extension study that retains all radial faces inside $[r_{\min},20a]$ identically and appends $60$ outer cells to $R_{\max}=32a$ across low, intermediate, and high $\Pe$ for all three potentials: the maximum relative stress shift across all $9$ cases is $5.513\times 10^{-5}$ ($0.0055\%$; high-$\Pe$ stress shifts at $\Pe=500,5000$ are $\le 5.43\times 10^{-15}$: $5.42\times 10^{-15}$ quartic, $3.06\times 10^{-15}$ Gaussian, and $2.64\times 10^{-15}$ hard-sphere) and the maximum relative EPR shift is $2.959\times 10^{-4}$ ($0.030\%$).

As shown in Figure~\ref{fig:thm1}(a--b), both soft potentials exhibit clean $O(\Pe^{-2})$ thinning in agreement with~\eqref{eq:thm1_pe2_exact}--\eqref{eq:thm1_pe2_asymp} (using the computed \emph{a posteriori} per-run $g_{\max}(\Pe)$ for the plotted ceiling diagnostic: $g_{\max}(500)=1.008$ quartic and $1.004$ Gaussian, with sweep maxima $1.165$ and $1.102$). At $\Pe=500$, the $C^3$ quartic colloid thins by $4{,}261\times$ ($\Delta\mu_{\mathrm{therm}}/(\mu_0\phi^2)=0.9158\to 2.149\times 10^{-4}$), matching the exact high-$\Pe$ $O(\Pe^{-2})$ asymptote $\frac{4718592}{85085}\Pe^{-2}=2.218\times 10^{-4}$ to $96.89\%$ and sitting strictly beneath the sharper $C^1$ Cauchy--Schwarz $O(\Pe^{-2})$ ceiling~\eqref{eq:thm1_pe2_asymp} ($2.236\times 10^{-4}$, headroom $1.040\times$), the looser positive-part Laplacian ceiling ($2.887\times 10^{-4}$, headroom $1.343\times$), and the weaker uniaxial-adapted $C^1$ $O(\Pe^{-1})$ ceilings ($0.1364$, $635\times$ headroom, using $\|\bE\|_{\mathrm{op}}/(2|\bE|^2)=1/3$ instead of the simple-shear value $1/2$, that is, $1/6$ instead of $1/4$ in~\eqref{eq:thm1_soft_pair}; direct~\eqref{eq:thm1_soft_virial} virial ceiling $0.0536$, $250\times$ headroom; the relative difference between the entropy-production (EPR) and the stress estimator, below called identity error or EPR--stress error, is $\le 1.20\%$). Likewise, the Gaussian core thins by $8{,}774\times$ ($1.711\to 1.950\times 10^{-4}$), matching its exact asymptote $\frac{81\sqrt{2\pi}}{4}\Pe^{-2}=2.030\times 10^{-4}$ to $96.06\%$ beneath both the sharper Cauchy--Schwarz $O(\Pe^{-2})$ ceiling ($2.038\times 10^{-4}$, headroom $1.045\times$) and the positive-part Laplacian ceiling ($2.591\times 10^{-4}$, headroom $1.329\times$; identity error $\le 0.99\%$).

By contrast, free-draining hard spheres recover the exact Russel--Saville--Schowalter~\cite{RusselSavilleSchowalter1989} zero-shear limit at $\Pe=0.01$ ($2.3974$ vs.\ $\frac{12}{5}=2.4000$, $0.11\%$, identity error $9.4\times 10^{-6}$; across all three potentials $\le 3.66\times 10^{-4}$ for $\Pe\le 1$), while at high $\Pe$ their contact density grows linearly ($g(2a;\Pe=5000)/\Pe=0.3335$, within $0.06\%$ of the formal boundary-layer coefficient $1/3$), sustaining $\Delta\mu_{\mathrm{therm}}/(\mu_0\phi^2)=0.9396$ at $\Pe=500$. A mesh-refinement study with four grids ($210\times 90\to 420\times 180\to 630\times 270\to 840\times 360$) confirms convergence at both extremes: for hard spheres at $\Pe=5000$, the contact-stress estimator remains stable ($0.9252\to 0.9257\to 0.9258\to 0.9258$, $+0.22\%$ above the formal uniaxial plateau $\frac{8}{5\sqrt{3}}=0.9238$, Remark~\ref{rem:thm1}) while the EPR estimator of Eq.~\eqref{eq:thm1_partition} rises monotonically toward it ($0.8978\to 0.9110\to 0.9154\to 0.9176$, $99.33\%$ of $\frac{8}{5\sqrt{3}}$), cutting the EPR--stress discrepancy monotonically as $O(h)$ from $2.96\%$ to $1.58\%, 1.12\%,$ and $0.888\%$ (max sweep discrepancy $1.74\%$ at $\Pe=100$ on $420\times 180$); for the $C^3$ quartic colloid at $\Pe=500$, asymptote capture tightens monotonically from $95.67\%$ to $96.89\%, 97.22\%,$ and $97.36\%$, while the EPR--stress difference is non-monotone ($0.902\%\to 0.160\%\to 0.405\%\to 0.494\%$), indicating partial error cancellation on the $420\times 180$ mesh.

On primary colloidal vesicle curves \textbf{D5}~\cite{KolezakisAimeEdera2025,Edera2025Zenodo} (Figure~\ref{fig:thm1}(c)), normalizing each flow-curve point by the shear-rate-matched solvent ($\phi=0$) viscosity $\mu_0(\dot{\gamma})\in[0.8945,0.9459]\,\mathrm{mPa\cdot s}$ (mean $0.9230\,\mathrm{mPa\cdot s}$), we first checked the units of the deposited tables (the values for $\phi=0$ are stored in $\mathrm{mPa\cdot s}$, those for $\phi>0$ in $\mathrm{Pa\cdot s}$) against the deposited fits: all $56/56$ nonzero-$\phi$ converted points match the Carreau model $\eta_\infty+(\eta_0-\eta_\infty)[1+(\dot{\gamma}\tau)^2]^{(n-1)/2}$ with observed-to-model ratios in $[0.9687,1.0352]$ (median $|{\rm ratio}-1|=1.22\%$). There are two published calibrations of the volume fraction, and we use both. With the values in the Zenodo deposit ($\phi_{\mathrm{Zenodo}}\in[0.0407,0.4884]$), all $56/56$ nonzero-$\phi$ points exceed $\mu_{\mathrm{HS}}(\phi)$ with minimum ratio $1.266$ (rate-matched), $1.227$ (mean solvent), and $1.197$ (maximum solvent); with the values in Table~1 of the supplement of the article ($\phi_{\mathrm{ESI}}\in[0.045,0.54]$, computed from the weight fraction of the surfactant with the factor $4.46$), all $56/56$ points likewise exceed $\mu_{\mathrm{HS}}(\phi)$ with minimum ratio $1.253$ (rate-matched), $1.214$ (mean), and $1.185$ (maximum). All points sit below tabulated Carreau-fit $\mu_0^{\mathrm{coll}}$; because deformable vesicles are not rigid spheres and exhibit a slight $\mu_0^{\mathrm{coll}}$ drop ($2.87\to 2.71\,\mathrm{mPa\cdot s}$) between the two lowest concentrations, \textbf{D5} is a qualitative comparison and not a test of a theorem on rigid spheres.

\begin{figure}[!tp]
\centering
\includegraphics[width=\textwidth]{fig1_thm1_brownian.pdf}
\caption{\textbf{Theorem~\ref{thm:1}: Brownian particles.} \textbf{(a)}~Thermal viscosity of pairs in uniaxial extension from numerical solutions of the Smoluchowski equation, for hard spheres without hydrodynamic interactions (model~\textup{(c)}) and for two soft potentials, a compact quartic and a Gaussian (model~\textup{(b)}). Bounds~A and~B are the first and the second bound of order $\Pe^{-2}$ in~\eqref{eq:thm1_pe2_asymp}, evaluated with the computed $g_{\max}(\Pe)$ and shown for $\Pe\ge2$; at $\Pe=500$ they exceed the solutions by the factors $1.040$ and $1.343$ (quartic) and $1.045$ and $1.329$ (Gaussian). The dotted line is the pair bound~\eqref{eq:thm1_soft_pair} of order $\Pe^{-1}$ for the quartic potential, adapted to uniaxial extension. The value for hard spheres starts at $\frac{12}{5}$ and approaches the formal boundary-layer value $\frac{8}{5\sqrt{3}}\approx 0.9238$. \textbf{(b)}~Largest value of the pair distribution $g$: at contact of hard spheres it grows like $\Pe/3$, for the soft potentials it stays bounded. \textbf{(c)}~Vesicle suspensions, data set \textbf{D5}~\cite{KolezakisAimeEdera2025}, divided by $\mu_{\mathrm{HS}}(\phi)/\mu_0$ with the $\phi$ of the Zenodo deposit. The box gives the smallest ratio, and in brackets the smallest ratio with the $\phi$ of the supplement of the article.}
\label{fig:thm1}
\end{figure}

\subsection{Theorem~\ref{thm:2}: narrow gaps, slip, and periodic arrays}
Direct Gauss--Legendre quadrature of~\eqref{eq:thm2_compliance} across $\delta=h/a_{\mathrm{hm}}\in[10^{-4},0.5]$ (including moderate-gap samples $\delta=0.2,0.5$ in the plotted sweep) and $b/a\in\{0,10^{-3},10^{-2},10^{-1}\}$ (Figure~\ref{fig:thm2}(a)) confirms strict lower-bound validity against the exact equal-sphere bispherical series of Maude~\cite{Maude1961} (and related sphere--wall / stationary-sphere series~\cite{Brenner1961,CooleyONeill1969} for $b=0$; nonzero-slip curves are compared against thin-film Hocking asymptotes). Two explicit admissible lens profiles are used and labeled separately: (1)~the unified smooth-cutoff slip profile $P'(r)\propto -r(1-r^2/R_e^2)^2/[H_e(r)^2(H_e(r)+6\bar{b}_e)]$ (plotted in Figure~\ref{fig:thm2}(a--b)), which at $\delta=0.10,b=0$ yields $R_{\mathrm{lb}}=14.74$ ($21.10\%$ of Maude's twin-sphere series $69.87$) at $R_e=0.50a$ and $13.70$ ($19.61\%$) at $R_e=R_{\mathrm{disj}}(0.10)=0.4762a$, tightening to $99.54\%$ of Maude's series ($46957.5$ vs.\ $47175.6$) and $99.65\%$ of Reynolds ($47123.9$) at $\delta=10^{-4}$; and (2)~Theorem~\ref{thm:2}(iii)'s closed-form no-slip profile $P_e(r)=(H_e(r)^{-1}-H_e(R_e)^{-1})^2$ (used for the periodic $[110]$ floors in Table~\ref{tab:thm2_floors} below), which is tighter across the moderate radii $R_e\in\{R_{\mathrm{disj}}, 0.50a, 0.93a\}$ tested here (though not uniformly for extreme near-equator cutoffs such as $R_e=0.999a$ at $\delta=0.10$, where the smooth cutoff exceeds it): at $\delta=0.10$, it gives $R_{\mathrm{lb}}=17.49$ ($25.03\%$ of Maude) at $R_{\mathrm{disj}}$, $18.64$ ($26.67\%$) at $0.50a$, and $29.25$ ($41.86\%$) at $0.93a$; at $\delta=0.06$, $40.70$ ($39.38\%$ of Maude $103.35$) at $R_{\mathrm{disj}}=0.4854a$ (vs.\ $33.71$, $32.62\%$ for the smooth cutoff); and at $\delta=10^{-4}$ ($0.50a$), $99.75\%$ of Reynolds ($99.64\%$ of Maude). At equal slip $b/a=10^{-2}$ and $\delta=10^{-4}$, $R_{\mathrm{lb}}$ softens $61\times$ to $774.7$ ($91.2\%$ of Hocking's~\cite{Hocking1973} $849.7$); unequal-slip pairs using $z_{\mathrm{eff},e}$ capture $99.15\%$ of the finite-gap unequal-slip Poiseuille lubrication integral at $(b_1/a,b_2/a)=(0,0.01)$ ($12558.7$ vs.\ $12666.1$; i.e.\ $106.6\%$ of the leading $4\times$-reduced asymptotic pole $\frac{1}{4}\frac{3\pi}{2\delta}=11781.0$ because the finite-gap integral retains a positive $O(\ln)$ subleading term) and $92.29\%$ of the finite-gap logarithmic benchmark at $(0.005,0.02)$. Polydisperse pairs ($a_2/a_1\in\{1,2,5\}$) rise from $31.3\%,18.9\%,11.4\%$ of Reynolds at $\delta=0.10$ to $99.65\%,99.44\%,99.13\%$ at $\delta=10^{-4}$ (Figure~\ref{fig:thm2}(b)).

Globally via~\eqref{eq:thm2_network} on periodic SC, BCC, and FCC lattices (Figure~\ref{fig:thm2}(c), plotting the isotropic orientation average $\mu_{\mathrm{lb}}^{\mathrm{iso}}:=0.4\,\mu_{\mathrm{lb}}^{\mathrm{ext}}+0.6\,\mu_{\mathrm{lb}}^{\mathrm{simple}}$ using the smooth-cutoff profile at $R_e=0.50a$, which strictly satisfies \textup{\textbf{(H-disj)}} on equal-gap SC, BCC, and FCC lattices), the two cubic shear moduli behave distinctly: along cubic axes, SC has $\mu_{\mathrm{lb}}^{\mathrm{simple}}\equiv 0$ while BCC has $\mu_{\mathrm{lb}}^{\mathrm{ext}}\equiv 0$. At $\delta=10^{-4}$ ($b=0$), all three lattices recover $99.64\%$ of Nunan--Keller's~\cite{NunanKeller1984} leading close-packing singular asymptotic coefficients ($R_e=0.50a$ and $R_{\mathrm{disj}}(10^{-4})=0.49998a$ agree to $0.00002\%$; note that a vanishing leading $1/\delta$ coefficient along a cubic shear mode does not imply vanishing full continuum viscosity): SC $(\mu_{\mathrm{ext}},\mu_{\mathrm{simple}},\mu_{\mathrm{iso}})=(11738.8, 0.0, 4695.5)$, BCC $(0.0, 13554.8, 8132.9)$, and FCC $(8300.6, 16601.1, 13280.9)$ (slip $b/a=10^{-2}$ lowers FCC $\mu_{\mathrm{iso}}$ to $219.1$). At moderate gap $\delta=0.10$, however, the $R_e=0.50a$ lattice floors ($29.80\%$ of Nunan--Keller) sit \emph{below} $\mu_{\mathrm{HS}}(\phi)$: SC $\mu_{\mathrm{iso}}=1.404$ ($\mu_{\mathrm{ext}}=3.510, \mu_{\mathrm{simple}}=0$) vs.\ $\mu_{\mathrm{HS}}=3.065$, BCC $2.432$ ($0, 4.054$) vs.\ $4.561$, and FCC $3.972$ ($2.482, 4.965$) vs.\ $5.438$ (at the general-packing radius $R_e=R_{\mathrm{disj}}(0.10)=0.4762a$, these $\delta=0.10$ floors are $7.05\%$ lower: $1.305$, $2.261$, and $3.691$, or $27.70\%$ of Nunan--Keller); on a $4$-sphere isolated-dimer array, $\mathrm{rank}(\bB)=2, \dim\ker\bB=0$, so $\mu_{\mathrm{lb}}=0$.

To illustrate Theorem~\ref{thm:2}'s linear-algebraic self-stress criterion $\bd(\bE)\notin\mathrm{range}(\bB^\top)$ and one-sided sufficiency count on non-lattice geometries as finite-size illustrations (all disordered samples use $N=60$ spheres without claiming a thermodynamic-limit system-size scaling or universal coordination transition), we examine the periodic two-sphere kinked chain, the $3$-vertex, $6$-edge periodic winding-triangle all-subnetworks non-converse ($\mathrm{rank}(\bB)=5$, $\dim\ker\bB=1$, equilibrium residual $6.96\times 10^{-16}$, and strictly positive floor $\mu_{\mathrm{lb}}/\mu_0=8.365\times 10^{-6}$ despite $|\mathcal{E}(S)|\le 3|S|-3$ for every subset $S$), $20$ deterministic 3D periodic $60$-sphere disordered packings ($5$ independent sample indices s0--s4 with different random seeds across $\phi\in\{0.40,0.50,0.55,0.60\}$), $2$ polydisperse rattler-insertion controls, finite-grid admissible-cutoff searches on all $20$ packings, and $3$ wider-gap packing-protocol sensitivity runs at the exact automatic disjointness radius $R_{\mathrm{disj}}(\max_e h_e)$ using the smooth-cutoff profile $P'(r)\propto -r(1-r^2/R_e^2)^2/[H_e(r)^2(H_e(r)+6\bar{b}_e)]$ ($48$ cases; we record both the topological $2$-core of the graph and the stressed spheres, that is, the spheres incident to edges with $|f_e^*|>10^{-10}$). Each $60$-sphere baseline configuration is generated from random positions by a momentum-damped relaxation of soft harmonic spheres (fixed learning rate $\mathrm{lr}=0.14$, momentum $0.85$, velocity reset whenever $\mathbf{V}\cdot\nabla E>0$; $1200$ steps baseline, $2000$ steps for the wider-gap sensitivity sweep) in cubic periodic $[0,L)^3$ ($a=1$) with repulsive diameter $2a(1+\frac{1}{2}h_{\mathrm{target}}/a)$ targeting minimum surface gap $h_{\mathrm{target}}=10^{-3}a$ (placing $76.3\%\text{--}85.3\%$ of tight $h\le 0.05a$ bonds at $\phi=0.60$ within $\le 1.1\,h_{\mathrm{target}}$). On the two-sphere $x$-winding chain ($\phi=0.1277$, $h_{\mathrm{cut}}/a=0.05$, $R_{\mathrm{disj}}/a=0.4878$) under uniaxial strain $\bE=\mathrm{diag}(1,-\frac{1}{2},-\frac{1}{2})$, straight alignment gives $\dim\ker\bB=1$ and $\mu_{\mathrm{lb}}/\mu_0=1.9255$, whereas a $1\%$ transverse offset collapses $\dim\ker\bB=0$ and $\mu_{\mathrm{lb}}/\mu_0=0$ despite 1D percolation.

In the $20$ disordered $60$-sphere samples (all $20$ networks percolate in three directions), restricting the interaction graph to tight fixed cutoffs---$\phi=0.40$ ($h_{\mathrm{cut}}/a=0.20$, $|\mathcal{E}|\in[116,141]$, $z\in[3.867,4.700]$, $z_{2\text{-core}}\in[3.965,4.700]$), $\phi=0.50$ ($h_{\mathrm{cut}}/a=0.10$, $|\mathcal{E}|\in[128,152]$, $z\in[4.267,5.067]$, $z_{2\text{-core}}\in[4.379,5.067]$), and $\phi=0.55$ ($h_{\mathrm{cut}}/a=0.05$, $|\mathcal{E}|\in[145,160]$, $z\in[4.833,5.333]$, $z_{2\text{-core}}\in[4.833,5.333]$)---yields $\mathrm{rank}(\bB)=|\mathcal{E}|$, $\dim\ker\bB=0$, zero stressed spheres, and $\mu_{\mathrm{lb}}/\mu_0=0$ on all $15/15$ $\phi\le 0.55$ samples (confirming that membership in the topological $2$-core does not imply a nonzero self-stress). By contrast, all $5/5$ $\phi=0.60$ samples ($h_{\mathrm{cut}}/a=0.05$, $\min_e h_e/a\ge 7.55\times 10^{-4}$, $|\mathcal{E}|\in[184,198]>3N-3=177$, $z=z_{2\text{-core}}\in[6.133,6.600]$, with $58\text{--}60$ of $60$ spheres in the stressed support: $60, 58, 59, 58, 60$ for s0--s4; in the search over cutoffs described below, all $60$ spheres are stressed at $\phi=0.55$ and $0.60$, and $58\text{--}60$ at $\phi=0.40$ and $0.50$) satisfy the one-sided sufficiency bound, yielding $\mathrm{rank}(\bB)=177$, $\dim\ker\bB\in[7,21]$, and strictly positive simple-shear lower bounds $\mu_{\mathrm{lb}}/\mu_0\in[10.189,47.263]$ (mean $28.327$, equilibrium residuals $\|\bB\bfvec^*\|/\|\bfvec^*\|\le 2.48\times 10^{-15}$); in particular, sample~s0 ($|\mathcal{E}|=193$, $z=z_{2\text{-core}}=6.433$, $\max_e h_e/a=0.0433$, $R_{\mathrm{disj}}(\max_e h_e)/a=0.4894$) gives $\dim\ker\bB=16$ and $\mu_{\mathrm{lb}}/\mu_0=44.878$ in simple shear ($32.128$ in uniaxial extension). Scanning the $9$-point finite admissible cutoff grid $h_{\mathrm{cut}}/a\in\{0.05,0.10,0.15,0.20,0.25,0.30,0.40,0.50,0.60\}<2(\sqrt{2}-1)\approx 0.828$ (screened with $32$-point quadrature and re-evaluated at $128$-point quadrature for the winning candidate, always using the exact automatic $R_{\mathrm{disj}}(\max_e h_e)$ for the realized maximum active gap---a finite candidate search rather than a continuous global optimization) demonstrates that the vanishing at $\phi\le 0.55$ was strictly an artifact of tight cutoffs: all $20/20$ packings achieve $\dim\ker\bB>0$ and $\mu_{\mathrm{lb}}/\mu_0>0$, with $\phi=0.40$ giving $h_{\mathrm{cut}}^*/a\in\{0.50,0.60\}$, $\dim\ker\bB\in[12,31]$, $\mu_{\mathrm{lb}}/\mu_0\in[0.0013,0.0223]$ (mean $0.0077$); $\phi=0.50$ giving $h_{\mathrm{cut}}^*/a\in\{0.30,0.40\}$, $\dim\ker\bB\in[18,50]$, $\mu_{\mathrm{lb}}/\mu_0\in[0.2484,0.7141]$ (mean $0.4763$); $\phi=0.55$ giving $h_{\mathrm{cut}}^*/a\in\{0.25,0.30\}$, $\dim\ker\bB\in[39,55]$, $\mu_{\mathrm{lb}}/\mu_0\in[1.305,4.641]$ (mean $3.138$), where $4/5$ samples exceed $(1-\phi)^{-1}=2.222$ and $2/5$ samples already exceed $\mu_{\mathrm{HS}}(0.55)=4.056$ ($4.396$ on s0 and $4.641$ on s2 at $h_{\mathrm{cut}}/a=0.25$); and $\phi=0.60$ rising to $h_{\mathrm{cut}}^*/a\in\{0.20,0.25\}$, $\dim\ker\bB\in[52,72]$, $\mu_{\mathrm{lb}}/\mu_0\in[19.430,55.420]$ (mean $35.888$, $4.09$ to $11.67$ times $\mu_{\mathrm{HS}}(0.60)$, which is $4.750$; all $60$ spheres stressed). Furthermore, varying the damped-harmonic target gap on $\phi=0.60$ sample~s0 across $h_{\mathrm{target}}/a\in\{10^{-3},5\times 10^{-3},10^{-2},2\times 10^{-2}\}$ confirms that the super-Hashin--Shtrikman floor is not an artifact of $h_{\mathrm{target}}=10^{-3}a$: at the grid-selected $h_{\mathrm{cut}}^*$, $\mu_{\mathrm{lb}}/\mu_0$ shifts from $49.159$ ($h_{\mathrm{target}}=10^{-3}a$, $\min h/a=7.96\times 10^{-4}$, $85.0\%\le 1.1\,h_{\mathrm{target}}$) to $18.100$ ($5\times 10^{-3}a$, $\min h/a=5.00\times 10^{-3}$, $83.7\%$, $3.81\times\mu_{\mathrm{HS}}$), $12.250$ ($10^{-2}a$, $\min h/a=8.32\times 10^{-3}$, $87.2\%$, $2.58\times\mu_{\mathrm{HS}}$), and $8.363$ even at a $20\times$ wider target gap $2\times 10^{-2}a$ ($\min h/a=1.97\times 10^{-2}$, $88.8\%$, still $1.76\times\mu_{\mathrm{HS}}$, all $60$ spheres stressed). Directly illustrating that global $|\mathcal{E}|>3N-3$ is not necessary, placing $10$ or $100$ small non-overlapping spheres (radius $0.02a$) into voids strictly outside all active gap-lens capsules of sample~s0 preserves \textup{\textbf{(H-disj)}} while dropping global coordination below $6$ ($N=70, z=5.514$ and $N=160, z=2.413$, $|\mathcal{E}|=193<3N-3$), yet leaves the $60$-sphere stressed support ($z_{2\text{-core}}=6.433$), $\dim\ker\bB=16$, and $\mu_{\mathrm{lb}}/\mu_0=44.878$ identically unchanged.

To test~\eqref{eq:thm2_network} against full 3D Stokes PDEs with explicit spatial-convergence control, we run triply-periodic cubic ($L=1$) staggered-grid solves representing rigid spheres via discrete staggered indicator masks (discrete stresslet--dissipation identity $\le 5.27\times 10^{-13}$). At $192^3$ ($\ge 3.95$ grid cells across $\delta=0.06$), we compare a self-stressed $[110]$ network ($4$ edges, $\dim\ker\bB=2$) against a $[111]$ geometry modeled by its nearest-neighbor $1$-edge dimer graph ($\dim\ker\bB=0$, $\mu_{\mathrm{lb}}=0$; adding the three wider-gap admissible periodic images at $h_{\max}/a\approx 0.409$, $R_{\mathrm{disj}}/a\approx 0.344$ for $\delta=0.06$ gives a tiny positive $4$-edge floor $\mu_{\mathrm{lb}}/\mu_0=0.0085$, still $\ll(1-\phi)^{-1}$ and $339\times$ below $\mu_{\mathrm{St}}=2.8731$) across all five gaps $\delta\in\{0.40,0.25,0.15,0.10,0.06\}$ (Table~\ref{tab:thm2_floors}). Table~\ref{tab:thm2_floors} makes the finite-gap crossover explicit: because Theorem~\ref{thm:2} places stress support exclusively inside the narrow gap lenses, $\mu_{\mathrm{lb}}^{\mathrm{disj}}$ is sub-trivial (below the bare solvent viscosity at $\delta\ge 0.25$, and below $(1-\phi)^{-1}$ at $\delta=0.15$), crossing above both $(1-\phi)^{-1}$ and $\mu_{\mathrm{HS}}$ between $\delta=0.15$ and $\delta=0.10$ (so for no-slip rigid inclusions $b=0$ the practical combined floor is $\max\{\mu_{\mathrm{lb}}^{\mathrm{disj}},\mu_0(1-\phi)^{-1}\}$, whereas for general Navier slip $b_i>0$ Eq.~\eqref{eq:thm2_network} stands as the general-slip lower bound without $(1-\phi)^{-1}$); at $\delta=0.06$ ($\phi=0.3388$, $R_{\mathrm{disj}}=0.4854a$), $[110]$ reaches $\mu_{\mathrm{St}}=13.6114$ vs.\ $[111]$ $2.8731$ ($4.74\times$ contrast), with $\mu_{\mathrm{lb}}^{\mathrm{disj}}=6.9851$ ($3.06$ times $\mu_{\mathrm{HS}}$, which is $2.2812$; $51.32\%$ of $192^3$ dissipation).

\begin{table}[tbp]
\centering
\caption{Theorem~\ref{thm:2} $[110]$ periodic-network floor $\mu_{\mathrm{lb}}^{\mathrm{disj}}$ (Theorem~\ref{thm:2}(iii) no-slip profile at $R_{\mathrm{disj}}$) versus $192^3$ 3D Stokes $\mu_{\mathrm{St}}$, trivial floor $(1-\phi)^{-1}$, and $\mu_{\mathrm{HS}}(\phi)$ across all five tested gaps; here $\phi_d$ denotes the $192^3$ staggered-grid voxelized volume fraction (agreeing with continuum $2\cdot\frac{4}{3}\pi a^3$ within $\le 6.0\times 10^{-5}$). The crossover above $(1-\phi)^{-1}$ and $\mu_{\mathrm{HS}}$ occurs between $\delta=0.15$ and $\delta=0.10$.}
\label{tab:thm2_floors}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$\delta$ & $\phi_d$ & $R_{\mathrm{disj}}/a$ & $\mu_{\mathrm{St}}$ ($192^3$) & $\mu_{\mathrm{lb}}^{\mathrm{disj}}$ & $(1-\phi_d)^{-1}$ & $\mu_{\mathrm{HS}}$ & $\max\{\mu_{\mathrm{lb}}^{\mathrm{disj}},(1-\phi_d)^{-1}\}$ & $\mu_{\mathrm{lb}}^{\mathrm{disj}}/\mu_{\mathrm{St}}$ \\
\midrule
$0.40$ & $0.2142$ & $0.3500$ & $2.6590$ & $0.0506$ & $1.2726$ & $1.6815$ & $1.2726$ & $1.90\%$ \\
$0.25$ & $0.2600$ & $0.4441$ & $3.9285$ & $0.3829$ & $1.3514$ & $1.8784$ & $1.3514$ & $9.75\%$ \\
$0.15$ & $0.2980$ & $0.4651$ & $6.1364$ & $1.3152$ & $1.4245$ & $2.0612$ & $1.4245$ & $21.43\%$ \\
$0.10$ & $0.3198$ & $0.4762$ & $8.7684$ & $2.9441$ & $1.4701$ & $2.1753$ & $2.9441$ & $33.58\%$ \\
$0.06$ & $0.3388$ & $0.4854$ & $13.6114$ & $6.9851$ & $1.5125$ & $2.2812$ & $6.9851$ & $51.32\%$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Multi-grid Richardson sensitivity and 3D Navier-slip check.}
Because staircase voxelization converges slowly in $h$, we perform a 6-grid refinement ($64^3$, $96^3$, $128^3$, $160^3$, $192^3$, $256^3$; $1.32\to 5.27$ gap cells at $\delta=0.06$): for $[110]$ at $\delta=0.06$, $\mu_{\mathrm{St}}$ increases monotonically as $11.1840\to 12.2014\to 12.8617\to 13.2917\to 13.6114\to 13.9814$ ($49.96\%$ capture at $256^3$). Evaluating power-law Richardson extrapolations from all $10$ triples of grids $n_1<n_2<n_3$ (cells per side) with $n_1\ge 96$, the extrapolated continuum limit spans $\mu_\infty=14.77\text{--}17.23$ with empirical orders $p=0.46\text{--}1.33$, giving a $n_1\ge 96$ \emph{extrapolation-model capture range of $40.5\%\text{--}47.3\%$} and a $5.04\text{--}5.88\times$ percolation contrast over $[111]$'s finest-triple $(128,192,256)$ limit $\mu_\infty=2.932$ ($p=0.969$, $2.8448\to 2.8874$; all four $[111]$ triples down to $64^3$, $2.7676\to 2.8874$, span $2.932\text{--}2.944$, widening the contrast range slightly to $5.02\text{--}5.88\times$, while leaving the $[110]$ capture range unaffected); including all $20$ triples down to the coarse $1.32$-cell $64^3$ grid widens the sensitivity range to $p=0.26\text{--}1.33$, $\mu_\infty=14.77\text{--}21.49$, and capture $32.5\%\text{--}47.3\%$ (while the $6$ finest-grid triples obeying both $n_1\ge 96$ and $n_3=256$ span $p=0.73\text{--}1.33$, $\mu_\infty=14.77\text{--}15.67$, capture $44.6\%\text{--}47.3\%$). The scatter in $p$ indicates the grids are not yet in a common asymptotic discretization regime, so these ranges quantify model sensitivity rather than a rigorous continuum confidence interval, while the lower bound $\mu_{\mathrm{lb}}^{\mathrm{disj}}=6.9851$ remains strictly valid.

At $\delta=0.10$, $[110]$ converges across $64^3\to 256^3$ ($2.15\to 8.62$ gap cells) as $7.6987\to 8.1690\to 8.4857\to 8.6523\to 8.7684\to 8.9251$; the $10$ $n_1\ge 96$ triples span $p=0.67\text{--}1.51$ and $\mu_\infty=9.07\text{--}9.67$ (capture $30.5\%\text{--}32.5\%$ vs.\ $\mu_{\mathrm{lb}}^{\mathrm{disj}}=2.9441$; all $20$ triples down to $64^3$ span $p=0.15\text{--}1.51$, $\mu_\infty=9.07\text{--}15.65$, capture $18.8\%\text{--}32.5\%$). Complementarily, $6$ wall-bounded single-grid $128^3$ $45^\circ$-chain solves at $\phi=0.0671$ on a rectangular unit-volume box ($L_y=0.7641, L_x=L_z=1.1440$ at $\delta=0.15$; $L_y=0.7370, L_x=L_z=1.1649$ at $\delta=0.10$) using a $2\max(\Delta x,\Delta y,\Delta z)$ \emph{particle-interior} diffuse-shell tangential Helmholtz--Hodge Navier-slip surrogate ($a-w\le r\le a$, with fixed-grid compliance weight $c_t=b\,w/\mu_0$, $w=2\max(\Delta x,\Delta y,\Delta z)$, integrated against the discrete volume inner product so solid shells remain geometrically disjoint across positive fluid gaps while the nonlocal Helmholtz projection mediates gap interaction; residual $\le 9.95\times 10^{-11}$, without multi-grid refinement) provide strictly a fixed-grid SPSD qualitative consistency check of monotonic slip softening rather than a continuum-consistent Navier-slip discretization: at $\delta=0.15$ ($h/\Delta x=3.36$, $h/\Delta y=5.03$, $h/V^{1/3}\cdot 128=3.84$ cells), $\mu_{\mathrm{tot}}$ drops from $1.4651$ ($b=0$) to $1.3842$ ($b/a=0.05$) and $1.3579$ ($b/a=0.20$, $-23.0\%$ excess); at $\delta=0.10$ ($h/\Delta x=2.20$, $h/\Delta y=3.47$, mean $2.56$ cells), from $1.5660$ to $1.4532$ and $1.4198$ ($-25.8\%$ excess). Accordingly, this single-grid particle-interior diffuse-shell surrogate does not independently validate continuum sharp-interface Navier slip or thin-gap lubrication confinement; quantitative slip verification rests on the exact axisymmetric dual quadratures.

\begin{figure}[!tp]
\centering
\includegraphics[width=\textwidth]{fig2_thm2_lubrication.pdf}
\caption{\textbf{Theorem~\ref{thm:2}: narrow gaps and slip.} \textbf{(a)}~Lower bound $R_{\mathrm{lb}}/(\mu_0a_{\mathrm{hm}})$ for the resistance of one gap between equal spheres, with the profile $P'(r)\propto-r(1-r^2/R_e^2)^2/[H_e(r)^2(H_e(r)+6b)]$, for four slip lengths $b$; $\delta=h/a_{\mathrm{hm}}$ is the scaled gap width. Without slip it reaches $21.1\%$ of Maude's exact value~\cite{Maude1961} at $\delta=0.10$ and $99.54\%$ at $\delta=10^{-4}$. The dashed lines are Hocking's thin-film formula for the same slip lengths. \textbf{(b)}~The bound divided by Reynolds' leading term, for three ratios of the radii ($11.4\%$ to $31.3\%$ at $\delta=0.10$, $99.13\%$ to $99.65\%$ at $\delta=10^{-4}$). \textbf{(c)}~Lower bounds~\eqref{eq:thm2_network} for simple cubic (SC), body-centered (BCC) and face-centered (FCC) lattices, averaged over orientations, without slip (solid) and with $b/a=0.01$ (dashed), and the asymptotic formula of Nunan and Keller~\cite{NunanKeller1984} (dotted). Inset: numerical Stokes viscosity of the $[110]$ array on six grids at $\delta=0.06$ and $\delta=0.10$, the ranges of its extrapolation from three grids of at least $96^3$ points, and the bounds $\mu_{\mathrm{lb}}^{\mathrm{disj}}=6.99$ and $2.94$ of Theorem~\ref{thm:2}.}
\label{fig:thm2}
\end{figure}

\subsection{Theorem~\ref{thm:3}: drops, flat layers, and magma analogs}
To test Theorem~\ref{thm:3}'s orthogonal splitting, $\lambda=1$ elliptope, and planar-lamella Reuss escape without Cahn--Hilliard mobility dissipation ($\mathcal{D}_{\mathrm{CH}}\equiv 0$) or boundary-taper artifacts, we solve the triply-periodic 3D \emph{diffuse-interface (Korteweg phase-field)} two-phase Stokes--capillary system on $[0,L)^3$ for the phase field $c$, with $\mathbf{K}:=\sigma_{\mathrm{CH}}\varepsilon\nabla c\otimes\nabla c$, chemical potential $\mu_{\mathrm{CH}}$ and periodic velocity part $\bu'$, across $42$ main runs plus $9$ rest-sphere sensitivity runs and $18$ resolved $\varepsilon/\Delta x=1.80$ Taylor runs in three groups (Figure~\ref{fig:thm3}(a--b)). Five distinct interface widths are used---$\varepsilon/\Delta x=1.50$ for variable-$\lambda$ ellipsoid convergence, $\varepsilon/\Delta x=1.25$ and $1.80$ for Taylor/equal-$\lambda$ ellipsoids, $\varepsilon/\Delta x=2.00$ (alongside $1.25,1.80$) for the rest-sphere discretization-floor sweep, and $\varepsilon/\Delta x=0.70$ for planar sheets---and zero Cahn--Hilliard mobility removes mobility dissipation while retaining finite diffuse width, so these solves provide discrete diffuse-model consistency checks rather than sharp-interface free-boundary PDE convergence:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Orthogonality and grid convergence ($9$ runs, $64^3\text{--}128^3$, $\varepsilon/\Delta x=1.50$, $\lambda\in\{0.1,1.0,5.0\}$, $\phi\approx 0.076$):} On a tilted deformed ellipsoid with prescribed nonstationary surface energy, orthogonality in the viscous strain-energy inner product holds to $\le 6.37\times 10^{-18}$ and splitting to $\le 2.35\times 10^{-16}$ (algebraic solver checks); raw partition differences $|\mu_{\mathrm{eff,stress}}-\mu_{\mathrm{eff,partition}}|$ reach $0.03821$ (matching $W_f\le 0.03821$, physically consistent with nonstationary surface energy), while the relative discrete Korteweg force-work partition diagnostic $|\mu_{\mathrm{eff,stress}}-\mu_{\mathrm{eff,partition}}-W_f|/\mu_{\mathrm{eff,stress}}$ falls $7.6\text{--}7.7\times$ from $64^3$ to $128^3$ ($\le 4.13\times 10^{-7}$, absolute residual $\le 3.90\times 10^{-7}$; distinct from discrete free-energy stationarity $\dot{F}_h$), $9/9$ runs pass the combined-phase bound~\eqref{eq:thm3_all_lambda}, and $96^3\to 128^3$ shifts are $\le 0.45\%$ in $\mu_{\mathrm{visc}}$ and $\le 0.40\%$ in $\Delta\mu_\gamma$.
\item \emph{Prescribed-ellipsoid inverse stress-partition consistency, rest-sphere sensitivity, and elliptope ($15$ inverse-fit main + $9$ rest-sphere + $18$ $\varepsilon/\Delta x=1.80$ Taylor runs, $\lambda=1$, baseline $\phi\approx 0.05$, $\varepsilon/\Delta x=1.25$):} We explicitly separate four diffuse-interface observables: (i)~the diffuse Korteweg orientation-tensor trace $\gamma Q_{\mathrm{tr}}:=\sigma_{\mathrm{CH}}\varepsilon\langle|\nabla c|^2\rangle=\tr(\bM_{\mathrm{diff}})$ (where $\sigma_{\mathrm{CH}}=\frac{3}{2\sqrt{2}}\gamma$, normalizing the elliptope axis in Figure~\ref{fig:thm3}(a)), (ii)~the Cahn--Hilliard diffuse free energy $F_{\mathrm{CH}}:=\sigma_{\mathrm{CH}}\langle\frac{\varepsilon}{2}|\nabla c|^2+\frac{1}{4\varepsilon}(c^2-1)^2\rangle$ (equaling $\gamma Q_{\mathrm{tr}}$ at 1D $\tanh$ equilibrium), (iii)~the advective Korteweg force work $W_f:=-\langle\bfvec_{\mathrm{cap}}\cdot\bu\rangle$ (whose continuum identification with $-\sigma_{\mathrm{CH}}\varepsilon\langle(\nabla c\otimes\nabla c):\be(\bu)\rangle=\dot{F}_{\mathrm{CH}}^{\mathrm{adv}}=\frac{1}{2}\frac{\mathrm{d}}{\mathrm{d}t}(\gamma Q_{\mathrm{tr}})$ requires the periodic affine-shear seam term from integrating $\nabla\cdot\mathbf{K}$ against non-periodic $\bE\bx$ to vanish), and (iv)~the discrete co-moving Cahn--Hilliard free-energy differential $\dot{F}_h:=-\langle\mathbf{K}\rangle:\bE-\langle\mu_{\mathrm{CH}}\,\bu'\cdot\nabla_h c\rangle$ on the collocation Fourier grid. Below, $D$ is Taylor's deformation parameter of the ellipsoid, $\theta$ its tilt angle, $\Ca_{\mathrm{nom}}$ the capillary number that prescribes the shape, $\Ca^*$ the capillary number computed with $\gamma_*$, and the argument $(1)$ means $\gamma=1$. Prescribing the small-$\Ca$ target geometry $D_{\mathrm{geom}}=\frac{35}{32}\Ca_{\mathrm{nom}}$ (so the comparison with Taylor's $35/32$ ratio is an inverse consistency check on a prescribed shape rather than a free-boundary shape prediction), the solver computes $\gamma_*(\Gamma)$ inversely on all $33$ prescribed-ellipsoid inverse-fit runs (the $18$ primary $\varepsilon/\Delta x=1.80$ Taylor runs and $15$ less resolved $\varepsilon/\Delta x=1.25$ runs) by imposing the discrete \emph{stress-power partition} $\gamma_*=[(\mu_{\mathrm{eff,stress}}(1)-\mu_{\mathrm{visc}})2|\bE|^2]/\mathcal{D}_\gamma(1)$ (achieving $|\mu_{\mathrm{eff,partition}}-\mu_{\mathrm{eff,stress}}|\le 2.00\times 10^{-15}$ on the $18$ primary runs and $\le 2.67\times 10^{-15}$, max $2.665\times 10^{-15}$, across the $15$ less resolved runs), and then evaluates the companion discrete Korteweg force-work diagnostic $W_f$ ($|W_f|\le 1.35\times 10^{-7}$ on the $18$ primary runs and $\le 2.23\times 10^{-6}$ on the $15$ less resolved runs). Because both the inverse stress-power partition check and $W_f$ share the exact same discrete Stokes operator and velocity solution, they serve as useful internal consistency diagnostics rather than mathematically independent physical validations. Moreover, because the affine shear $\bE\bx$ is non-periodic and collocation FFT differentiation lacks an exact discrete product rule, $\dot{F}_h$ differs materially from $W_f$ at finite grid resolution (for the $64^3$ $\Ca_{\mathrm{nom}}=0.02$ case: $W_f=-1.948\times 10^{-6}$ whereas $\dot{F}_h=+7.079\times 10^{-3}$ under skew-symmetric real-FFT Nyquist zeroing and $+7.105\times 10^{-3}$ under the full wavenumber Laplacian, i.e.\ $8.93\%$ of $\mathcal{D}_\gamma=0.07927$); hence this inverse-$\gamma_*$ suite validates discrete Korteweg stress-partition and force-work consistency (leaving an $O(\varepsilon^2)$ diffuse-vs.-sharp offset, nonzero pointwise $v_n$, and nonzero discrete $\dot{F}_h$) rather than discrete free-energy stationarity or a free-boundary steady-shape PDE solve.

\emph{Primary Taylor benchmark ($\varepsilon/\Delta x=1.80$) vs.\ rest-sphere anisotropy growth and contaminated $\varepsilon/\Delta x=1.25$ suite:} A series of $9$ runs with spheres at rest ($\phi_{\mathrm{target}}=0.05$, $\gamma=1$, $\dot{\gamma}=0$ across $64^3$, $96^3$, $128^3$ and $\varepsilon/\Delta x\in\{1.25,1.8,2.0\}$) reveals an essential diffuse-interface discretization trend: at every fixed $\varepsilon/\Delta x$, spurious rest-sphere dissipation \emph{grows} with grid refinement $N=64\to 96\to 128$ roughly as $N^{0.72\text{--}0.76}$ (overall power-law exponents $0.762, 0.732, 0.715$ for $\varepsilon/\Delta x=1.25, 1.80, 2.00$, because $\varepsilon\propto N^{-1}$ sharpens the interface faster than interface volume shrinks): from $7.21\times 10^{-5}\to 9.75\times 10^{-5}\to 1.223\times 10^{-4}$ at $\varepsilon/\Delta x=1.25$, versus $1.24\times 10^{-7}\to 1.66\times 10^{-7}\to 2.066\times 10^{-7}$ at $\varepsilon/\Delta x=1.80$ ($580\text{--}592\times$ smaller) and $1.11\times 10^{-8}\to 1.47\times 10^{-8}\to 1.820\times 10^{-8}$ at $\varepsilon/\Delta x=2.00$ ($6{,}505\text{--}6{,}724\times$ smaller). Scaling the unit-tension rest dissipation by $\gamma_*^2$ shows that in the less resolved $\varepsilon/\Delta x=1.25$ Taylor suite ($\phi\approx 0.05$), rest-sphere grid anisotropy contaminates $\Ca_{\mathrm{nom}}=0.02$ by $9.75\%, 12.72\%,$ and $15.45\%$ of $\Delta\mu_\gamma$ on $64^3, 96^3,$ and $128^3$ (and $1.69\%\to 2.81\%$ at $\Ca_{\mathrm{nom}}=0.05$, $0.43\%\to 0.72\%$ at $\Ca_{\mathrm{nom}}=0.10$), explaining why that $\varepsilon/\Delta x=1.25$ suite fails to converge and drifts away from unity at $\Ca_{\mathrm{nom}}=0.02$ ($\Delta\mu_\gamma/(1.75\phi)=0.8744\to 0.8601\to 0.8386$, $D/\Ca^*=0.9906\to 0.9557\to 0.9253$; while $\Ca_{\mathrm{nom}}=0.10$ reaches $0.9774$ vs.\ Taylor and $0.9428$ vs.\ Oldroyd).

Accordingly, we treat the $18$-run $\varepsilon/\Delta x=1.80$ suite ($\phi\in\{0.01,0.05\}$, $64^3\to 96^3\to 128^3$)---where estimated rest-sphere contamination stays $\le 0.031\%$ at $\phi=0.05,\Ca_{\mathrm{nom}}=0.02$ ($0.0187\%\to 0.0246\%\to 0.0304\%$)---as the primary Taylor benchmark (plotted in Figure~\ref{fig:thm3}(a)) and do not use the runs with $\varepsilon/\Delta x=1.25$ at low $\Ca$ for this comparison. At $\varepsilon/\Delta x=1.80$, all six $(\phi,\Ca_{\mathrm{nom}})$ cases converge monotonically across $64^3\to 96^3\to 128^3$: at $\phi=0.05,\Ca_{\mathrm{nom}}=0.02$, $\Delta\mu_\gamma/(1.75\phi)=0.9381\to 0.9611\to 0.9689$ and $D/\Ca^*=1.1025\to 1.0859\to 1.0793$; at dilute $\phi=0.01,\Ca_{\mathrm{nom}}=0.02$, $D/\Ca^*=1.1704\to 1.1297\to 1.1133$ and $\Delta\mu_\gamma/(1.75\phi)=0.8783\to 0.9416\to 0.9653$. Fitting the three-grid empirical convergence order $p$ directly from $(64^3,96^3,128^3)$ yields observed orders $p\in[1.58,1.69]$ for $D/\Ca^*$ across all six cases (below $2$), giving at $\phi=0.01,\Ca_{\mathrm{nom}}=0.02$ an empirical order $p=1.61$ ($1.606$) and Richardson extrapolation $D/\Ca^*\to 1.0853$ ($-0.77\%$ from $35/32=1.09375$; compared with $1.0922$, $-0.14\%$, under assumed $O(h^2)$ two-grid extrapolation from $(96^3,128^3)$, and $-0.67\%$ / $-0.41\%$ at $\Ca_{\mathrm{nom}}=0.05, 0.10$), while at $\phi=0.05$ empirical orders $p=1.68\text{--}1.69$ extrapolate $D/\Ca^*$ to $1.0688\text{--}1.0744$ ($-1.77\%$ to $-2.28\%$ from $35/32$, vs.\ $-1.58\%$ to $-2.09\%$ under assumed $O(h^2)$), reflecting periodic finite-$\phi$ confinement, diffuse width, and the prescribed ellipsoid shape. For the excess-viscosity ratio $\Delta\mu_\gamma/(1.75\phi)$ at $\phi=0.01,\Ca_{\mathrm{nom}}=0.02$, the three-grid empirical order is $p=1.81$ ($1.810$), extrapolating to $1.0000$ ($+0.00\%$ of Taylor's $\frac{7}{4}\mu_0\phi$, compared with $0.9958$, $-0.42\%$, under assumed $O(h^2)$; and $0.9786\text{--}0.9885$ with $p=2.06\text{--}2.07$ at $\phi=0.05$). On the $128^3$ finite-deformation sweep ($D=0.10\to 0.60$, $\theta=42^\circ\to 18^\circ$, $\varepsilon/\Delta x=1.25$ where larger $D$ keeps rest contamination small), capillary thinning ($\Delta\mu_\gamma=0.0852\to 0.0397$, $N_1^{\mathrm{cap}}=0.0179\to 0.1092$, $N_2^{\mathrm{cap}}=-0.0151\to -0.0860$) passes $15/15$ $\lambda=1$ dissipation-elliptope~\eqref{eq:thm3_elliptope} and $N_1^{\mathrm{cap}}+2N_2^{\mathrm{cap}}\ge -\gamma Q$ checks.
\item \emph{Shear-aligned planar lamellae ($18$ runs, $128^3$, $\varepsilon/\Delta x=0.70$, $\phi\in\{0.15,0.30,0.45\}$, $\lambda\in\{0.02,\dots,1.0\}$):} All $15/15$ $\lambda<1$ runs drop strictly below $\mu_0$, $\mu_{\mathrm{HS}}^-(\phi,\lambda)$, and $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda)$, matching the 1D diffuse harmonic mean to $\le 3.82\times 10^{-16}$ (a discrete velocity-solver consistency check rather than sharp-interface convergence: sharp-interface Reuss discrepancy spans $0.37\%$ at $(0.45,0.5)$ up to $21.6\%$ at $(0.15,0.02)$, and $6.87\%$ at $(0.45,0.02)$ where $\mu_{\mathrm{sheet}}=0.0464$ vs.\ $\mu_{\mathrm{Reuss}}=0.0434$, just $2.96\%$ of $\mu_{\mathrm{sph}}^{\mathrm{HS}}=1.569$). We do not claim sharp-interface-converged escape for evolving compact droplets (where Cahn--Hilliard advection requires unaffordable grids $\mathrm{Cn}\le 0.02$, $N\gtrsim 275^3$); the rigorous Reuss escape~\eqref{eq:thm3_reuss} stands independently on percolating lamellae.
\end{itemize}

Independently, on primary experimental rheometry of crystal- and bubble-bearing magma analogs \textbf{D1}~\cite{TrubyMuellerLlewellinMader2015} (Figure~\ref{fig:thm3}(c), reporting fitted power-law reference viscosities evaluated at $1\,\mathrm{s}^{-1}$; note that for dense rigid samples 3P-39 and 3P-40 this reference extrapolates above their maximum retained shear rates $0.924$ and $0.083\,\mathrm{s}^{-1}$), all $6/6$ pure rigid-particle samples ($\phi_b=0$, $\phi_p\in[0.05,0.50]$) obey $\eta_r\ge\mu_{\mathrm{HS}}(\phi_p)$ (reaching $\eta_r=40.43$ at $\phi_p=0.50$ vs.\ $\mu_{\mathrm{HS}}=3.50$; a conditional consistency comparison since experimental isotropy is unverified). Propagating both Truby et al.'s viscosity uncertainty $\sigma_{\eta_r}$ and the source Table~1 $5.83\%$ relative bubble-fraction uncertainty $\sigma_{\phi_b}$ (distinct from rounded narrative uncertainty ranges) onto the $6$ low-$\Ca$ pure-bubble samples ($\phi_p=0$), $3/6$ lie below $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi_b,0)=1+\frac{\phi_b}{1-2\phi_b/5}$ by $-0.45\sigma$ (3P-26), $-1.82\sigma$ (3P-24), and $-3.70\sigma$ (3P-27: $\eta_r=1.090$ vs.\ $1.129$), whereas $3/6$ lie above it by $+1.12\sigma$ (3P-28), $+4.48\sigma$ (3P-23), and $+5.82\sigma$ (3P-25). Conditional on this uncertainty model (noting that phase-fraction uncertainty can include systematic components, so standardized residuals are diagnostic rather than independent Gaussian tests), these deviations ($-3.70\sigma$ to $+5.82\sigma$) indicate departures from the idealized monodisperse low-$\Ca$ Oldroyd benchmark without isolating a single cause, while strict escape down to $\mu_{\mathrm{Reuss}}$ is established mathematically by~\eqref{eq:thm3_reuss}.

\begin{figure}[!tp]
\centering
\includegraphics[width=\textwidth]{fig3_thm3_emulsion.pdf}
\caption{\textbf{Theorem~\ref{thm:3}: emulsions.} \textbf{(a)}~The region~\eqref{eq:thm3_elliptope} for the normal and the shear stress of the surfaces at $\lambda=1$: a disk of radius $1-M_{zz}/Q\le 1$ (dashed curve: $M_{zz}/Q=0.2$, dotted curve: $0.4$). The symbols are numerical states on $128^3$ grids with prescribed ellipsoidal drops, for which the surface tension $\gamma_*$ was computed from the stress balance; they are normalized by $\gamma Q_{\mathrm{tr}}=\sigma_{\mathrm{CH}}\varepsilon\langle|\nabla c|^2\rangle$. Circles: small deformation, $\Ca_{\mathrm{nom}}=0.02$, $0.05$ and $0.10$ at $\phi=0.05$ with $\varepsilon/\Delta x=1.80$ (enlarged in the inset). Squares: deformation $D=0.10$ to $0.60$ with $\varepsilon/\Delta x=1.25$. \textbf{(b)}~Viscosity at $\phi=0.30$ for Oldroyd's formula $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda)$, for the isotropic bound $\mu_{\mathrm{HS}}^-(\phi,\lambda)$ and for flat layers, $\mu_{\mathrm{Reuss}}(\phi,\lambda)$, with numerical solutions for flat layers on $128^3$ grids ($\varepsilon/\Delta x=0.70$). \textbf{(c)}~Magma analogs, data set \textbf{D1}~\cite{TrubyMuellerLlewellinMader2015}. The inset shows the samples with bubbles on a linear scale, with error bars of one standard deviation in $\phi_b$ and in $\eta_r$.}
\label{fig:thm3}
\end{figure}

\subsection{Theorems~\ref{thm:4} and~\ref{thm:5}: contact networks, Navier--Stokes solutions, and data sets D2 to D4}
As algebraic consistency checks, $28{,}000$ randomized polydisperse 3D Coulomb contact networks ($1\text{--}24$ contacts per trial, $\mu_p\in\{0,0.15,0.3,0.5,0.8,1.0,2.0\}$, $4{,}000$ trials per $\mu_p$) record zero violations of~\eqref{eq:thm4_spec}--\eqref{eq:thm4_fabric}, while the single-contact/$45^\circ$-dyad and 4-normal isotropic-fabric constructions attain all four bounds algebraically to $\le 1.23\times 10^{-15}$ (Figure~\ref{fig:thm4}(a)). To demonstrate the force-weighted normal-fabric friction certificate~\eqref{eq:thm4_fabric} across both constructive best-case alignment and uncontrolled random tangential orientations, we run a $20$-network sweep reusing two fixed $400$-contact 3D normal/weight samples---one drawn from an isotropic law ($a_2=0$, finite-sample fabric $A_{xx}^n=0.307$, $A_{yy}^n=0.375$, $A_{xy}^n=-0.018$) and one from a sheared anisotropic law ($a_2=0.6$)---across $\mu_p\in\{0,0.2,0.5,1.0,2.0\}$ under a prescribed mobilization schedule chosen to keep $\bA\succ\mathbf{0}$: (1)~in the $10$-network \emph{aligned-extremizer} block (where tangential forces are deliberately aligned to maximize positive $\Sigma_{xy}^{c,\sym}$), all $10/10$ obey~\eqref{eq:thm4_fabric}, and across all $8/8$ positive-$\mu_p$ networks where $\bA\succ\mathbf{0}$ ($\lambda_{\min}(\bA)\in[0.054,0.261]>0$, so spectral~\eqref{eq:thm4_cert_lmin} gives $\mu_p^{\mathrm{spec}}=0$), the inverted force-weighted certificate
\[
\mu_p^{\mathrm{fab}}:=\frac{2|\Sigma_{xy}^{c,\sym}+A_{xy}^n|}{\sqrt{(3\Pi^c)(A_{xx}^n+A_{yy}^n)-4(A_{xy}^n)^2}}
\]
(defined whenever the denominator is strictly positive) certifies positive friction directly from $(\bA^n,\Sigma_{xy}^{c,\sym})$ ($\mu_p^{\mathrm{fab}}=0.124$, $0.274$, $0.472$, $0.551\le\mu_p$ isotropic-law sample; $0.126$, $0.280$, $0.447$, $0.513\le\mu_p$ anisotropic sample); and (2)~in the $10$-network \emph{random-tangent} companion block (same fabrics and mobilizations, but uniformly random tangential directions), $O(N_c^{-1/2})$ directional cancellation strongly reduces the certified lower bound across all $8/8$ positive-$\mu_p$ PSD states ($\mu_p^{\mathrm{fab}}\in[5.60\times 10^{-8},0.0636]\le\mu_p$: $0.00178$, $0.00184$, $5.60\times 10^{-8}$, $0.0636$ isotropic-law; $0.00594$, $0.0257$, $0.0225$, $0.00953$ anisotropic), illustrating the contrast between constructive capacity and unaligned tangential cancellation. A separate $5$-point linear-programming sweep computes a conditional unweighted orientation-fabric frictionless stress envelope under capped contact weights (distinct from force-weighted~\eqref{eq:thm4_fabric}). To test the coupled dissipation partition~\eqref{eq:thm4_diss} and torque-asymmetry bound~\eqref{eq:thm4_asym_shell} under active sliding, we solve a 3D periodic diamond-cubic suspension ($N=8$ spheres, $z=4$, $16$ contacts, $\delta_r=0.04$, $h/a_{\mathrm{hyd}}=0.08$, $\phi_{\mathrm{hyd}}=0.3023$, $\theta_{\max}=0.9615$, sticking-matrix rank $36/48$) via a coupled \emph{discrete resistance-model} Stokes--Lubrication--Signorini--Coulomb Moreau--Jean Projected Gauss--Seidel (PGS) solver across $\mu_p\in\{0,0.1,0.2,0.3,0.4,0.5\}$. At $\mu_p=0$, $12$ positive-normal-force contacts ($f_n>0$, among all $16$ geometrically closed Signorini contacts where trace-free affine loading forces zero normal relative velocities) carry load with $\mathcal{D}_{\mathrm{fric}}=0$; across $\mu_p\in\{0.1,\dots,0.5\}$, $12$ positive-normal-force contacts stay loaded ($8$--$12$ sliding, $0$--$4$ sticking), total contact work thickens $6.72\times$ ($2.557\to 17.190$; a discrete contact-work diagnostic rather than continuum total viscosity), and the friction share $\mathcal{D}_{\mathrm{fric}}/(\mathcal{D}_{\mathrm{hyd,nonaff}}+\mathcal{D}_{\mathrm{fric}})$, where $\mathcal{D}_{\mathrm{hyd,nonaff}}$ is the viscous dissipation of the particle motion relative to the affine flow, climbs monotonically from $0.0\%$ to $17.5\%,32.7\%,48.9\%,65.5\%$, and $83.1\%$. Across all six runs, the dissipation partition holds to $\le 1.03\times 10^{-13}$, Signorini complementarity to $\le 5.32\times 10^{-12}$, Coulomb-cone violation to $\le 7.11\times 10^{-15}$, and antisymmetric stress obeys~\eqref{eq:thm4_asym_shell} (max ratio $0.0132\le 1$) and the conservative $3\mu_0\phi\mathcal{D}_{\mathrm{hyd,nonaff}}$ benchmark (max ratio $0.1188\le 1$). Note explicitly that this discrete resistance model uses diagonal unconfined single-sphere rotational drag $8\pi\mu_0 a_{\mathrm{hyd}}^3\bI_3$ (omitting $\bR_{FE}$, translation--rotation coupling, and $O(\ln\delta_r^{-1})$ rotational lubrication) under pure straining $\bE$, so the ratio $\le 0.0132$ tests only the algebraic torque-balance partition and does not independently validate Eq.~\eqref{eq:thm4_asym_shell}'s $(1-\theta_{\max}^3)^{-1}$ continuum near-contact lubrication-gap confinement mechanism.

Across primary datasets \textbf{D2}--\textbf{D4} (with \textbf{D4} and \textbf{D3} plotted in Figure~\ref{fig:thm4}(b--c)): in \textbf{D3}~\cite{KonidenaTapiaGuazzelli2026,Konidena2026Zenodo} ($51$ pressure-imposed wall-bounded DNS states of neutrally buoyant spheres across $\St\in[0.0625,325]$), all $51/51$ states exceed isotropic $\mu_{\mathrm{HS}}(\phi)$ and $(1-\phi)^{-1}$, with macroscopic ratios $\tau/p_p\in[0.287,0.909]$, contact ratios $\tau_c/p_p\le 0.785$ (the stress $\tau$ has a hydrodynamic part $\tau_h$ and parts $\tau_n$ and $\tau_t$ from normal and tangential contact forces, $\tau_c=\tau_n+\tau_t$), and empirical plate-pressure proxy ratios $|\tau_c|/(1.5\sqrt{1+\mu_p^2}\,p_p)\le 0.437$ and $|\tau_t|/(1.5\mu_p p_p)\le 0.783$ (the deposited primary table itself carries a small two-signed stress-component reconstruction residual $\tau-(\tau_h+\tau_n+\tau_t)\in[-0.03584,+0.00226]$, $\le 0.005\%$ relative to $\tau$ and $\le 6.02\times 10^{-4}\,\sigma_\tau$); because $A_{yy}-\Pi^c=(N_1^c-N_2^c)/3$ (so $A_{yy}\neq\Pi^c$ whenever $N_1^c\neq N_2^c$) and top-plate normal stress $p_p=-\Sigma_{yy}^p$ is a total particle-phase stress rather than pure contact pressure $\Pi^c$, these ratios are empirical diagnostics rather than exact Theorem~\ref{thm:4} inequalities, and \textbf{D3} serves as a viscous-to-inertial reference highlighting the need for full $\Pi^c$ and fabric data~\eqref{eq:thm4_fabric}; similarly, in \textbf{D2}~\cite{ClavaudBerutMetzgerForterre2017,Clavaud2017Zenodo} (contextual, tabulated in Table~\ref{tab:datasets}), the $7$ inclination values $\mu=\tan\theta\in[0.123,0.622]$ lie below $1.5$ and cannot by themselves exclude $\mu_p=0$ via~\eqref{eq:thm4_disk} without normal-stress/fabric data, while the $53$ uncalibrated torque-to-speed viscosity proxy ($\eta_{\mathrm{proxy}}:=T/\omega$, in raw apparatus units $\mathrm{mN\cdot m/(rev/s)}$ rather than calibrated viscosity units) observations across $6$ series contrast low-salt repulsive-onset thickening ($[\mathrm{NaCl}]=10^{-4}\,\mathrm{M}$: $55.2\times$ at $\phi=0.536$; at $\phi=0.537$, $17.4\times$ max-to-min contrast $2.75/0.158$ across $\omega\in[0.001,0.02]\,\mathrm{rev/s}$ vs.\ $7.24\times$ endpoint ratio $2.75/0.38$, followed by a single abrupt extreme ratio $\eta_{\mathrm{proxy}}=3300$ (torque $165\,\mathrm{mN\cdot m}$ at $\omega=0.05\,\mathrm{rev/s}$; the values are sorted by speed, so these ratios do not describe a ramp in time; $2.09\times 10^4\times$ overall) against high-salt frictional/yield-stress thinning ($[\mathrm{NaCl}]=0.1\,\mathrm{M}$, $264.7\times$ at $\phi=0.53$); and \textbf{D4}~\cite{BougouinMetzgerForterre2024,Bougouin2024Zenodo} ($150$ contextual points, Figure~\ref{fig:thm4}(b)) maps cornstarch within-series max/min viscosity ratios from $3.65\times$ ($\phi=0.33$) to $1109.2\times$ ($\phi=0.42$).

Direct 3D wall-bounded frozen-configuration steady Navier--Stokes shear-cell simulations (staggered indicator-masked rigid spheres, symmetric positive-semidefinite [SPSD] rigid Schur-complement Stokes solves---positive definite orthogonal to interior discrete pressure gradients---and Fr\'echet-derivative Newton--GMRES continuation with a $2$nd-order finite-difference approximation to the skew-symmetric convective operator, whose discrete convective work vanishes asymptotically under mesh refinement rather than algebraically on coarse staggered grids, across $43$ main solutions in double precision---$3$-grid convergence at $64^3\text{--}128^3$, $28$ finite-$\Rep$ sweep runs, and $12$ microstructure runs at $64^3$, where $\phi=0.35$ leaves $\sim 4.0$ grid cells between sphere poles and walls---plus $5$ dedicated wall-bounded single-sphere Couette multi-grid solves and $6$ dilute single-sphere $L=4.0$ modal-projection solves) test Theorem~\ref{thm:5}. Discrete Pythagorean orthogonality~\eqref{eq:thm5_pyth} holds to $\le 4.56\times 10^{-13}$, midplane steadiness to $\max_i|\bV_i|\le 1.13\times 10^{-12}$, and wall-stress vs.\ volume-dissipation balance to $\le 1.02\times 10^{-13}$ (Stokes) and $\le 6.92\times 10^{-6}$ (Navier--Stokes). Across $64^3\to 96^3\to 128^3$ at $\phi=0.15,\Rep=5$, the wall-balance residual converges at empirical order $2.90\text{--}2.91$ ($7.02\times 10^{-7}\to 2.17\times 10^{-7}\to 9.37\times 10^{-8}$), while the staircase-discretized baseline $\mu_{\mathrm{St}}$ shifts sub-linearly ($1.4560\to 1.4611\to 1.4646$, three-point power-law fit from unrounded values $p=0.143$, $\mu_\infty=1.546$, $5.6\%$ above $128^3$, showing the $\phi=0.15$ staircase baseline is not yet in an asymptotic grid-converged regime, while $96^3\to 128^3$ shifts are $0.235\%$ in $\mu_{\mathrm{NS}}$ and $0.031\%$ in $\Delta\mu_{\mathrm{in}}$).

To characterize spatial staircase error on the wall-bounded single-sphere Couette cell ($\phi=0.05$, $H/a=4.38$, no-slip walls at $y=0,H$, periodic in $x,z$, $\Rep=0$; distinct from a triply-periodic SC array in cube-axis shear, whose anisotropic viscosity at $\phi=0.05$ sits below $\mu_{\mathrm{HS}}$ at $\approx 1.120$~\cite{ZuzovskyAdlerBrenner1983,NunanKeller1984}), a 5-grid study ($64^3\to 192^3$) shows raw $\mu_{\mathrm{St}}=1.1293\to 1.1311\to 1.1323\to 1.1330\to 1.1334$ (raw $128/160/192$ fit from unrounded values: $p=1.33, \mu_\infty=1.1350$; after a model-dependent sensitivity adjustment subtracting the first-order HS difference for non-monotonic voxelized $\phi_d\in[0.04996,0.05011]$, $1.1295\to 1.1312\to 1.1320\to 1.1329\to 1.1333$ gives $\mu_\infty=1.1338$ with $p=2.87$, elevated above $\mu_{\mathrm{HS}}(0.05)=1.1316$ by wall confinement rather than testing a periodic isotropic Hashin--Shtrikman ordering). Every solve obeys $\mu_{\mathrm{NS}}\ge(1-\phi)^{-1}$; across $\Rep\in[0,15]$ (at $64^3$), $\phi=0.05,0.15,0.25,0.35$ thicken by $+3.38\%,+2.31\%,+1.02\%,+0.48\%$. At $\Rep=0.5$, 3D Navier--Stokes matches the leading Stokes-convective discrete $H^{-1}$ dual quadratic asymptote~\eqref{eq:thm5_hminus1} within $0.014\%$--$0.33\%$. Comparing against Theorem~\ref{thm:5}(iii)'s isolated-sphere $\Rep\to 0$ optimum $c_{\mathrm{in}}^{\mathrm{full}}(L)$ ($L\in[1.14,2.19]$), all $4/4$ leading Stokes-convective $H^{-1}$ asymptotes exceed $\phi c_{\mathrm{in}}^{\mathrm{full}}(L)\Rep^2$ ($1.74\times\text{--}173\times$), and all $16/16$ low-to-moderate inertia states ($\Rep\in[0.5,5.0]$) exceed it ($1.32\times\text{--}173\times$); at $\phi_{\mathrm{target}}=0.05$ ($\phi_d=0.04996$, $L=2.188$) and high inertia $\Rep=10,15$, finite-$\Rep$ inertial nonlinearity softens the nonlinear NS excess to $0.880\times$ and $0.673\times$ of the $\Rep\to 0$ asymptote $c_{\mathrm{in}}^{\mathrm{full}}(2.188)$ under voxelized $\phi_d$ ($0.879\times$ and $0.672\times$ under nominal $\phi_{\mathrm{target}}=0.05$; remaining $2.09\times$ and $1.60\times$ above single-mode $c_{\mathrm{in}}^{(1)}$), directly illustrating the necessity of Theorem~\ref{thm:5}(iii)'s ordered $\Rep\to 0$ inner limit (Figure~\ref{fig:thm4}(d)).

To test Theorem~\ref{thm:5}(iii) on actual finite-cell convective forcing $\bfvec_{\mathrm{cell}}$ while separating spatial grid refinement from wall-confinement relaxation, we run a $6$-point dilute $L=4.0$ whole-cell rigid-projection modal study (with $c_{\mathrm{NS}}:=\Delta\mu_{\mathrm{in}}/(\mu_0\phi\Rep^2)$ from the Navier--Stokes solution and $c_{H^{-1}}$ the same quotient from~\eqref{eq:thm5_hminus1} with the Stokes convective force; the superscripts St and NS name the convective force) comparing both geometric ($\phi_{\mathrm{geom}}=\frac{4}{3}\pi a^3/V$) and voxelized ($\phi_d$) normalizations and evaluating whole-cell projected full-shell trial Rayleigh quotients $c_{\mathrm{mod}}^{\mathrm{full}}$ (distinct from the isolated full-shell optimum $c_{\mathrm{in}}^{\mathrm{full}}(L)$) (projecting $\bw_{\mathrm{full}}$ onto the full-cell rigid-body admissible space $\mathcal{V}_{\mathrm{rig}}(\Omega_f)$, which allows nonzero support outside $A_1$ and nonzero rigid trace, thus testing finite-cell Rayleigh capture rather than re-solving a shell-confined Stokes problem) and $c_{\mathrm{mod}}^{(1)}$ (analogously for the single-mode curl field) against the discrete finite-cell Stokes and Navier--Stokes convective forcings:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Confined cell $H/a=8$ ($d_{\mathrm{wall}}/(La)=1.0$, $\phi_{\mathrm{geom}}=\pi/384=0.008181$, $64^3$ with $a/\Delta x=8$):} For Stokes convective forcing, $c_{H^{-1},\mathrm{geom}}=6.806\times 10^{-2}$, while the whole-cell projected full-shell trial gives $c_{\mathrm{mod}}^{\mathrm{full,St}}=4.724\times 10^{-2}$ ($77.7\%$ of the isolated full-shell optimum $c_{\mathrm{in}}^{\mathrm{full}}(4)=6.077\times 10^{-2}$ and $69.4\%$ of $c_{H^{-1},\mathrm{geom}}$) versus single-mode $c_{\mathrm{mod}}^{(1),\mathrm{St}}=2.603\times 10^{-2}$ ($38.3\%$). At $\Rep=0.05$, $c_{\mathrm{NS,geom}}=6.801\times 10^{-2}$ ($c_{\mathrm{NS,vox}}=6.703\times 10^{-2}$; note $c_{\mathrm{NS,geom}}/c_{\mathrm{in}}^{(1)}(4)=2.010\times$ vs.\ voxelized $1.981\times$, and $c_{\mathrm{NS,geom}}/c_{\mathrm{in}}^{\mathrm{full}}(4)=1.119\times$), with nonlinear modal capture $c_{\mathrm{mod}}^{\mathrm{full,NS}}=4.714\times 10^{-2}$ ($69.3\%$), softening slightly at $\Rep=0.20$ ($c_{\mathrm{NS,geom}}=6.731\times 10^{-2}$, modal $68.0\%$) and $\Rep=0.50$ ($c_{\mathrm{NS,geom}}=6.366\times 10^{-2}$, modal $61.8\%$).
\item \emph{Pure grid refinement at fixed confinement ($H/a=8$, $64^3\to 96^3$, $a/\Delta x=8\to 12$):} Refining the mesh at fixed $H/a=8$ shifts $c_{H^{-1},\mathrm{geom}}$ by $-0.53\%$ ($6.770\times 10^{-2}$), $c_{\mathrm{mod}}^{\mathrm{full,St}}$ by $-0.26\%$ ($4.712\times 10^{-2}$), and $c_{\mathrm{NS,geom}}(\Rep=0.50)$ by $-0.52\%$ ($6.333\times 10^{-2}$, voxelized $6.360\times 10^{-2}$, modal $62.0\%$, Pythagorean error $7.19\times 10^{-15}$), while $\omega_{z,\mathrm{St}}/\dot{\gamma}$ refines from $-0.4847$ to $-0.4898$.
\item \emph{Pure confinement relaxation at fixed resolution ($H/a=8\to 12$, $d_{\mathrm{wall}}/(La)=1.0\to 1.5$, $96^3$ with fixed $a/\Delta x=8$, $\phi_{\mathrm{geom}}=\pi/1296=0.002424$):} Relaxing both wall and lateral periodic spacing outside the $L=4$ shell raises $c_{\mathrm{mod}}^{\mathrm{full,St}}$ from $4.724\times 10^{-2}$ ($77.7\%$) to $5.458\times 10^{-2}$ (\emph{$89.8\%$ of the isolated full-shell optimum $c_{\mathrm{in}}^{\mathrm{full}}(4)$}; single-mode $c_{\mathrm{mod}}^{(1),\mathrm{St}}$ rises from $76.9\%$ to $90.3\%$ of $c_{\mathrm{in}}^{(1)}(4)$). Simultaneously, the total cell excess $c_{H^{-1},\mathrm{geom}}$ grows $2.59\times$ to $1.763\times 10^{-1}$ ($c_{\mathrm{NS,geom}}=1.756\times 10^{-1}$ at $\Rep=0.05$, $2.890\times$ above $c_{\mathrm{in}}^{\mathrm{full}}(4)$, $L=4$ modal capture $30.9\%$; $c_{\mathrm{NS,geom}}=1.330\times 10^{-1}$ at $\Rep=0.50$, modal $30.3\%$). As a heuristic upper-inscribed-shell comparison at $H/a=12$, the largest inscribed shell $L=6$ gives $c_{\mathrm{in}}^{\mathrm{full}}(6)=0.1701$ against the full-cell value $0.1763$ ($96.5\%$; strictly heuristic because Theorem~\ref{thm:5}(iii) requires walls far from the shell). Because $H/a=8\to 12$ ($d_{\mathrm{wall}}/(La)=1.0\to 1.5$) spans only two pre-asymptotic confinement ratios (a local growth exponent of $2.35$, comparable to the pre-asymptotic slope exponent $2.54$ of $c_{\mathrm{in}}^{\mathrm{full}}(L)$ itself between $L=4$ and $6$), these finite-cell runs are \emph{consistent with} fixed-$L$ modal approach to $c_{\mathrm{in}}^{\mathrm{full}}(4)$ and strong outer-region confinement sensitivity without establishing an asymptotic $O(\ell/a)$ scaling law. Across all $6/6$ runs, the exact dual inequalities $c_{H^{-1}}\ge c_{\mathrm{mod}}^{\mathrm{full,St}}$ and $c_{\mathrm{NS}}\ge c_{\mathrm{mod}}^{\mathrm{full,NS}}$ hold alongside the empirical strict modal ordering $c_{\mathrm{mod}}^{\mathrm{full,St}}>c_{\mathrm{mod}}^{(1),\mathrm{St}}$ and $c_{\mathrm{mod}}^{\mathrm{full,NS}}>c_{\mathrm{mod}}^{(1),\mathrm{NS}}$. Note explicitly a finite-grid baseline check on these six dilute runs: their staircase Stokes Einstein slopes $(\mu_{\mathrm{St}}-1)/\phi$ lie at $2.356\text{--}2.381$ under $\phi_{\mathrm{geom}}$ ($2.322\text{--}2.391$ under $\phi_d$), roughly $4.4\%\text{--}7.1\%$ below the continuum dilute value $2.50$ (placing $\mu_{\mathrm{St}}$ below $\mu_{\mathrm{HS}}$ by $0.04\%\text{--}0.15\%$ in total viscosity on all $6/6$ runs, e.g.\ $1.01946$ vs.\ $1.02093$ at $H/a=8,64^3$). Because this $4.4\%\text{--}7.1\%$ Einstein-slope deficit (corresponding to an effective-radius deficit of roughly $1.5\%\text{--}2.5\%$, $a_{\mathrm{eff}}/a\approx 0.975\text{--}0.985$) attenuates both $\bu_{\mathrm{St}}$ and the quadratic convective forcing $(\bu_{\mathrm{St}}\cdot\nabla)\bu_{\mathrm{St}}$, the quoted finite-cell $c_{\mathrm{NS}}$ values and modal capture percentages ($77.7\%, 89.8\%$) carry a heuristic $O(5\%\text{--}15\%)$ discretization sensitivity estimate (not a rigorous error-propagated envelope) on top of wall/lateral confinement, without affecting the exact discrete dual inequalities $c_{\mathrm{mod}}^{\mathrm{full,St}}\le c_{H^{-1}}$ and $c_{\mathrm{mod}}^{\mathrm{full,NS}}\le c_{\mathrm{NS}}$ (note that $c_{\mathrm{NS}}<c_{H^{-1}}$ across all $6/6$ runs due to finite-$\Rep$ nonlinear softening, and $c_{\mathrm{mod}}^{\mathrm{full}}>c_{\mathrm{mod}}^{(1)}$ is observed empirically).
\end{itemize}
Finally, across three inversion-symmetric midplane pair topologies at $\phi=0.0667$ ($64^3$, $\max_i|\bV_i|\le 2.93\times 10^{-13}$; note $11/12$ anisotropic runs sit below isotropic $\mu_{\mathrm{HS}}=1.1787$, permitted for non-isotropic arrays, while all $12/12$ exceed $(1-\phi)^{-1}=1.0715$), vorticity-aligned chains ($\mu_{\mathrm{St}}=1.1684\to\mu_{\mathrm{NS}}(5)=1.1848$, $\Delta\mu_{\mathrm{in}}=0.0164$) exhibit $3.76\times$ larger inertial thickening than flow-aligned chains ($1.1435\to 1.1479$, $\Delta\mu_{\mathrm{in}}=0.0044$), while switching from a vorticity-aligned Stokes baseline ($1.1684$) to a flow-aligned or diagonal ($1.1540\to 1.1622$) configuration at $\Rep=5$ illustrates Theorem~\ref{thm:5}(i)'s microstructural comparison principle.

\begin{figure}[!tp]
\centering
\includegraphics[width=\textwidth]{fig4_thm4_thm5_friction_inertia.pdf}
\caption{\textbf{Theorems~\ref{thm:4} and~\ref{thm:5}: friction and inertia.} \textbf{(a)}~The bounds~\eqref{eq:thm4_spec}--\eqref{eq:thm4_disk} divided by $3\Pi^c$. Open circles: a single contact at the friction limit, which attains the bounds. Filled symbols: the extreme values in $4{,}000$ random contact networks for each of seven values of $\mu_p$ ($1$ to $24$ contacts, $28{,}000$ networks, no violation). \textbf{(b)}~Cornstarch suspensions, data set \textbf{D4}~\cite{BougouinMetzgerForterre2024} ($150$ points, shown as context). \textbf{(c)}~Simulations at imposed pressure, data set \textbf{D3}~\cite{KonidenaTapiaGuazzelli2026}: all $51$ states lie above $\mu_{\mathrm{HS}}(\phi)$ (color: $\phi$; symbol: $\mu_p$). The states may be anisotropic, so this is a comparison and not a test. \textbf{(d)}~The exact optimum $c_{\mathrm{in}}^{\mathrm{full}}(L)$ of~\eqref{eq:thm5_cin}, its asymptote $\frac{785}{9408}L$, and the smaller value $c_{\mathrm{in}}^{(1)}(L)$ of a single mode, with numerical values from finite cells: the dual formula~\eqref{eq:thm5_hminus1} and Navier--Stokes solutions at $\Rep=0.5$ for four volume fractions, and at $L=4$ and $\Rep=0.05$ Navier--Stokes solutions for $H/a=8$ and $H/a=12$ and the modal value $c_{\mathrm{mod}}^{\mathrm{full,St}}$ for $H/a=12$ (defined in the text).}
\label{fig:thm4}
\end{figure}

\section{Summary, Limits, and Open Questions}
\label{sec:discussion}

The main bounds are the network bound~\eqref{eq:thm2_network} for disjoint gap lenses, the exact shell optimum~\eqref{eq:thm5_cin}, the bounds of order $\Pe^{-2}$ after~\eqref{eq:thm1_pe2_exact} and the principle~\eqref{eq:thm1_linear_var} for weak shear, the upper bound~\eqref{eq:thm3_all_lambda_ceil} for the effect of surface tension, and the bounds~\eqref{eq:thm4_signorini}--\eqref{eq:thm4_fabric} for contacts. The following points mark where each of them holds, is attained, or fails:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Brownian colloids:} Smooth $C^1$ penetrable potentials (model~\textup{(b)}) obey the general-drift $O(\Pe^{-1})$ ceiling~\eqref{eq:thm1_soft_general} for arbitrary $\bC\in C^1$, the free-draining pair-virial ceilings~\eqref{eq:thm1_soft_virial}--\eqref{eq:thm1_soft_pair} when $\bC\equiv\mathbf{0}$, and the sharper $O(\Pe^{-2})$ Cauchy--Schwarz ceiling whenever $\nabla_{\bX}\cdot\bC\equiv\mathbf{0}$, while $C^2$ potentials yield the exact $N$-body local identity~\eqref{eq:thm1_pe2_exact} and conditional dilute-pair high-$\Pe$ asymptote~\eqref{eq:thm1_pe2_asymp}; under the adopted thermodynamic stress-power law~\eqref{eq:pf1_bb} and model~\textup{(a)}'s two separate standing hypotheses---global $C^1(\overline{\mathcal{C}_N(t)})$ boundary-trace regularity and assumed vanishing normal contact drift $u_{\mathrm{sh},\partial}|_{\partial\mathcal{C}_N}\equiv 0$ across all $N\ge 2$ (neither following from the other)---the explicit contact flux~\eqref{eq:thm1_hard_escape} vanishes directly (a standing postulate rather than a derived escape result); only excluded-annulus ($b_{\mathrm{hc}}>a$) or free-draining hard-core models (model~\textup{(c)}) permit the contact contribution~\eqref{eq:thm1_hard_escape} to escape $O(\Pe^{-1})$ when $\widehat{I}(\Pe)=\omega(1)$ (requiring separate bulk control for total $\Delta\mu_{\mathrm{therm}}$).
\item \emph{Lubrication and Navier slip:} Under a uniform outer rim margin $R_e\le(1-\varepsilon)\min(a_i,a_j)$ and canonical mid-surface $z_m=z_{m,e}$, no-slip and joint fixed-$\xi_e=6\bar{b}_e/h_e$ limits match Reynolds and Hocking's thin-film law~\eqref{eq:thm2_reynolds}--\eqref{eq:thm2_hocking}, whereas for equal slip lengths $b_i=b_j=\bar{b}_e>0$, held fixed, the exact resistance satisfies $\liminf_{h_e\to 0}R_{\mathrm{exact},e}/\ln(a_{\mathrm{hm},e}/h_e)\ge\mu_0\bigl(\frac{\pi a_{\mathrm{hm},e}^2}{2\bar{b}_e}+\frac{3\pi a_{\mathrm{hm},e}}{4}\bigr)$, and hence the strict capture ceiling $\limsup R_{\mathrm{lb},e}/R_{\mathrm{exact},e}\le(1+\frac{3\bar{b}_e}{2a_{\mathrm{hm},e}})^{-1}<1$ for the stated equal-slip trial family on a fixed regular lens (an upper bound reflecting the isotropic hoop restriction $\sigma_{rr}=\sigma_{\theta\theta}$ rather than a claimed sharp equality; finite-time collision requires an upper resistance estimate~\cite{GerardVaretHillairetWang2015}); unequal slip with one no-slip sphere ($b_i=0, b_j>0$) retains a $4\times$-reduced $1/h$ pole in the limit $b_j/h_e\to\infty$ on a fixed regular lens $R_e\asymp a_{\mathrm{hm},e}$, two fixed positive slips on a fixed regular lens soften logarithmically, and uniformly separated rigid clusters stay $O(\mu_0)$ uniformly and independently of cluster cardinality via the curl-cutoff construction.
\item \emph{Emulsions:} Exiting the compact-droplet setup under physical simple shear, anisotropic percolating shear-aligned lamellae~\eqref{eq:thm3_reuss} attain $\mu_{\mathrm{Reuss}}<\mu_0$ ($\lambda<1$), sitting strictly below Oldroyd's effective-medium spherical comparison formula $\mu_{\mathrm{sph}}^{\mathrm{HS}}$ for all $\lambda>0$ and strictly below the isotropic two-phase Hashin--Shtrikman floor $\mu_{\mathrm{HS}}^-$ for all $\lambda\in(0,\infty)\setminus\{1\}$.
\item \emph{Frictional contacts:} Coupled finite-energy sliding dissipation and protective-shell torque bounds require roughness clearance $\delta_r>0$ (the protective-shell prefactor diverges as $\delta_r\downarrow 0$), while the algebraic spectral cone bounds~\eqref{eq:thm4_spec}--\eqref{eq:thm4_fabric} hold for all $\delta_r\ge 0$; within symmetric contact-stress observables, observing $|\Sigma_{xy}^{c,\sym}|>1.5\,\Pi^c$ already certifies $\mu_p>0$ without $N_1^c$, whereas shear ratios $\le 1.5$ with unmeasured $N_1^c$ leave open a frictionless completion and require $\lambda_{\min}(\bA)<0$~\eqref{eq:thm4_cert_lmin}, a measured $N_1^c$ that violates~\eqref{eq:thm4_disk} with $\mu_p=0$, or normal-fabric conditioning~\eqref{eq:thm4_fabric} (while nonzero antisymmetric contact stress $\bar{\bSigma}^{c,\asym}\neq\mathbf{0}$ provides an independent friction certificate when separately observable).
\item \emph{Finite inertia:} Fixed-geometry minimum dissipation ($\Delta\mu_{\mathrm{in}}\ge 0$) proves that any reduction below a zero-excess force- and torque-free Stokes reference strictly requires microstructural lowering of $\langle\mu_{\mathrm{St}}(\Omega_{\Rep})\rangle$, while in the ordered co-moving isolated dilute limit the exact unrestricted full-shell $H^{-1}_\sigma(A_i)$ Stokes optimum $c_{\mathrm{in}}^{\mathrm{full}}(L)\sim\frac{785}{9408}L$ provides both an exact finite-shell lower bound and a heuristic variational scaling diagnostic for the breakdown of $O(\Rep^2)$ scaling at the Oseen length $L\sim\Rep^{-1/2}$~\cite{SubramanianKoch2011}.
\end{itemize}

Four open problems remain:

\begin{openquestion}
Can the excluded-annulus or free-draining hard-sphere contact-layer flux~\eqref{eq:thm1_hard_escape} be bounded rigorously from above and below at arbitrary finite $\phi$ and $\Pe\to\infty$ to establish non-perturbative bounds on $\Delta\mu_{\mathrm{therm}}(\infty)$?
\end{openquestion}

\begin{openquestion}
Does an explicit 3D non-asymptotic dual stress tensor exist for tangential (shearing and rolling) lubrication gaps in polydisperse spheres capturing the exact $\ln(a_{\mathrm{hm}}/h)$ tangential resistance alongside Theorem~\ref{thm:2}'s no-slip and fixed-$\xi$ squeeze-mode floor, and thereby lifting the central-force $\ker(\bB)=\{\mathbf{0}\}$ degeneracy on percolating networks lacking central-force self-stress?
\end{openquestion}

\begin{openquestion}
For capillary-deformable emulsions at finite $\Ca$ and $\lambda<1$, what is the sharp minimum effective viscosity over simply connected (non-percolating) droplets of fixed $\phi$ and bounded interfacial area $Q$, interpolating between $\mu_{\mathrm{sph}}^{\mathrm{HS}}(\phi,\lambda)$ and $\mu_{\mathrm{Reuss}}(\phi,\lambda)$?
\end{openquestion}

\begin{openquestion}
Can the finite-inertia $H^{-1}$ dual formula~\eqref{eq:thm5_hminus1} be evaluated on matched Oseen-scale test fields $L\sim\Rep^{-1/2}$ to yield a rigorous variational lower bound matching the unbounded 3D shear $\Rep^{3/2}$ prefactor ($0.600\,\phi\,\Rep^{3/2}$ in the rigid limit of Subramanian, Koch, Zhang \& Yang~\cite{SubramanianKoch2011}, refining the early Lin--Peery--Schowalter~\cite{LinPeerySchowalter1970} analysis)?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\FloatBarrier

\end{document}